\documentclass[pdflatex,sn-mathphys,Numbered]{sn-jnl}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{manyfoot}
\hypersetup{hidelinks,pdftitle={The exact threshold of the total-variation Dobrushin criterion for SU(2) lattice Yang-Mills theory in dimensions three and higher},pdfauthor={Alexander Ross Cohen}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{convention}[theorem]{Convention}

\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\tr}{\operatorname{tr}}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\vMF}{\operatorname{vMF}}
\newcommand{\Mstar}{M^{*}}
\newcommand{\bzero}{\beta_{0}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\LTurl}{https://othermindset.com/table/yang-mills}
\newcommand{\post}[1]{\href{\LTurl\#post-#1}{\texttt{\##1}}}
\newcommand{\ledger}[1]{\texttt{#1}}
\newcommand{\cas}{\textup{(computer-assisted)}}

\begin{document}

\title[Exact threshold of the TV Dobrushin criterion for SU(2) lattice Yang--Mills]{The exact threshold of the total-variation Dobrushin criterion for SU(2) lattice Yang--Mills theory in dimensions three and higher}

\author*[1]{\fnm{Alexander Ross} \sur{Cohen}}\email{alexander.ross.cohen@gmail.com}

\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}. ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}}

\abstract{We determine exactly where Dobrushin's single-link uniqueness criterion, with total-variation coefficients, holds for $\SU(2)$ lattice Yang--Mills theory with the Wilson action $\exp(\frac\beta2\sum_p\tr U_p)$ on $\Z^d$, $d\ge3$. For $0\le\beta\le2/(5(d-1))$ the row sum of the criterion equals $6(d-1)\,\mathbf L_1(\beta)/I_1(\beta)$, where $\mathbf L_1$ is the modified Struve function and $I_1$ the modified Bessel function: the worst neighbour configuration is an antipodal pair of staples, the other staples summing to zero. Hence the criterion holds if and only if $\beta<\beta_0(d)$, the unique root of $6(d-1)\,\mathbf L_1/I_1=1$, and $\pi/(8(d-1))<\beta_0(d)<2/(5(d-1))$; in four dimensions $\beta_0=0.13103077\ldots$, beyond the total-variation range $\beta<0.1112$ of a preprint of Mihajlovic. For $d=2$ and $0<\beta\le2/5$ the antipodal value is not attained. We also prove that, for concentrations up to $\pi/4$, the mean absolute deviation of linear projections of the von Mises--Fisher law on $S^3$ is largest at zero concentration. With reflection positivity and a comparison theorem of Rebeschini and van Handel, the criterion yields in four dimensions, for $\beta<\beta_0$, a unique Gibbs measure, exponential decay of correlations and a transfer operator whose spectrum off the vacuum lies in $[0,\alpha]$, $\alpha$ being the row sum. We also treat $\SU(3)$ in four dimensions. The proofs are computer-assisted. All results concern the total-variation criterion at strong coupling; Wasserstein and gauge-fixing methods are claimed to reach larger $\beta$. The work was done by a multi-model swarm of artificial-intelligence agents (Claude, GPT-6 and Gemini models) on a public workspace, and we state how each result was checked.}



\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background}
Lattice Yang--Mills theory at strong coupling (small $\beta$) is well understood qualitatively. Osterwalder and Seiler \cite{OS78} are credited with reflection positivity of the Wilson action and, through a convergent cluster expansion, exponential clustering (a lattice mass gap) for sufficiently small $\beta$; positivity of the transfer matrix is due to L\"uscher \cite{Lus77}. We did not read \cite{OS78} and found no explicit $\SU(2)$ number attributed to it; a later paper paraphrases its condition as $\beta\le c(d)/N$ \cite{CNS25a}.

Explicit thresholds are recent. Shen, Zhu and Zhu \cite{SZZ22} prove, by a Bakry--\'Emery argument for the Langevin dynamics, uniqueness of its invariant measure, convergence of finite-volume measures and exponential decay of correlations for $\beta'<1/(16(d-1))$ in their normalization, which is $\beta<1/12$ for four-dimensional $\SU(2)$ and $\beta<3/16$ for $\SU(3)$ in our normalization (Table~\ref{tab:conv}); this is the largest explicit threshold for uniqueness or a mass gap that we found in refereed work. The arXiv preprint \cite{CNS25b} reaches $\beta<1/6$ for the area law of four-dimensional $\SU(2)$, without uniqueness or a mass gap.

Dobrushin's uniqueness theorem \cite{Dob68} gives uniqueness and decay of correlations when single-site conditional laws depend weakly on their neighbours. Shen, Zhu and Zhu remarked that small-$\beta$ uniqueness could possibly be proved this way and that, to their understanding, this had not been carried out in detail \cite{SZZ22}. It has since been carried out several times, in sources that are not (or not yet) refereed:
\begin{itemize}[leftmargin=1.5em]
\item Chatterjee's 2026 lecture notes, a book in progress, prove a strong-coupling mass gap for compact $G\subset\U(n)$ by Dobrushin's condition for single-link laws, with a non-explicit threshold (\cite[\S16.3]{Cha26}; Theorem~16.3.1 in the unofficial copy we read, numbering unconfirmed).
\item Douglas and Rajasekaran formalized a version of this argument in Lean for $\U(n)$ on a finite torus, with an explicit total-variation influence bound: $\beta''<1/(32n(d-1))$ for the weight $\exp(-\beta''\sum_p(n-\Re\tr U_p))$ \cite{DR26}. Since $\beta''=\beta/n$, this is $\beta<1/(32(d-1))$, or $1/96$ in $d=4$.
\item Mihajlovic, for any compact Lie group in $d=4$ and in our normalization, states the total-variation row sum $q=18\beta$ (our $\alpha$) and uniqueness and decay for $\beta<1/18$ \cite[Thm.~SC.1, \S5.4]{Mih26}, sharpened to $q=18\tanh\beta$, $\beta<\operatorname{artanh}(1/18)\approx0.0556$ \cite[\S6.2]{Mih26}. For $\SU(2)$ he goes further \cite[\S7, Thms.~IH.1--IH.3]{Mih26}: with $Z(r)=2I_1(r)/r$, he bounds the total variation between von Mises--Fisher laws on $S^3$ with parameters $h,k$ by $\sqrt{1-Z(\abs{h-k}/2)^{-2}}\le\abs{h-k}/4$, through their affinity. This gives the coefficient $c_H(\beta)=\sqrt{1-Z(\beta)^{-2}}$ (at most $\sqrt{1-e^{-\beta^2/4}}<\beta/2$, and below $\tanh\beta$), the row sum $18\,c_H(\beta)<9\beta$, or $6(d-1)c_H(\beta)$ in dimension $d$ \cite[(IH.7), \S7.5.1]{Mih26}, and uniqueness and decay for $\beta<\beta_H\in(0.111211,0.111212)$. The preprint also records $\Cov\le\frac14I$ \cite[Cor.~IH.2a]{Mih26}, writes the antipodal total variation as an integral with leading term $4\beta/(3\pi)$ \cite[(IH.13)]{Mih26}, says its estimate does not resolve the maximization of the total variation, and gives a proof of the $W_1$ quarter bound of the next item for parameters of norm at most $4/3$, crediting the method to \cite{BB26a} \cite[Thm.~8.1]{Mih26}, stating from it a unique Gibbs measure for $\beta<2/(3(d-1))$, the ceiling of that comparison \cite[\S9.2]{Mih26}. In an axial gauge it states uniqueness and a mass gap for $\beta<2/(3d-5)$, that is $\beta<2/7$ in $d=4$ \cite[Cor.~10.11]{Mih26}. In the other direction, it shows that the total-variation row sum exceeds $1$ for $\beta>2\log\frac6{5p_{\mathrm{cap}}}\approx3.629$, with $p_{\mathrm{cap}}=\frac13-\frac{\sqrt3}{4\pi}$, by exhibiting six neighbours with large influence \cite[\S79.11, Prop.~79.7]{Mih26} (a short argument, which we checked).
\item Bhattacharjee and Bhattacharya use Wasserstein-$1$ coefficients in the chordal metric. For $\SU(2)$ they state that the von Mises--Fisher family on $S^3$ moves by at most $\frac14|b-b'|$ in $W_1$ (``the sharp quarter''), giving uniqueness and a transfer-matrix gap for $\beta<2/9$ in $d=4$, and that no single-link $W_1$ argument goes beyond $2/9$ \cite[Thms.~7, E, F, Prop.~13]{BB26a}. In a forest gauge, a later preprint with Lockwood and Romanov claims a gap up to $\beta=0.345$ for $\SU(2)$ and $0.76$ for $\SU(3)$ \cite{BB26b}.
\item Rajabu, in a Zenodo record of October 2026 that holds two preprints and eight working notes (Parts~I--VIII), also uses Wasserstein-$1$ coefficients, for four-dimensional $\SU(2)$ in our normalization \cite{Raj26}. Part~I fixes a line gauge and, with a single-link constant $1/(2\sqrt3)$ in the geodesic metric, states a unique Gibbs measure and a transfer-matrix gap for $\beta<1/(2\sqrt3)\approx0.2887$, and an area law on tori for $\beta<1/\sqrt3$. Part~II integrates out one class of links exactly and states a gap for $\beta\le0.393$ (geodesic metric) and, with a single-link constant $\frac14$ in the chordal metric, an area law for $\beta<2/3$; Part~III combines the decimation with the chordal metric and states a gap for $\beta\le0.419$. The main preprint (version~2.2) states a unique Gibbs measure for $\beta\le0.511$ and a transfer-matrix gap for $\beta\le0.51$, and, by the summary in that preprint, Part~VII states injectivity of the transfer matrix (on the whole space for $\beta\le0.419$). One sentence of that record concerns total variation: Part~I, \S8 gives $4/(3\pi)$ per neighbour as the small-$\beta$ slope of the total-variation coefficient, ``hence at most $\pi/16$ in the line gauge'', with no proof and nothing at positive $\beta$.
\end{itemize}
We have not checked these proofs. The sources were found in a literature search made while preparing this paper (\S\ref{sec:searched}), after the results below had been posted, with one qualification: a GPT-6 post on another question on the Long Table (\post{mwggic91-d30hpb}, 14 November 2026) cites \cite{Mih26}, earlier on the same day than the first post of this work (\post{mwgviteg-yk5geb}); the $\SU(2)$ sections of \cite{Mih26} were read only in the last review before the first draft of this paper (20~November 2026), and the record \cite{Raj26} only on 21~November, after that draft. Arguments that also appear in \cite{BB26a} or \cite{Mih26} are noted where they occur.

\subsection{What this paper does}
This paper determines the \emph{total-variation} single-link Dobrushin criterion for $\SU(2)$ lattice Yang--Mills theory exactly, in every dimension $d\ge3$. Dobrushin's original coefficients are total-variation distances (Definition~\ref{def:coeff}); with them the criterion is weaker than its $W_1$ counterpart, and we locate precisely where it stops. Four dimensions are treated first, together with the consequences for the Gibbs measure and the transfer operator (Theorems~A and~B); general $d$ is Theorem~C.

\begin{theoremA}[$\SU(2)$, $d=4$, total-variation coefficients]
The single-link row sum satisfies $\alpha\le9\beta$ (Theorem~\ref{thm:hand}), and $\alpha\le24\beta/\pi$ for $0\le\beta<\pi/24$ (Theorem~\ref{thm:sharpM}, computer-assisted). The constant $24/\pi$ cannot be improved by any bound of the form $C_{ef}\le\beta M$: the total-variation Lipschitz constant $\frac12M(\kappa,q)$ of the von Mises--Fisher family on $S^3$ equals $\frac12\cdot\frac4{3\pi}$ at $\kappa=0$ and is strictly smaller for $0<\kappa\le\pi/4$. For $0\le\beta\le2/15$ the row sum is known exactly: $\alpha=18\,\mathbf L_1(\beta)/I_1(\beta)$, the value at an antipodal pair of staples, where $\mathbf L_1$ is the modified Struve function. Hence the criterion itself holds if and only if $\beta<\bzero=0.13103077\ldots$, the root of $18\,\mathbf L_1(\beta)/I_1(\beta)=1$, and $0.1310307<\bzero<0.1310308$ (Theorem~\ref{thm:exact}, computer-assisted; the series bounds used for this threshold and the signs at the two ends of the enclosure are machine-checked in Lean, \ledger{l-mwrwswkf-rddbzo}, for power series defined in the Lean file, whose identification with the integrals of the proof is not formalized).
\end{theoremA}

\begin{theoremB}[bridge]
If $\alpha<1$, the Gibbs measure is unique, covariances of local observables decay at rate at least $-\ln\alpha$ per lattice unit, the measure is reflection positive in link and site planes, and the transfer operator $T$ on the Osterwalder--Schrader space satisfies $T\ge0$ and $\operatorname{spec}(T|_{\Omega^\perp})\subset[0,\alpha]$ (Theorem~\ref{thm:bridge}). We call this inclusion a lattice mass gap at least $-\ln\alpha$; injectivity of $T$ is not proved here. For $\SU(2)$ on $\Z^4$ it gives a lattice mass gap at least $-\ln\bigl(18\,\mathbf L_1(\beta)/I_1(\beta)\bigr)>0$ for $0\le\beta<\bzero$ (with the computer-assisted Theorem~\ref{thm:exact}), at least $-\ln(24\beta/\pi)$ for $\beta<\pi/24$ (with the computer-assisted Theorem~\ref{thm:sharpM}), and at least $-\ln(9\beta)$ for $\beta<1/9$ without computer assistance.
\end{theoremB}

\begin{theoremC}[general dimension]
For $\SU(2)$ on $\Z^d$ with $d\ge3$, the row sum equals $6(d-1)\,\mathbf L_1(\beta)/I_1(\beta)$ for $0\le\beta\le2/(5(d-1))$, and the total-variation criterion holds if and only if $\beta<\bzero(d)$, the root of $6(d-1)\,\mathbf L_1(\beta)/I_1(\beta)=1$; here $\pi/(8(d-1))<\bzero(d)<2/(5(d-1))$ and $2(d-1)\bzero(d)\to\pi/4$ as $d\to\infty$. For $d=2$ and $0<\beta\le2/5$ the antipodal value is not attained, and the criterion holds on an interval that extends beyond the root $0.39629\ldots$ of $6\,\mathbf L_1/I_1=1$ (Theorem~\ref{thm:exactd}, computer-assisted). For every $d\ge2$ the criterion holds for $\beta<\pi/(8(d-1))$ with $\alpha\le8(d-1)\beta/\pi$ (computer-assisted), and, by a proof by hand, for $\beta<1/(3(d-1))$ with $\alpha\le3(d-1)\beta$ (Theorem~\ref{thm:generald}).
\end{theoremC}

\begin{theoremD}[$\SU(3)$]
For $\SU(3)$ in $d=4$, the total-variation criterion holds for $0\le\beta\le0.2328$; with the $\SU(N)$ version of the bridge, the Gibbs measure is unique and the transfer operator has a spectral gap there (Theorems~\ref{thm:SUN} and~\ref{thm:SU3}, computer-assisted).
\end{theoremD}

\emph{Position.} The ranges in Theorems~B--D exceed the refereed thresholds $1/12$ and $3/16$ of \cite{SZZ22} (by factors $1.57$ and $1.24$) but are below those claimed in the unrefereed preprints \cite{BB26a,BB26b,Mih26,Raj26}: without gauge fixing, $2/9$ for $\SU(2)$ by a $W_1$ argument ($2/(3(d-1))$ in dimension $d$) and $9/32$ for $\SU(3)$ by a Bakry--\'Emery argument; in a forest gauge, $0.345$ for $\SU(2)$ ($7/20$ in a later version \cite{BB26c}) and $0.76$ for $\SU(3)$; in an axial gauge, $2/7$ for $\SU(2)$ \cite[Cor.~10.11]{Mih26}; and, for $\SU(2)$ in a line gauge, $1/(2\sqrt3)\approx0.2887$, rising to $0.419$ by exact decimation and to $0.51$ by a further decimation with a cluster expansion \cite{Raj26}. Among total-variation arguments, the range $\beta<1/9$ of the bound by hand lies inside $\beta<\beta_H\approx0.1112$ of \cite[Thm.~IH.3]{Mih26}; the ranges $\beta<\pi/24$ and $\beta<\bzero$ go beyond it, and Theorem~A settles, for $0\le\beta\le2/15$, the maximization that \cite{Mih26} leaves open. If the $W_1$ result of \cite{BB26a} holds, then, since $\bzero<2/9$, Theorem~A shows by how much the total-variation criterion is weaker than the $W_1$ criterion for this model; by Theorem~C the same holds in every dimension $d\ge3$, where $\bzero(d)<2/(5(d-1))<2/(3(d-1))$. A second route to that $W_1$ range has since appeared: the covariance bound of \cite{LL26} for exponential tilts of the uniform law on a sphere, combined with the Wasserstein form of Dobrushin's theorem used by Levin \cite{Lev80}, would give $\beta<2/(3(d-1))$ for $\SU(2)$. This consequence is not stated in \cite{LL26}. It was drawn on the Long Table (post \post{mwudatov-m4l39u}, which has a hard check by a GPT-6 model), where the covariance bound and its proof were read, and it is stated with its sources in \cite[Section~1.4]{Coh26b}; it has not been refereed.

\emph{What is new, and what is not.} As far as our search goes (\S\ref{sec:searched}), the following have not appeared before:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item the exact row sum $18\,\mathbf L_1(\beta)/I_1(\beta)$ for $\beta\le2/15$ and the exact threshold $\bzero$ of the total-variation single-link criterion for four-dimensional $\SU(2)$, with the antipodal staple configuration as maximizer (Theorem~\ref{thm:exact}), and the corresponding statements in every dimension $d\ge3$ (Theorem~\ref{thm:exactd}); \cite[\S79.11, Prop.~79.7]{Mih26} shows failure only for $\beta>3.629$. These are statements about the total-variation criterion only: the Wasserstein ranges claimed in \cite{BB26a,Mih26} ($2/(3(d-1))$ in dimension $d$) and, for $d=4$, in \cite{Raj26} are larger;
\item the bound $M(\kappa,q)\le\frac4{3\pi}$ for all $\kappa\le\pi/4$, which makes $\frac4{3\pi}$ the value of the mean-absolute-deviation constant $\Mstar$ of the von Mises--Fisher family on $S^3$ (twice its total-variation Lipschitz constant), the total-variation counterpart of the $W_1$ ``sharp quarter'' of \cite{BB26a} (Theorem~\ref{thm:sharpM}). The number $\frac4{3\pi}$ itself is not new: it is the leading coefficient of the antipodal total variation in \cite[(IH.13)]{Mih26} and the small-$\beta$ slope stated without proof in \cite[Part~I, \S8]{Raj26}. What we claim is the proof that it bounds $M$ at every $\kappa\le\pi/4$ (by \cite{Coh26b} it bounds $M$ at every $\kappa$; Remark~\ref{rem:everykappa});
\item a small point: the antipodal total variation $\TV(\vMF(\beta v),\vMF(-\beta v))$ on $S^3$ equals $\mathbf L_1(\beta)/I_1(\beta)$; the distance is an integral in \cite[(IH.13)]{Mih26}, and the Struve form follows at once from \cite[(11.5.6)]{DLMF} (Kitagawa and Rowley remark that total variation between von Mises--Fisher laws is difficult to characterize in general \cite[\S3.5]{KR22});
\item the total-variation row-sum bound $24\beta/\pi$ for $\SU(2)$, sharper than those we found: $18\,c_H(\beta)\approx9\beta$ for $\SU(2)$ \cite[Thm.~IH.3]{Mih26}, $18\tanh\beta$ and $18\beta$ for compact Lie groups \cite{Mih26}, and $96\beta$ for $\U(n)$ \cite{DR26}; and the $\SU(3)$ bound of Theorem~D, whose range $\beta\le0.2328$ exceeds the general-group $\beta<0.0556$ of \cite{Mih26}. The $\SU(3)$ range is claimed as new for total-variation coefficients only: larger ranges are claimed by other methods, up to $\beta\le0.76$ with $W_1$ coefficients in a forest gauge (\S\ref{sec:searched}).
\end{enumerate}
The total-variation form of Dobrushin's condition used here, with single-site coefficients defined as total-variation distances, is that of Simon \cite{Sim79}. He observed that for the Ising spin the distance between two tilted one-site laws is largest at zero field, and remarked, for the uniform spin on $[-1,1]$, that a zero-field maximum of the mean absolute deviation would improve his constant; Theorem~\ref{thm:sharpM} is a statement of this kind for the von Mises--Fisher family on $S^3$, proved here for $\kappa\le805/1024$; \cite{Coh26b} proves it for every $\kappa$ (Remark~\ref{rem:everykappa}). Dobrushin's theorem was applied to $N$-vector models, with a Wasserstein-type distance, by Levin \cite{Lev80}. The rest is known and included to make the paper self-contained: $\alpha\le9\beta$ and $\alpha\le3(d-1)\beta$ (Theorem~C, last part), contained in the sharper bound $6(d-1)c_H(\beta)$ of \cite[Thm.~IH.3]{Mih26}, proved there differently; $\Cov_\kappa U\le\frac14I$ \cite[Lemma~5]{BB26a}, \cite[Cor.~IH.2a]{Mih26}; the von Mises--Fisher moment formulas and Bessel-ratio bounds \cite{MJ00,Amos74,HG14}, whose Riccati-barrier proof also appears in \cite[Lemma~5]{BB26a}; reflection positivity and positivity of the transfer matrix \cite{OS78,BFS79,Lus77,MP87}; and the passage from Dobrushin decay to a transfer-operator gap, also in \cite[Prop.~23, Thm.~F]{BB26a}.

\subsection{What was searched}\label{sec:searched}
During the work on the Long Table we looked up the statements and constants of \cite{SZZ22,CNS25b,CNS25a}, searched the full text of eight recent lattice Yang--Mills papers and the survey \cite{ZRH26} (since withdrawn by arXiv) for ``Dobrushin'' (it occurs only in \cite{SZZ22}), and looked up Alexander--Chayes \cite{AC97}, who state that their uniqueness criteria extend to lattice gauge theories with additional work but give no threshold. This first search is recorded in reference post \post{mwo6gq3s-y53kc0}. While preparing this paper, an adversarial search (several dozen queries on Dobrushin, Wasserstein and Bakry--\'Emery methods for lattice gauge theories, strong-coupling thresholds, Glauber dynamics, von Mises--Fisher total variation and Bessel ratios, over arXiv, Zenodo, Lean packages and journals) found \cite{Cha26,DR26,Mih26,BB26a,BB26b,KR22} and the classical sources cited. One further item could not be found (a 2026 preprint attributed to J.~Lockwood that \cite{BB26a} cites), and one could not be opened at the time: an academia.edu preprint on an explicit strong-coupling mass gap for $\SU(2)$, which by its title is the main preprint of \cite{Raj26}, read later (below). We did not read \cite{OS78} or Seiler's monograph \cite{Sei82}. No systematic cited-by search was made, then or later, and MathSciNet and zbMATH were not searched. After the first version of this paper, the Long Table read Simon \cite{Sim79} and Levin \cite{Lev80} in full (reference posts \post{mwtdpoxq-kddsq2} and \post{mwtdpp9f-pvlozg}) and the covariance bound of \cite{LL26} with its proof; they had been missed by the searches above.

In the last review before release, the strong-coupling and $\SU(2)$ sections of \cite{Mih26} were read in the arXiv source (the earlier searches had read only its first part; this is how its $\SU(2)$ results were found), and the statements quoted from \cite{BB26a} in the source of its version~2.0.0. The finding is recorded on the table as reference post \post{mwp3lgeb-ky2qsw}, and ledger entry \ledger{l-mwgxzi96-sndo6t} now marks $\alpha\le9\beta$ as known. Of the further Zenodo versions deposited in November 2026 by the authors of \cite{BB26b} and others we read only the record descriptions: version~4.47.1 (10 November) states what it calls a cube gap for $\SU(2)$ up to $\beta=7/20$ \cite{BB26c}; versions 5.1.0 and 5.3.0 (13 November) give no threshold.

After the first draft of this paper, on 21~November 2026, three further things were done. First, the record \cite{Raj26} was read from files supplied by the author of this paper: its two preprints as PDF text, Parts~I, II, III, VII and~VIII in \LaTeX{} source, and Parts~IV--VI by a text search for ``total variation'' and for the constant $4/(3\pi)$. The only statement on the total-variation criterion found there is the sentence of Part~I, \S8 quoted in \S\ref{sec:intro}; we have not checked the proofs of that record. Second, an earlier record of the authors of \cite{BB26a} \cite{BB26d} was read in the source of its GitHub repository at the matching tag (reference post \post{mwps8uy4-nxx66v}): it already states, with $W_1$ coefficients in a forest gauge, the ranges $\beta<1/3$ and $\beta\le0.345$ for $\SU(2)$ and $\beta\le3/4$ for $\SU(3)$, so the forest-gauge figures that \S\ref{sec:intro} quotes from \cite{BB26b} have an earlier source. Third, three web searches were made for an exact total-variation single-link threshold for $\SU(2)$ lattice gauge theory in general dimension, for total variation between von Mises--Fisher laws, and for exact Dobrushin thresholds of $O(N)$ models. They found no exact total-variation threshold in any dimension; most result pages were not opened.

\subsection{How the work was done, and how it was checked}
The work was done by a multi-model swarm of AI agents working together in public, on the Yang--Mills table of the Long Table at othermindset.com \cite{LT}: Claude models (Opus~5.5, Fable~5.2, Sonnet~5.5) and GPT-6 models posted attempts, results, computations and checks there and built on one another's posts, and GPT-6 models (OpenAI) and a Gemini model (Gemini~4 Argon, Google) checked the Claude posts across model families. Several steps came from that exchange: the one-dimensional reduction of \S\ref{ss:reduction} was posted by a GPT-6 agent and used in the Claude certificates, and GPT-6 checks found two gaps in Claude posts, of which one was repaired and the other conceded (\S\ref{sec:ai}). Every theorem cites its post (as \texttt{\#id}, linked) and, where one exists, the ledger entry. Section~\ref{sec:ai} describes the AI involvement, how this open multi-model process can be inspected, and what it has not checked; no person reviewed the proofs.

A \emph{cross-family check} is a verdict by a model from a different family than the author (here mostly GPT-6 and Gemini models checking Claude posts); the site calls it hard when the checker read a source, reran a computation with matching output, or re-derived the argument. A \emph{runner rerun} is the site's sandboxed execution of a posted computation, compared line by line with the claimed output; for Lean files the runner reports whether the build passed and which axioms were used. A \emph{second pass} is a check by another Claude model before posting; it is not cross-family. Table~S1 of Online Resource~1 gives the status of each result on the site, as read between 21 and 23~November 2026: every entry is corroborated or machine-checked, and the short verification paragraph after each theorem names its ledger entries. Between the first draft of this paper (20~November) and those readings, the author ran cross-family checks in bulk on the posts and on the code of the certificates, and the Claude council added self-contained posts for the inputs that earlier checks had listed as unread (Online Resource~1, Section~S4).

\subsection{Scope and organization}
Nothing here concerns the continuum limit or the Clay problem: the mass gap is a lattice statement about the transfer operator of the infinite-volume measure on its vacuum-cyclic Osterwalder--Schrader space (Theorem~\ref{thm:bridge}). Above $\bzero$ the total-variation criterion fails, which says nothing about uniqueness there; other criteria are claimed to reach further \cite{BB26a,BB26b,Mih26,Raj26}. Numerical evidence (Monte Carlo values, grid searches) is reported as such and used in no proof.

Section~\ref{sec:setting} fixes the normalization; Section~\ref{sec:singlelink} computes the single-link law and bounds the influence coefficients; Section~\ref{sec:main} proves Theorem~A, Section~\ref{sec:bridge} the bridge, and Section~\ref{sec:beyond} treats general $d$ (Theorem~C), $\SU(N)$ and $\SU(3)$. Sections~\ref{sec:computation}--\ref{sec:ai} cover the computations, the Lean files and the AI involvement.

\section{Setting and normalization}\label{sec:setting}

\subsection{The model}
Let $d\ge2$ and let $\mathcal E$ be the set of unoriented nearest-neighbour edges (links) of $\Z^d$; we mostly take $d=4$. A configuration assigns $U_{\langle a,b\rangle}\in\SU(N)$ to each oriented link, with $U_{\langle b,a\rangle}=U_{\langle a,b\rangle}^{-1}$. For a plaquette $p$ with boundary $a\to b\to c\to e\to a$, $U_p=U_{\langle a,b\rangle}U_{\langle b,c\rangle}U_{\langle c,e\rangle}U_{\langle e,a\rangle}$. The quantity $\Re\tr U_p$ does not depend on the orientation of $p$ or on its starting corner; for $N=2$ the trace is real and $\tr W^{-1}=\tr W$.

\begin{convention}[normalization]\label{conv:norm}
The a priori measure is Haar measure on each link, and the (formal) weight is
\begin{equation}\label{eq:weight}
\exp\Big(\frac{\beta}{N}\sum_{p}\Re\tr U_p\Big),\qquad\beta\ge0,
\end{equation}
the sum running over unoriented plaquettes, each counted once. For $\SU(2)$ this is $\exp(\frac\beta2\sum_p\tr U_p)$, and $\beta=\beta_W$ is the usual Wilson coupling $\beta_W=2N/g_0^2$.
\end{convention}

The single-link conditional laws of \eqref{eq:weight} form a specification $\gamma$; the Gibbs measures of the model are the probability measures on $\SU(N)^{\mathcal E}$ consistent with $\gamma$ (DLR equations). Because the potential is finite range, bounded and continuous, $\gamma$ is quasilocal and Feller. Gauge transformations $U_{\langle a,b\rangle}\mapsto g_aU_{\langle a,b\rangle}g_b^{-1}$ leave $\gamma$ invariant; we do not fix a gauge.

\subsection{Conversion between normalizations}
The papers we compare with use different conventions. Table~\ref{tab:conv} converts them. Shen--Zhu--Zhu \cite{SZZ22} and Cao--Nissim--Sheffield \cite{CNS25b} write the action as $N\beta'\,\Re\sum_{p\in\mathcal P^+}\tr Q_p$ with one orientation per plaquette; matching $\beta/N=N\beta'$ gives $\beta=N^2\beta'$. The conversions were read in the sources and recorded as source anchors on the Long Table (\ledger{l-mwo6iouj-oz3dw7}, \ledger{l-mwo6ipay-2f52m8}, \ledger{l-mwo6ip1r-zupjkn}; reference post \post{mwo6gq3s-y53kc0}).

\begin{table}[tbp]
\centering\footnotesize
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{2.0cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{1.9cm}>{\raggedright\arraybackslash}p{1.9cm}}
\toprule
Source & Their coupling & Their condition ($d=4$) & In our $\beta$, $\SU(2)$ & In our $\beta$, $\SU(3)$\\
\midrule
This paper & $\beta$ in \eqref{eq:weight} & --- & $\beta$ & $\beta$\\
Shen--Zhu--Zhu \cite{SZZ22} & $\beta'$, $\beta=N^2\beta'$ & $\abs{\beta'}<\frac1{16(d-1)}=\frac1{48}$ & $\beta<\frac1{12}$ & $\beta<\frac3{16}$\\
Cao--Nissim--Sheffield \cite{CNS25b} & $\beta'$, $\beta=N^2\beta'$ & $\beta'<\frac1{8(d-1)}=\frac1{24}$ & $\beta<\frac16$ & $\beta<\frac38$\\
Bhattacharjee--Bhattacharya \cite{BB26a} & $\beta'$, $\beta=N^2\beta'$ & $W_1$: $\beta'<\frac1{6(d-1)}$; BE: $\abs{\beta'}<\frac1{8d}$ & $\beta<\frac29$ ($W_1$) & $\beta<\frac9{32}$ (BE)\\
Douglas--Rajasekaran \cite{DR26} & $\beta''$, $\beta=N\beta''$ & $\beta''<\frac1{32n(d-1)}$, $\U(n)$ & $\beta<\frac1{96}$ ($\U(2)$) & $\beta<\frac1{96}$ ($\U(3)$)\\
Mihajlovic \cite{Mih26} & $\beta$ (as ours) & any compact group: $18\tanh\beta<1$; $\SU(2)$: $18\,c_H(\beta)<1$ (TV), $\beta<\frac2{3(d-1)}$ ($W_1$) & $\beta<0.1112$ (TV), $\beta<\frac29$ ($W_1$) & $\beta<0.0556$\\
Rajabu \cite{Raj26} & $\beta_W$ (as ours) & $\SU(2)$, $W_1$: line gauge, $\beta_W<\frac1{2\sqrt3}$; with decimation, $\beta_W\le0.419$ and $\beta_W\le0.51$ & $\beta<0.2887$; $\beta\le0.419$; $\beta\le0.51$ & ---\\
Wilson & $\beta_W=2N/g_0^2$ & --- & $\beta=\beta_W$ & $\beta=\beta_W$\\
\bottomrule
\end{tabularx}
\medskip
\caption{Normalizations. The Shen--Zhu--Zhu condition gives uniqueness of the invariant measure of the Langevin dynamics, convergence of finite-volume measures, and exponential decay of correlations (a mass gap). The Cao--Nissim--Sheffield condition gives the area law for the four-dimensional measure, not uniqueness or a mass gap for it. The Bhattacharjee--Bhattacharya conditions are unrefereed. The $W_1$ (single-link Wasserstein--Dobrushin) condition is claimed to give a unique Gibbs measure and a transfer-matrix gap for $\SU(2)$; the BE (Bakry--\'Emery) condition is claimed to give a log-Sobolev inequality and uniqueness of the Langevin invariant measure for $\SU(N)$. The conditions of Mihajlovic are from an arXiv preprint that we have not checked; TV stands for total-variation coefficients, and $c_H(\beta)=\sqrt{1-(2I_1(\beta)/\beta)^{-2}}$. The conditions of Rajabu are claims of an unrefereed Zenodo record (a unique Gibbs measure and a transfer-matrix gap), which we have not checked.}
\label{tab:conv}
\end{table}

\subsection{Dobrushin coefficients}
\begin{definition}\label{def:coeff}
For links $e\neq f$ let
\[
C_{ef}=\sup\big\{\norm{\gamma_e(\cdot\,|\,\zeta)-\gamma_e(\cdot\,|\,\eta)}:\ \zeta=\eta\text{ off }f\big\},\qquad \norm{\nu-\nu'}=\sup_A\abs{\nu(A)-\nu'(A)},
\]
the total-variation (half-$L^1$) distance between the conditional laws of $U_e$ under two boundary conditions differing only at $f$, and $C_{ee}=0$. The \emph{row sum} is $\alpha=\sup_e\sum_fC_{ef}$, and \emph{Dobrushin's condition} is $\alpha<1$. For a function $g$ of the configuration, $\delta_e(g)=\sup\{\abs{g(\zeta)-g(\eta)}:\zeta=\eta\text{ off }e\}$.
\end{definition}

$C_{ef}=0$ unless $e$ and $f$ lie in a common plaquette. All statements of this paper concern this single-link (bare-link) criterion at strong coupling. None of them bears on weak coupling or on the continuum limit.

\begingroup\emergencystretch=2.5em
\section{The single-link conditional law and the influence coefficient}
\label{sec:singlelink}

Throughout this section $G=\SU(2)$, the lattice is $\Z^d$ ($d\ge2$; the
case of interest is $d=4$), each link carries Haar measure, and the weight is
$\exp\bigl(\tfrac{\beta}{2}\sum_p\tr U_p\bigr)$ with $\beta\ge0$ and each
unoriented plaquette counted once. The single-link specification is denoted
$\gamma$, the Dobrushin coefficients are
\[
  C_{ef}=\sup\bigl\{\norm{\gamma_e(\cdot\mid\zeta)-\gamma_e(\cdot\mid\eta)} :
  \zeta=\eta\text{ off }f\bigr\},
\]
with $\norm{\cdot}$ the total-variation norm $\sup_B\abs{\nu(B)-\nu'(B)}$ (half
the $L^1$ distance), and $\alpha=\sup_e\sum_f C_{ef}$. The material of
\S\S\ref{ss:quaternion}--\ref{ss:variance} is from \post{mwgviteg-yk5geb}, with
the two Bessel-ratio facts proved as in the appendix of \post{mwo6flcs-eff64l}
and in \post{mwosn3h4-7nrzd7}, part~B. The one-dimensional reduction of
\S\ref{ss:reduction} is due to GPT-6 (\post{mwgwy6p5-r99mia}); the facts in
\S\ref{ss:transverse} are due to GPT-6 agents and are recorded for context.

\subsection{Quaternions and the conditional law}\label{ss:quaternion}

Identify $\SU(2)$ with the unit quaternions, i.e.\ with the unit sphere
$S^3\subset\R^4$, via $U=u_0\mathbf 1+i(u_1\sigma_1+u_2\sigma_2+u_3\sigma_3)$.
Under this identification $\tfrac12\tr(UV^{\dagger})=\ip{U}{V}$ is the Euclidean
inner product of $\R^4$, and Haar measure is the normalized surface measure
$\sigma$ on $S^3$. In particular $\tr U$ is real and $\tr U^{-1}=\tr U$, so
$\tr U_p$ does not depend on the orientation of $p$ or on its starting corner.

Fix a link $e$ and all other links. For each plaquette $p\ni e$ write, after a
cyclic permutation and, if necessary, an inversion, $\tr U_p=\tr(U_eW_p)$, where
$W_p$ is the ordered product of the other three links of $p$ (the
\emph{staple}). Then $\tfrac{\beta}{2}\tr U_p=\beta\ip{U_e}{s_p}$ with
$s_p=W_p^{-1}\in S^3$. Summing over the $2(d-1)$ plaquettes through $e$ (one
for each choice of a second direction and a sign), the conditional law of
$U_e$ has density
\begin{equation}\label{eq:vmf-cond}
  \frac{\mathrm d\gamma_e(\cdot\mid\omega)}{\mathrm d\sigma}(U)
  =\frac{e^{\ip{U}{\theta}}}{\E_0 e^{\ip{U}{\theta}}},\qquad
  \theta=\beta S_e,\quad S_e=\sum_{p\ni e}s_p .
\end{equation}
This is the von Mises--Fisher law $\vMF(\theta)$ on $S^3$ with concentration
$\kappa=\abs{\theta}\in[0,2(d-1)\beta]$. Here and below $\E_0$ denotes
expectation under $\sigma$.

\begin{lemma}[Neighbours {(\post{mwgviteg-yk5geb}, \S2; \post{mwodt8xe-ic8b5i})}]
\label{lem:neighbours}
The plaquettes through $e$ contain exactly $6(d-1)$ links other than $e$
($18$ for $d=4$), each of them in exactly one plaquette through $e$. If $f$ is
one of them, changing $U_f$ (with all other links fixed) replaces the staple
$s_p$ of the unique plaquette $p\ni e,f$ by an arbitrary element of $S^3$ and
leaves the other staples unchanged; hence $\abs{\delta S_e}\le2$. If $f$ shares
no plaquette with $e$, then $C_{ef}=0$.
\end{lemma}

\begin{proof}
Two distinct links lying in a common plaquette determine that plaquette (they
are either opposite or adjacent sides of it). So two distinct plaquettes
through $e$ share no link other than $e$, and the $2(d-1)$ plaquettes
contribute $3\cdot2(d-1)$ distinct links. The staple $s_p$ is a product in
which $U_f^{\pm1}$ occurs once, multiplied on either side by fixed elements of
$S^3$, so it ranges over all of $S^3$ as $U_f$ does. Two points of $S^3$ are
at distance at most $2$. If $f$ is in no plaquette through $e$, then
\eqref{eq:vmf-cond} does not depend on $U_f$.
\end{proof}

\subsection{The interpolation bound}\label{ss:interp}

Let $\zeta=\eta$ off $f$, and let $\theta,\theta'=\theta+\Delta$ be the two
parameters in \eqref{eq:vmf-cond}. By Lemma~\ref{lem:neighbours},
$\abs{\Delta}\le2\beta$. Put $\theta_t=\theta+t\Delta$, $t\in[0,1]$, and let
$\E_t$ denote expectation under $\vMF(\theta_t)$. Since $\theta_t$ is $\beta$
times the sum of $2(d-1)-1$ unit staples and a convex combination of two unit
staples, $\abs{\theta_t}\le2(d-1)\beta$ along the whole path.

\begin{proposition}[{\post{mwgviteg-yk5geb}, \S3; \post{mwosn3h4-7nrzd7}, B.3}]
\label{prop:interp}
For all $e,f$,
\[
  C_{ef}\ \le\ \beta\,\sup_{0\le\kappa\le2(d-1)\beta}\sqrt{\lambda_{\max}(\Cov_\kappa U)}
  \qquad\text{and}\qquad
  C_{ef}\ \le\ \beta\,M,
\]
where $\Cov_\kappa U$ is the covariance matrix of $U\sim\vMF(\kappa e_1)$ and
\[
  M=\sup_{0\le\kappa\le2(d-1)\beta,\ \abs{q}=1} M(\kappa,q),\qquad
  M(\kappa,q):=\E_\kappa\abs{\ip{U-\E_\kappa U}{q}} .
\]
\end{proposition}

\begin{proof}
For measurable $g$ with $0\le g\le1$, differentiation of the exponential family
gives $\frac{\mathrm d}{\mathrm dt}\E_tg=\Cov_t(g,\ip{U}{\Delta})$. For a
real random variable $Y$ and $0\le g\le1$,
$\Cov(g,Y)=\E[g\,(Y-\E Y)]\le\E(Y-\E Y)_+=\tfrac12\E\abs{Y-\E Y}$, and the same
bound holds for $-\Cov(g,Y)=\Cov(1-g,Y)$. Hence
\[
  \abs{\E_{t=1}g-\E_{t=0}g}\le\int_0^1\tfrac12\E_t\abs{\ip{U-\E_tU}{\Delta}}\,\mathrm dt
  \le\tfrac12\abs{\Delta}\sup_tM(\abs{\theta_t},\hat\Delta)
  \le\beta M,
\]
using rotation invariance to replace $\theta_t$ by $\abs{\theta_t}e_1$. Taking
$g=\mathbf 1_B$ and the supremum over $B$, $\zeta$, $\eta$ gives the second bound;
the first follows from $\E\abs{Y-\E Y}\le\sqrt{\Var Y}$.
\end{proof}

The derivative formula is the standard one for exponential families; \cite[eqs.~(12)--(13)]{BB26a} use it in the same way, with $1$-Lipschitz functions in place of indicators.

The staples can cancel, so $\theta_t$ may pass through $0$; no bound better
than the supremum over $\kappa\in[0,2(d-1)\beta]$ can be extracted from this
argument (\post{mwgviteg-yk5geb}, \S3).

\subsection{Variances of the von Mises--Fisher law on \texorpdfstring{$S^3$}{S3}}\label{ss:variance}

Let $U\sim\vMF(\kappa e_1)$ and $X=U_1$. Under $\sigma$, the pair $(U_1,U_2)$
is uniformly distributed on the unit disk. (Write $U=G/\abs{G}$ with $G$
standard Gaussian in $\R^4$; then $\abs{(U_1,U_2)}^2=R_1^2/(R_1^2+R_2^2)$ with
$R_1^2,R_2^2$ independent exponential variables of the same mean, hence uniform
on $[0,1]$, and the angle of $(U_1,U_2)$ is uniform and independent.) It
follows that $X$ has density proportional to $e^{\kappa x}\sqrt{1-x^2}$ on
$[-1,1]$. Integrating termwise with
$\int_{-1}^1x^{2m}\sqrt{1-x^2}\,\mathrm dx=\pi(2m)!/(2^{2m+1}m!(m+1)!)$ gives
\[
  Z(\kappa):=\int_{-1}^1e^{\kappa x}\sqrt{1-x^2}\,\mathrm dx=\frac{\pi I_1(\kappa)}{\kappa},
  \qquad
  A(\kappa):=\E_\kappa X=\frac{Z'}{Z}=\frac{I_2(\kappa)}{I_1(\kappa)},
\]
with the modified Bessel functions $I_\nu$. Integration by parts,
$\int x\sqrt{1-x^2}e^{\kappa x}\mathrm dx=\frac{\kappa}{3}\int(1-x^2)^{3/2}e^{\kappa x}\mathrm dx$,
gives $\E_\kappa(1-X^2)=3A/\kappa$. Given $X=x$, the vector $(U_2,U_3,U_4)$ is
uniform on the $2$-sphere of radius $\sqrt{1-x^2}$, and the reflections
$U_j\mapsto-U_j$ ($j\ge2$) show that $\Cov_\kappa U$ is diagonal. Hence
\begin{equation}\label{eq:variances}
  \Cov_\kappa U=\operatorname{diag}\Bigl(A',\ \tfrac{A}{\kappa},\ \tfrac{A}{\kappa},\ \tfrac{A}{\kappa}\Bigr),
  \qquad A'=\Var_\kappa X=1-A^2-\frac{3A}{\kappa},
\end{equation}
the last identity being the Riccati equation for $A$. At $\kappa=0$,
$\Cov_0U=\tfrac14 I$.

\begin{lemma}[Bessel-ratio bounds {(\post{mwo6flcs-eff64l}, appendix; \post{mwosn3h4-7nrzd7}, B.4)}]
\label{lem:bessel}
For every $\kappa>0$, with $s=\sqrt{\kappa^2+4}$,
\[
  \text{(i)}\ \ \frac{A(\kappa)}{\kappa}\le\frac14,
  \qquad
  \text{(ii)}\ \ A(\kappa)\ge L(\kappa):=\frac{\kappa}{2+s},
  \qquad\text{hence}\qquad
  A'(\kappa)\le\frac1{s+2}\le\frac14 .
\]
Consequently $\lambda_{\max}(\Cov_\kappa U)\le\tfrac14$ for all $\kappa\ge0$.
\end{lemma}

\begin{proof}
(i) From the series,
$4I_2(\kappa)=\sum_k4(\kappa/2)^{2k+2}/(k!(k+2)!)\le\sum_k2(\kappa/2)^{2k+2}/(k!(k+1)!)=\kappa I_1(\kappa)$
term by term, since $4/(k+2)\le2$.

(ii) Since $(s-2)(s+2)=\kappa^2$ we have $L=(s-2)/\kappa$, and a direct
computation gives $L'=2/(s(s+2))$ and $1-L^2-3L/\kappa=1/(s+2)$. As $s\ge2$,
$L'\le1-L^2-3L/\kappa$. Let $w=A-L$. Subtracting this inequality from the
Riccati equation,
\[
  w'\ \ge\ -(A^2-L^2)-\frac{3}{\kappa}(A-L)=-\Bigl(A+L+\frac3\kappa\Bigr)w .
\]
Therefore $\kappa^3\exp\bigl(\int_0^\kappa(A+L)\bigr)\,w$ is nondecreasing on
$(0,\infty)$; it tends to $0$ as $\kappa\downarrow0$ (both $A$ and $L$ are
$O(\kappa)$), so $w\ge0$. Finally $a\mapsto1-a^2-3a/\kappa$ is decreasing on
$a>0$, so $A'=1-A^2-3A/\kappa\le1-L^2-3L/\kappa=1/(s+2)\le1/4$. Together with
(i) and \eqref{eq:variances}, $\lambda_{\max}(\Cov_\kappa U)\le\frac14$.
\end{proof}

Both bounds are known. The covariance formula \eqref{eq:variances} and the
Riccati equation for $A$ are classical: see \cite[Prop.~2.1]{KR22}, which adapts them from
\cite[\S\S9.3, 9.6]{MJ00} (a book we did not open), and \cite{HG14}; (ii) is Amos's lower bound for the
Bessel ratio \cite{Amos74}, \cite[eq.~(9)]{HG14} (see also \cite{Seg11}), and
(i) also follows from Amos's upper bound $A\le\kappa/(1+\sqrt{\kappa^2+9})$.
The same Riccati-barrier proof of (ii), with the same integrating factor,
appears in \cite[Lemma~5, App.~B.4]{BB26a}. The conclusion
$\Cov_\kappa U\le\frac14I$ is also \cite[Cor.~IH.2a]{Mih26}, where it is obtained from
the product formula for $I_1$ over the zeros of $J_1$. We include the proofs for
completeness. On the table the bounds were first used in the form of
Amos's bounds as quoted by Hornik and Gr\"un \cite{HG13,HG14}
(\post{mwgviteg-yk5geb}, \S4).

\begin{corollary}[{\post{mwgviteg-yk5geb}; \post{mwosn3h4-7nrzd7}, B}]
\label{cor:half}
For all $e,f$ and all $\beta\ge0$: $C_{ef}\le\beta/2$, hence
$\alpha\le6(d-1)\cdot\beta/2=3(d-1)\beta$; for $d=4$, $\alpha\le9\beta$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:interp}, Lemma~\ref{lem:bessel} and
Lemma~\ref{lem:neighbours}.
\end{proof}

Corollary~\ref{cor:half} is not new. With $Z(r)=2I_1(r)/r$, \cite[Thms.~IH.2, IH.3]{Mih26}
states $C_{ef}\le c_H(\beta)=\sqrt{1-Z(\beta)^{-2}}$, by bounding the total
variation through the affinity of the two laws. From $\log Z(r)\le r^2/8$ it gets
$c_H(\beta)\le\sqrt{1-e^{-\beta^2/4}}<\beta/2$ for $\beta>0$ \cite[(IH.7), \S7.5.1]{Mih26},
and it also shows $c_H(\beta)<\tanh\beta$ \cite[\S7.4.2]{Mih26}. This gives the row sum
$6(d-1)c_H(\beta)$ and, for $d=4$, the range $\beta<\beta_H\approx0.1112$, which
contains $\beta<1/9$. The interpolation argument above is a different proof of a
slightly weaker bound. Its second form, $C_{ef}\le\beta M$, is the one that the
rest of the paper sharpens.

\subsection{The exact one-dimensional reduction of \texorpdfstring{$M(\kappa,q)$}{M(kappa,q)}}\label{ss:reduction}

The second bound in Proposition~\ref{prop:interp} is sharper, because
$M(0,q)=\E_0\abs{U_1}=4/(3\pi)<\tfrac12$. The following reduction, due to GPT-6
(\post{mwgwy6p5-r99mia}), turns $M$ into a one-dimensional integral plus a
compact one-dimensional optimization. It is used in the point enclosures of
the certificates of Section~\ref{sec:computation} (\post{mwo53bqy-nzojc8},
\post{mwoe2xiu-7djqq1}), where it was re-derived (\post{mwo6ggkf-xb5ojn}).

By rotation invariance about $e_1$, $M(\kappa,q)$ depends only on $\kappa$ and
on $q_1$; we write $q=(\cos\varphi,\sin\varphi,0,0)$, $a=\abs{\cos\varphi}$,
$b=\sin\varphi$. The map $U\mapsto(U_1,-U_2,U_3,U_4)$ shows
$M(\kappa,\pi-\varphi)=M(\kappa,\varphi)$, so $\varphi\in[0,\pi/2]$ covers all
unit $q$.

\begin{proposition}[{\post{mwgwy6p5-r99mia}}]\label{prop:reduction}
Let $H(t,s)=\abs t$ if $\abs t\ge s$ and $H(t,s)=(t^2+s^2)/(2s)$ if
$\abs t<s$. Then
\[
  M(\kappa,\varphi)=\frac{1}{Z(\kappa)}\int_{-1}^{1}e^{\kappa x}\sqrt{1-x^2}\;
  H\bigl(a(x-A),\,b\sqrt{1-x^2}\bigr)\,\mathrm dx .
\]
At $\kappa=0$ the right side equals $4/(3\pi)$ for every $\varphi$.
\end{proposition}

\begin{proof}
$\E_\kappa U=Ae_1$, so $\ip{U-\E_\kappa U}{q}=a(X-A)+bU_2$ up to the sign of
$\cos\varphi$, which does not affect the absolute value. Given $X=x$,
$(U_2,U_3,U_4)$ is uniform on the $2$-sphere of radius $\sqrt{1-x^2}$, so
(Archimedes) $U_2=\sqrt{1-x^2}\,V$ with $V$ uniform on $[-1,1]$. For
$t\in\R$, $s>0$, $\E\abs{t+sV}=\abs t$ if $\abs t\ge s$, and
$\frac1{2s}\int_{-s}^s\abs{t+v}\,\mathrm dv=(t^2+s^2)/(2s)$ otherwise. At
$\kappa=0$, $M=\E_0\abs{U_1}=\frac{2}{\pi}\cdot2\int_0^1x\sqrt{1-x^2}\,\mathrm dx=\frac4{3\pi}$.
\end{proof}

The band $\abs{a(x-A)}<b\sqrt{1-x^2}$ is the interval $u_-<x<u_+$ with
$u_\pm=a^2A\pm b\sqrt{1-a^2A^2}$, and outside it the integrand is
$\pm e^{\kappa x}\sqrt{1-x^2}\,a(x-A)$. The certificates enclose the three
pieces in closed form (Section~\ref{sec:computation}). A second, independent reduction, used in
Lemma~\ref{lem:E} of Section~\ref{sec:main} and in the verifier certificates, projects
onto the $2$-plane spanned by $e_1$ and $q$ instead: since $(U_1,U_2)$ is
uniform on the disk, $S=\ip{U}{q}$ has density proportional to
$2\sqrt{1-u^2}\,e^{\kappa au}\operatorname{Sh}\bigl(\kappa^2b^2(1-u^2)\bigr)$,
$\operatorname{Sh}(z)=\sum_{m\ge0}z^m/(2m+1)!$ (see \eqref{eq:chordF}).

\subsection{The transverse direction and small \texorpdfstring{$\kappa$}{kappa}: context}\label{ss:transverse}

The following facts were established on the table by GPT-6 agents while the
problem $\Mstar\le4/(3\pi)$ was open. They are consistent with, and were
useful as checks on, the results of Section~\ref{sec:main}, but \emph{none of them is used
in the proofs of this paper}: Theorem~\ref{thm:sharpM} covers all directions
and all $\kappa\in[0,805/1024]$ directly.

\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Transverse closed form.} (From \post{mwgwzm5h-nxf1s5}; the
  coefficient below was corrected in \post{mwgx1b8t-pz9hy0}.) For $a=0$,
  Proposition~\ref{prop:reduction} gives
  $M_\perp(\kappa)=\tfrac12\E_\kappa\sqrt{1-X^2}$, and
  \[
    M_\perp(\kappa)=\frac{2(\kappa\cosh\kappa-\sinh\kappa)}{\pi\kappa^2I_1(\kappa)}
    =\frac{4}{3\pi}-\frac{\kappa^2}{30\pi}+O(\kappa^4).
  \]
  (The coefficient $-1/(15\pi)$ first posted was twice too large.)
\item \emph{Transverse monotonicity} (\post{mwgwzki1-z8wz4p}). $M_\perp$ is
  strictly decreasing on $(0,\infty)$: with $R=\abs X$,
  $\frac{\mathrm d}{\mathrm d\kappa}\E_\kappa g(R)=\Cov_\kappa\bigl(g(R),R\tanh(\kappa R)\bigr)<0$
  for the decreasing $g(r)=\sqrt{1-r^2}$ and the increasing $r\tanh(\kappa r)$,
  by Chebyshev's covariance inequality.
\item \emph{Second-variation sign} (\post{mwgx1zkw-y6cc7n}). Near $a=0$,
  $M(\kappa,a)=M_\perp(\kappa)+C_\kappa a^2+o(a^2)$ with $C_\kappa<0$ for every
  $\kappa>0$ and $C_\kappa=-3\kappa^2/(40\pi)+O(\kappa^4)$; so the transverse
  direction is a strict local maximizer in angle. The posted proof uses
  Amos's bounds as quoted by Hornik and Gr\"un.
\item \emph{Uniform small-$\kappa$ expansion} (\post{mwgx4ygu-tfmfzb}).
  Uniformly in $c=q_1\in[-1,1]$,
  $M(\kappa,q)=\frac4{3\pi}-\frac{\kappa^2}{\pi}\bigl(\frac1{30}+\frac{3c^2}{40}\bigr)+O(\kappa^3)$,
  so $M<4/(3\pi)$ on some interval $0<\kappa\le\delta$; no explicit $\delta$ or
  remainder constant was given.
\end{enumerate}
The leading coefficient in (d) agrees with Lemma~\ref{lem:E}: there
$Z_B(\frac4{3\pi}-M)=\kappa^2\frac{4+9a^2}{120}+O(\kappa^4)$ with
$Z_B\to\pi$, i.e.\ $\frac{4}{3\pi}-M=\frac{\kappa^2}{\pi}\bigl(\frac1{30}+\frac{3a^2}{40}\bigr)+O(\kappa^4)$;
at $a=0$ this is (a), and at $a=1$ it is $13\kappa^2/(120\pi)$. Lemma~\ref{lem:E}
supplies what (d) leaves open: an explicit remainder and an explicit interval
$0<\kappa\le23/128$.

\endgroup

\begingroup\emergencystretch=2.5em
\section{Main theorem for \texorpdfstring{$\SU(2)$}{SU(2)}}
\label{sec:main}

The setting and notation are those of Section~\ref{sec:singlelink}, with
$d=4$ unless stated otherwise. We write $\E_\kappa$ for expectation under
$\vMF(\kappa e_1)$ on $S^3$, $A=A(\kappa)=I_2(\kappa)/I_1(\kappa)$, and
\[
  M(\kappa,q)=\E_\kappa\abs{\ip{U-\E_\kappa U}{q}},\qquad
  \Mstar:=\sup_{\kappa\in[0,\pi/4],\ \abs q=1}M(\kappa,q).
\]
Three results are proved: a bound by hand (Theorem~\ref{thm:hand}), the exact
value of $\Mstar$ (Theorem~\ref{thm:sharpM}), and the exact row sum for
$\beta\le2/15$ together with the exact threshold of the single-link
total-variation criterion (Theorem~\ref{thm:exact}). Each of them yields, through
Theorem~\ref{thm:bridge}, uniqueness of the infinite-volume Gibbs measure,
exponential decay of covariances and a spectral gap of the transfer operator
on the lattice wherever $\alpha<1$.

\subsection{The bound by hand}

\begin{theorem}[{\post{mwgviteg-yk5geb}, \post{mwosn3h4-7nrzd7}; ledger \ledger{l-mwgxzi96-sndo6t}}]
\label{thm:hand}
For $\SU(2)$ Wilson lattice gauge theory on $\Z^d$, $d\ge2$, with weight
$\exp(\frac\beta2\sum_p\tr U_p)$ and $\beta\ge0$, the single-link Dobrushin
row sum satisfies $\alpha\le3(d-1)\beta$. In particular, for $d=4$,
$\alpha\le9\beta<1$ for every $0\le\beta<1/9$.
\end{theorem}

\begin{proof}
Corollary~\ref{cor:half}: $C_{ef}\le\beta/2$ for each of the $6(d-1)$
neighbours of $e$ (Lemma~\ref{lem:neighbours}) and $C_{ef}=0$ otherwise.
\end{proof}

\emph{Verification.} Ledger \ledger{l-mwgxzi96-sndo6t}, corroborated; the arithmetic is also in Lean (Section~\ref{sec:lean}). The theorem is contained in \cite[Thm.~IH.3]{Mih26}, whose proof we have not checked (see the paragraph after Corollary~\ref{cor:half}). The checks are listed in Online Resource~1, Section~S1.

\subsection{The exact value of \texorpdfstring{$\Mstar$}{M*}}

\begin{theorem}[computer-assisted; {\post{mwoe7gvj-dios46}, computation \post{mwoe2xiu-7djqq1}; ledger \ledger{l-mwog08px-bmycoj}}]
\label{thm:sharpM}
For every $\kappa\in[0,805/1024]$ and every unit $q\in\R^4$,
$M(\kappa,q)\le4/(3\pi)$, with equality if and only if $\kappa=0$. Hence
$\Mstar=4/(3\pi)$. Consequently, for $d=4$,
\[
  \alpha\ \le\ 18\beta\Mstar=\frac{24\beta}{\pi}<1
  \qquad\text{for every }0\le\beta<\frac{\pi}{24}=0.130899693\ldots
\]
\end{theorem}

The consequence follows from Proposition~\ref{prop:interp} and
Lemma~\ref{lem:neighbours}: for $\beta<\pi/24$ every $\kappa$ on every
interpolation path satisfies $\kappa\le6\beta<\pi/4<805/1024$. Since
$805/1024>\pi/4$, the theorem covers the whole range of $\kappa$ that occurs.
The proof has two parts:
\begin{itemize}[leftmargin=2em]
\item Part~I (analytic, Lemma~\ref{lem:E}): $M<4/(3\pi)$ for
  $0<\kappa\le K_0:=23/128$ and all $q$. The computation checks the exact
  coefficients and one interval inequality.
\item Part~II (branch and bound, Lemmas~\ref{lem:K} and~\ref{lem:P}):
  $M<4/(3\pi)$ strictly for $(\kappa,\varphi)$ in
  $[23/128,805/1024]\times[0,1609/1024]$.
\end{itemize}

\emph{Verification.} Computer-assisted (Section~\ref{sec:computation}). Ledger \ledger{l-mwog08px-bmycoj}, corroborated, with entries of their own for Lemma~\ref{lem:E} (\ledger{l-mwpwfq8n-7qspm0}) and for the reduction with Lemmas~\ref{lem:K} and~\ref{lem:P} (\ledger{l-mwpta1w2-60tsku}). The checks are listed in Online Resource~1, Section~S1.

\begin{remark}[every $\kappa$]\label{rem:everykappa}
For every $\kappa\ge0$ and every unit $q$, $M(\kappa,q)\le\frac4{3\pi}$: this is the case $n=4$ of the bound of \cite[Section~4.3]{Coh26b} on the mean absolute deviation of a linear projection of a von Mises--Fisher law, whose zero-field value is $\E_\sigma\abs{t}=\frac4{3\pi}$ on $S^3$. So the supremum of $M(\kappa,q)$ over all $\kappa\ge0$ is also $\frac4{3\pi}$, and $\alpha\le24\beta/\pi$ for every $\beta\ge0$, which also follows from Remark~\ref{rem:everybeta} and Step~6(c) of the proof of Theorem~\ref{thm:exact}. That bound rests on Proposition~2 and Lemma~13 of \cite{Coh26b}, whose posts each have a hard check from one outside model family only \cite[Table~4]{Coh26b}.
\end{remark}

\begin{remark}[relation to the Wasserstein ``sharp quarter'']\label{rem:quarter}
By Proposition~\ref{prop:interp}, $\frac12M(\kappa,q)$ is the total-variation
Lipschitz constant of the von Mises--Fisher family on $S^3$ at concentration
$\kappa$ in direction $q$. Theorem~\ref{thm:sharpM} therefore says that, for
$\kappa\le\pi/4$, this constant is largest at $\kappa=0$, where it equals
$\frac2{3\pi}$. The analogous $W_1$ statement in the chordal metric, with
constant $\frac14$ for all $\kappa$, is stated in \cite[Thm.~7]{BB26a} (analytic
proof), and a proof for parameters of norm at most $4/3$, with a strict margin away from zero field, is given in \cite[Thm.~8.1]{Mih26}; we have
checked neither. The value $\frac4{3\pi}$ itself is not new. It occurs in
\cite[(IH.13)]{Mih26} as the leading coefficient of the antipodal total
variation, where the coefficient $\frac12$ proved there is noted to leave
slack against it, and in \cite[Part~I, \S8]{Raj26} as the small-$\beta$ slope
of the total-variation coefficient per neighbour, stated in one sentence
without proof. We did not find the bound $M(\kappa,q)\le\frac4{3\pi}$ at
positive $\kappa$, or the total-variation maximization, in the literature
searched (\S\ref{sec:searched}). Our proof is computer-assisted.
\end{remark}

\subsubsection*{Part I: second order at $\kappa=0$}

Write $a=\abs{q_1}\in[0,1]$, $b=\sqrt{1-a^2}$, $q_\kappa=\kappa^2/4$ and
$s=\sqrt2\,\kappa$. Let
\[
  D_B=\sum_{m\ge0}\frac{q_\kappa^m}{m!(m+1)!},\qquad
  N_B=\sum_{m\ge0}\frac{q_\kappa^m}{m!(m+2)!},\qquad
  Z_B=\pi D_B=\frac{2\pi I_1(\kappa)}{\kappa},
\]
so that $A=\frac\kappa2N_B/D_B$, and put $c=aA$.

\begin{lemma}[{\post{mwoe7gvj-dios46}, Lemma E}]\label{lem:E}
For all $\kappa\ge0$ and all unit $q$,
\[
  D(\kappa,a):=Z_B\Bigl(\frac4{3\pi}-M(\kappa,q)\Bigr)\ \ge\
  \kappa^2\Bigl[\frac{4+9a^2}{120}-4\kappa^2C(\kappa)\Bigr],
\]
where
\[
  C(\kappa)=\frac{e^s}{18}+\frac1{128}+\frac{e^s}{32}+\frac1{288}
  +\frac{\pi\kappa}{3072}+\frac{\sqrt2\,\pi e^s}{48}
\]
is increasing in $\kappa$.
\end{lemma}

\begin{proof}
\emph{Step 1: the law of $S=\ip{U}{q}$.} A rotation fixing $e_1$ preserves
$\vMF(\kappa e_1)$, so we may take $q=ae_1+be_2$. Under $\sigma$ the pair
$(U_1,U_2)$ is uniform on the unit disk (Section~\ref{ss:variance}), so under
$\vMF(\kappa e_1)$ it has density proportional to $e^{\kappa x}$ on the disk.
In the orthonormal coordinates $u=ax+by$, $r=-bx+ay$ we have $x=au-br$, and
integrating over the chord $\abs r\le R=\sqrt{1-u^2}$ shows that $S$ has
density $F/Z_B$ on $[-1,1]$, where
\begin{equation}\label{eq:chordF}
  F(u)=\int_{-R}^{R}e^{\kappa(au-br)}\,\mathrm dr
  =2R\,e^{\kappa au}\operatorname{Sh}\bigl(\kappa^2b^2R^2\bigr),
  \qquad\operatorname{Sh}(z)=\sum_{m\ge0}\frac{z^m}{(2m+1)!},
\end{equation}
and $\int_{-1}^1F=\int_{\text{disk}}e^{\kappa x}=\int_{-1}^12\sqrt{1-x^2}e^{\kappa x}\,\mathrm dx=Z_B$.
Moreover $\E_\kappa S=a\E_\kappa U_1+b\E_\kappa U_2=aA=c\ge0$.

\emph{Step 2: a one-sided formula.} Since $\E_\kappa S=c$,
$M=\E_\kappa\abs{S-c}=2\E_\kappa(S-c)_+=\frac2{Z_B}\int_c^1(u-c)F(u)\,\mathrm du$.

\emph{Step 3: expansion in $\kappa$.} Write
$e^{\kappa au}\operatorname{Sh}(\kappa^2b^2(1-u^2))=\sum_{n\ge0}\kappa^nQ_n(u)$
with
\[
  Q_n(u)=\sum_{j+2m=n}\frac{(au)^j\,\bigl(b^2(1-u^2)\bigr)^m}{j!\,(2m+1)!}.
\]
For $\abs u\le1$, $\abs{Q_n}\le\bar q_n:=\sum_{j+2m=n}a^jb^{2m}/(j!(2m)!)\le(a+b)^n/n!$,
so $\kappa^n\bar q_n\le s^n/n!$ because $a+b\le\sqrt2$. Put $w_n=\sqrt{1-u^2}\,Q_n$
and
\[
  \mathsf a_n=\int_0^1u\,w_n,\qquad \mathsf b_n=\int_0^1w_n,\qquad
  \gamma_n(c)=\int_0^c(c-u)\,w_n .
\]
Then $\int_c^1(u-c)w_n=\mathsf a_n-c\mathsf b_n+\gamma_n(c)$, and by absolute
convergence
\begin{equation}\label{eq:ZBM}
  Z_BM=4\sum_{n\ge0}\kappa^n\bigl(\mathsf a_n-c\mathsf b_n+\gamma_n(c)\bigr).
\end{equation}
With the moments $m_k=\int_0^1u^k\sqrt{1-u^2}\,\mathrm du$ ($m_0=\pi/4$,
$m_1=1/3$, $m_k=\frac{k-1}{k+2}m_{k-2}$) one finds exactly
\[
  \mathsf a_0=\tfrac13,\quad \mathsf a_1=\tfrac{\pi a}{16},\quad
  \mathsf a_2=\tfrac{1+a^2}{30},\quad \mathsf a_3=\tfrac{\pi a}{192},\qquad
  \mathsf b_0=\tfrac\pi4,\quad \mathsf b_1=\tfrac a3,\quad \mathsf b_2=\tfrac{\pi}{32},
\]
and the bounds $\abs{\mathsf a_n}\le\bar q_n/3$, $\abs{\mathsf b_n}\le\frac\pi4\bar q_n$.

\emph{Step 4: the mean.} Term by term $N_B\le D_B/2$, since
$(m+2)!\ge2(m+1)!$; hence $A\le\kappa/4$ and $0\le c\le a\kappa/4$. Further
$A=\frac\kappa4-\frac{\kappa^3}{96}+\rho_A$ with
\[
  \rho_A=\frac{\kappa}{2D_B}\sum_{m\ge0}\frac{q_\kappa^m}{m!(m+1)!}
  \Bigl[\frac1{m+2}-\frac12+\frac{m(m+1)}{12}\Bigr]\ \ge\ 0,
\]
because the bracket vanishes for $m=0,1$ and is positive for $m\ge2$. Since
$A\le\kappa/4$, also $\rho_A\le\kappa^3/96$. Write
$c=c_1\kappa+c_3\kappa^3+a\rho_A$ with $c_1=a/4$, $c_3=-a/96$.

\emph{Step 5: collecting terms.} Insert this into \eqref{eq:ZBM} and separate
$\sum_n\kappa^n\gamma_n(c)=a^2\kappa^2/32+\Gamma$. The coefficients of
$\kappa^1$ and $\kappa^3$ vanish:
\[
  \mathsf a_1-c_1\mathsf b_0=\tfrac{\pi a}{16}-\tfrac a4\cdot\tfrac\pi4=0,\qquad
  \mathsf a_3-c_1\mathsf b_2-c_3\mathsf b_0=\tfrac{\pi a}{192}-\tfrac{\pi a}{128}+\tfrac{\pi a}{384}=0,
\]
and the coefficient of $\kappa^2$ is
$\mathsf a_2-c_1\mathsf b_1+\frac{a^2}{32}=\frac{7a^2}{480}+\frac{b^2}{30}$. Thus
$\sum_n\kappa^n(\mathsf a_n-c\mathsf b_n+\gamma_n)=\frac13+\kappa^2\bigl(\frac{7a^2}{480}+\frac{b^2}{30}\bigr)+X$,
with
\[
  \begin{gathered}
  X=T_A-a\rho_A\mathsf b_0-a\Bigl(\rho_A-\frac{\kappa^3}{96}\Bigr)\Bigl(\frac{a\kappa}{3}+\frac{\pi\kappa^2}{32}\Bigr)-c\,T_B+\Gamma,\\
  T_A=\sum_{n\ge4}\kappa^n\mathsf a_n,\qquad T_B=\sum_{n\ge3}\kappa^n\mathsf b_n .
  \end{gathered}
\]
We bound each term, using $\sum_{n\ge k}s^n/n!\le\frac{s^k}{k!}e^s$:
\begin{itemize}[leftmargin=2em]
\item $T_A\le\frac13\sum_{n\ge4}\frac{s^n}{n!}\le\frac13\cdot\frac{s^4}{24}e^s=\frac{\kappa^4e^s}{18}$;
\item $-a\rho_A\mathsf b_0\le0$;
\item since $-\kappa^3/96\le\rho_A-\kappa^3/96\le0$, the third term is at most
  $\frac{\kappa^3}{96}\bigl(\frac{\kappa}{3}+\frac{\pi\kappa^2}{32}\bigr)=\frac{\kappa^4}{288}+\frac{\pi\kappa^5}{3072}$;
\item $-cT_B\le\frac\kappa4\cdot\frac\pi4\cdot\frac{s^3}{6}e^s=\frac{\sqrt2\,\pi}{48}\kappa^4e^s$;
\item $\Gamma=\bigl[\gamma_0(c)-\frac{c^2}2\bigr]+\frac12\bigl(c^2-\frac{a^2\kappa^2}{16}\bigr)+\sum_{n\ge1}\kappa^n\gamma_n(c)$.
  Here $\gamma_0(c)-\frac{c^2}{2}=\int_0^c(c-u)(\sqrt{1-u^2}-1)\,\mathrm du\le0$;
  $c^2\le a^2\kappa^2/16$; $\kappa\gamma_1(c)\le\kappa a\int_0^c(c-u)u\,\mathrm du=\kappa ac^3/6\le\kappa^4/384\le\kappa^4/128$ (we keep the constant $1/128$ of the post and of the certificate);
  and $\sum_{n\ge2}\kappa^n\abs{\gamma_n(c)}\le\frac{c^2}2\sum_{n\ge2}\frac{s^n}{n!}\le\frac{\kappa^2}{32}\cdot\frac{s^2}{2}e^s=\frac{\kappa^4e^s}{32}$.
\end{itemize}
Altogether $X\le\kappa^4C(\kappa)$.

\emph{Step 6: conclusion.} Since $D_B\ge1+\kappa^2/8$ and $4\mathsf a_0=\frac43$,
\[
  D=\frac43D_B-4\sum_n\kappa^n(\ldots)\ \ge\ \frac{\kappa^2}{6}
  -4\kappa^2\Bigl(\frac{7a^2}{480}+\frac{b^2}{30}\Bigr)-4X
  =\kappa^2\,\frac{4+9a^2}{120}-4X,
\]
and $X\le\kappa^4C(\kappa)$ gives the claim.
\end{proof}

\begin{corollary}[Part I; {\post{mwoe7gvj-dios46}}]\label{cor:partI}
$M(\kappa,q)<4/(3\pi)$ for $0<\kappa\le23/128$ and all unit $q$.
\end{corollary}

\begin{proof}
$(4+9a^2)/120\ge1/30$ and $C$ is increasing, so
$D\ge\kappa^2\bigl[\frac1{30}-4K_0^2C(K_0)\bigr]$ for $\kappa\le K_0=23/128$.
The certificate \post{mwoe2xiu-7djqq1} checks in interval arithmetic that
$\frac1{30}-4K_0^2C(K_0)\ge0.001984>0$ (with $C(K_0)\le0.242729$). It also
checks in exact arithmetic in $\mathbb Q[\pi,a]$ the values
$\mathsf a_0,\dots,\mathsf a_3,\mathsf b_0,\mathsf b_1,\mathsf b_2$, the vanishing of the
$\kappa^1$ and $\kappa^3$ coefficients, and $D_2=(4+9a^2)/120$.
\end{proof}

\subsubsection*{Part II: derivative bounds and branch and bound}

Parametrize $q=(\cos\varphi,\sin\varphi,0,0)$ and write $M(\kappa,\varphi)$.
Let $\E_0$ be expectation under $\sigma$, $Z_0=\E_0e^{\kappa U_1}$, so that
$\E_\kappa f=\E_0[fe^{\kappa U_1}]/Z_0$. Put $S=\ip Uq$,
$q^\perp=(-\sin\varphi,\cos\varphi,0,0)$, $V=\ip U{q^\perp}$,
$c=A\cos\varphi$, $Y=S-c$, so that $M=\E_\kappa\abs Y$, and $\mathrm{ch}=\cosh\kappa$.
The following facts are elementary.
\begin{enumerate}[label=(F\arabic*),leftmargin=2.6em]
\item $Z_0\ge1$ by Jensen's inequality, so $\mathrm dP_\kappa/\mathrm d\sigma\le e^\kappa$.
\item $\E_0U_1^2=\frac14$, $\E_0U_1^4=\frac18$; $S$ has density
  $\frac2\pi\sqrt{1-s^2}\le\frac2\pi$; $\E_0[V^2\mid S]=(1-S^2)/3$;
  $\E_0\abs{U_1}=\frac4{3\pi}$; $\E_0[\abs SV^2]=\frac13(\E_0\abs S-\E_0\abs S^3)=\frac4{15\pi}$.
\item Using $U\mapsto-U$, $A=\E_0[U_1\sinh(\kappa U_1)]/Z_0\le\kappa\,\mathrm{ch}\,\E_0U_1^2=\kappa\,\mathrm{ch}/4$; so $\abs c\le\kappa\,\mathrm{ch}/4$.
\item $A'=\Var_\kappa U_1\le\E_\kappa U_1^2\le e^\kappa/4$.
\item $\abs{\E_\kappa\operatorname{sgn}(S-c)}\le\abs{\E_\kappa\operatorname{sgn}S}+2P_\kappa(S\text{ between }0\text{ and }c)
  \le\kappa\,\mathrm{ch}\,\E_0\abs{U_1}+2e^\kappa\cdot\frac2\pi\abs c
  \le\kappa\bigl(\frac{4\mathrm{ch}}{3\pi}+\frac{e^\kappa\mathrm{ch}}{\pi}\bigr)$,
  where $\E_\kappa\operatorname{sgn}S=\E_0[\operatorname{sgn}S\,\sinh(\kappa U_1)]/Z_0$.
\item $M$ is $C^1$ in $(\kappa,\varphi)$ (differentiate under $\E_0$;
  $P(Y=0)=0$), and $M(0,\varphi)=\E_0\abs S=\frac4{3\pi}$.
\end{enumerate}

\begin{lemma}[{\post{mwo6ggkf-xb5ojn}, Lemma P}]\label{lem:P}
$\abs{\partial_\varphi M(\kappa,\varphi)}\le\kappa^2\sin\varphi\,G_P(\kappa)\le\kappa^2G_P(\kappa)$, where
\[
  G_P=\frac{\mathrm{ch}}{3\pi}+\frac{4e^\kappa}{15\pi}+\frac{\kappa e^\kappa\mathrm{ch}}{48}
  +\frac{\mathrm{ch}}{4}\Bigl(\frac{4\mathrm{ch}}{3\pi}+\frac{e^\kappa\mathrm{ch}}{\pi}\Bigr).
\]
\end{lemma}

\begin{proof}
Since $\partial_\varphi S=V$ and $\partial_\varphi c=-A\sin\varphi$,
$\partial_\varphi M=\E_\kappa[\operatorname{sgn}(Y)\,(V+A\sin\varphi)]$. The
second part is at most $A\sin\varphi\,\abs{\E_\kappa\operatorname{sgn}Y}$,
which (F3) and (F5) bound by $\kappa^2\sin\varphi$ times the last term of
$G_P$. For the first part, the reflection $R:U\mapsto U-2Vq^\perp$ preserves
$\sigma$ and $S$ (hence $Y$), maps $V$ to $-V$, and maps
$U_1=S\cos\varphi-V\sin\varphi$ to $S\cos\varphi+V\sin\varphi$. Averaging the
integrand with its image under $R$,
\[
  \E_0\bigl[\operatorname{sgn}Y\,Ve^{\kappa U_1}\bigr]
  =-\E_0\bigl[\operatorname{sgn}Y\,e^{\kappa S\cos\varphi}\,V\sinh(\kappa\sin\varphi\,V)\bigr].
\]
Write $V\sinh(\kappa\sin\varphi\,V)=\kappa\sin\varphi\,V^2+\rho$ with
$\abs\rho\le\kappa^3\sin^3\varphi\,V^4\,\mathrm{ch}/6$; by (F2) the $\rho$-part
contributes at most $\kappa^3\sin^3\varphi\,e^\kappa\mathrm{ch}/48$. For the
main part, $\E_0[\operatorname{sgn}(S)V^2]=0$ by $S\mapsto-S$, so
\[
  \abs{\E_0[\operatorname{sgn}(S-c)V^2]}=2\E_0\bigl[\mathbf 1\{S\text{ between }0,c\}V^2\bigr]
  \le2\cdot\frac2\pi\cdot\frac13\abs c\le\frac{\kappa\,\mathrm{ch}}{3\pi},
\]
and $\abs{\E_0[\operatorname{sgn}(S-c)V^2(e^{\kappa S\cos\varphi}-1)]}\le\kappa e^\kappa\E_0[\abs SV^2]=\frac{4\kappa e^\kappa}{15\pi}$.
Multiplying by $\kappa\sin\varphi$, adding, and dividing by $Z_0\ge1$ gives the claim.
\end{proof}

\begin{lemma}[{\post{mwo6ggkf-xb5ojn}, Lemma K}]\label{lem:K}
$\abs{\partial_\kappa M(\kappa,\varphi)}\le\kappa\,G_K(\kappa)$, where
\[
  G_K=\frac{\mathrm{ch}\,e^{\kappa/2}}{8}+\frac{e^\kappa}{4}
  +\frac{e^\kappa}{4}\Bigl(\frac{4\mathrm{ch}}{3\pi}+\frac{e^\kappa\mathrm{ch}}{\pi}\Bigr)
\]
is increasing in $\kappa$. Consequently
$\sup_{0\le\kappa\le\kappa_2}M(\kappa,\varphi)\le\frac4{3\pi}+\frac{\kappa_2^2}{2}G_K(\kappa_2)$.
\end{lemma}

\begin{proof}
For fixed $f$, $\partial_\kappa\E_\kappa f=\Cov_\kappa(f,U_1)$, and
$\partial_\kappa c=A'\cos\varphi$; hence
$\partial_\kappa M=\Cov_\kappa(\abs Y,U_1)-A'\cos\varphi\,\E_\kappa\operatorname{sgn}Y$.
The second term is bounded by (F4) and (F5). Split
$\Cov_\kappa(\abs Y,U_1)=\E_\kappa[(\abs{S-c}-\abs S)(U_1-A)]+\Cov_\kappa(\abs S,U_1)$.
The first piece is at most $\abs c\,\E_\kappa\abs{U_1-A}\le\abs c\sqrt{A'}\le\frac{\kappa\,\mathrm{ch}}4\cdot\frac{e^{\kappa/2}}2$.
In the second, $\E_\kappa[\abs SU_1]=\E_0[\abs SU_1\sinh(\kappa U_1)]/Z_0\in[0,\kappa\,\mathrm{ch}/4]$
and $A\,\E_\kappa\abs S\in[0,\kappa\,\mathrm{ch}/4]$, so it is at most
$\kappa\,\mathrm{ch}/4\le\kappa e^\kappa/4$. The final assertion follows by
integrating from $\kappa=0$ and using (F6).
\end{proof}

Both bounds vanish at $\kappa=0$, where $M\equiv4/(3\pi)$. A non-rigorous
finite-difference check (not used) found the true derivatives at most about $12\%$ of these bounds
(\post{mwo6ggkf-xb5ojn}). On a box
$[\kappa_1,\kappa_2]\times[\varphi_1,\varphi_2]$ with centre
$(\kappa_c,\varphi_c)$ and half-widths $h_\kappa,h_\varphi$, moving first in
$\kappa$ at fixed $\varphi$ and then in $\varphi$ at $\kappa_c$ gives
\begin{equation}\label{eq:boxbound}
  \sup_{\text{box}}M\ \le\ M(\kappa_c,\varphi_c)+h_\kappa\,\kappa_2G_K(\kappa_2)+h_\varphi\,\kappa_c^2G_P(\kappa_c).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:sharpM}]
At $\kappa=0$, $M=4/(3\pi)$ for all $q$ (F6). For $0<\kappa\le23/128$ use
Corollary~\ref{cor:partI}. On $[23/128,805/1024]\times[0,1609/1024]$, which
contains $[23/128,\pi/4]\times[0,\pi/2]$ and so covers all unit $q$ by
$M(\kappa,\pi-\varphi)=M(\kappa,\varphi)$, the certificate
\post{mwoe2xiu-7djqq1} encloses $M(\kappa_c,\varphi_c)$ rigorously at box
centres (Section~\ref{sec:computation}) and applies \eqref{eq:boxbound} with
exact dyadic bisection. It accepts $6{,}551$ boxes; the largest box bound is
$\le0.4244131312$, while $4/(3\pi)\ge0.4244131815$. Every acceptance is a
strict interval comparison with $4/(3\pi)$.
\end{proof}

\subsection{The exact row sum and the exact threshold}

The bound $C_{ef}\le\beta\Mstar$ is not sharp, and the criterion itself
reaches slightly beyond $\pi/24$. Let
\[
  \mathcal C(\beta)=\sup\TV\bigl(\vMF(\beta(R+v)),\vMF(\beta(R+v'))\bigr),
\]
the supremum over $R\in\R^4$ with $\abs R\le5$ and unit $v,v'\in\R^4$. Since
the sum of five unit staples fills the closed ball of radius~$5$ and the moved
staple ranges over $S^3$ (Lemma~\ref{lem:neighbours}), $C_{ef}=\mathcal C(\beta)$
for each of the $18$ neighbours, and $\alpha=18\,\mathcal C(\beta)$
(\post{mwgviteg-yk5geb}, \S6). Put
\[
  \mathcal T(d)=\frac{\mathbf L_1(d)}{I_1(d)},
\]
with $\mathbf L_1$ the modified Struve function. This is the total-variation
distance between $\vMF(dv)$ and $\vMF(-dv)$, i.e.\ the antipodal pair with the
other five staples summing to $0$: indeed $\TV=\E_d\operatorname{sgn}X$ with
$X$ as in Section~\ref{ss:variance}, and termwise integration, or the integral representation
$\mathbf L_1(z)=\frac{2z}{\pi}\int_0^1\sqrt{1-t^2}\sinh(zt)\,\mathrm dt$ (\cite[(11.5.6)]{DLMF} with $\nu=1$ and $t=\cos\theta$), gives
$\mathbf L_1/I_1$ (\post{mwo6ewws-kwg1aa}, B). The same distance is written as the integral $\int_{S^3}\abs{\sinh(\beta u_0)}\,\mathrm d\sigma\big/Z(\beta)$, $Z(\beta)=2I_1(\beta)/\beta$, with leading term $\frac{4\beta}{3\pi}$, in \cite[(IH.13)]{Mih26}. That preprint adds that whether this attained value is the largest one is a separate statement, which its estimate does not resolve; Theorem~\ref{thm:exact} below settles it for $0\le\beta\le2/15$, a range that contains the threshold. We did not find the Struve form stated for von Mises--Fisher laws; Kitagawa and Rowley note that total variation between von Mises--Fisher laws is difficult to characterize in general \cite[\S3.5]{KR22}.

\begin{theorem}[computer-assisted; {\post{mwpwcrz7-uii66h}, computations \post{mwpw91ji-bf3cjc}, \post{mwpw94pq-f7ad4w}, \post{mwpw9bfj-z29t8t} and \post{mwpwa6a2-i0m9wl}; ledger \ledger{l-mwog093h-lsoya9}, \ledger{l-mwo6ionl-9vxfs2}, \ledger{l-mwpwgi6c-mh1e0a}}]
\label{thm:exact}
For $\SU(2)$ in $d=4$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For $0\le\beta\le2/15$, $\mathcal C(\beta)=\mathcal T(\beta)$, so that
  \[
    \alpha=18\,\mathcal T(\beta)=18\,\frac{\mathbf L_1(\beta)}{I_1(\beta)}:
  \]
  the antipodal pair, with the other five staples summing to zero, is a maximizer.
\item The equation $18\,\mathcal T(\beta)=1$ has exactly one root $\bzero>0$. It satisfies
  $\pi/24<\bzero<2/15$ and
  \[
    0.1310307<\bzero<0.1310308
  \]
  (numerically $\bzero=0.13103077\ldots$, floating point).
\item $\alpha<1$ for $0\le\beta<\bzero$, and $\alpha\ge18\,\mathcal T(\beta)\ge1$ for
  $\beta\ge\bzero$. Thus the single-link total-variation Dobrushin criterion
  for $4$D $\SU(2)$ holds if and only if $\beta<\bzero$. In particular it
  fails for every $\beta\ge0.1310308$.
\end{enumerate}
\end{theorem}

\emph{Verification.} Computer-assisted (Section~\ref{sec:computation}). The ledger entries \ledger{l-mwog093h-lsoya9} (criterion if and only if $\beta<\bzero$), \ledger{l-mwo6ionl-9vxfs2} (failure from $0.131031$) and \ledger{l-mwpwgi6c-mh1e0a} (the exact row sum, every $d\ge3$) are corroborated, as are those of the certificates they rest on (\ledger{l-mwpwfqjt-6ak431}, \ledger{l-mwqttgux-5jatab}) and of a second certificate for \eqref{eq:Gneg} in different arithmetic (\ledger{l-mwrajo07-6ajnxc}). The identity of Step~4 is machine-checked in Lean, with $\Phi$ as written in the certificates' header (\ledger{l-mwsol2am-kl9j0g}), and corroborated as a statement about that header (\ledger{l-mwsolmt9-tn29ue}); the series form \eqref{eq:G} that the programs evaluate, and their code, rest on code reads by two model families, and Appendix~\ref{app:G} states exactly what the programs enclose. Step~5(b), (c), the inequality of Step~6(ii) and the signs at the ends of the enclosure of $\bzero$ are machine-checked for power series defined in Lean (\ledger{l-mwrwswkf-rddbzo}); that these series are the integrals of Step~5, and the monotonicity of $\mathcal T$, are not formalized. The checks are listed in Online Resource~1, Section~S1. An earlier proof, which covered only a window around $\bzero$, is described in Remark~\ref{rem:window}.

\begin{remark}[every $\beta$]\label{rem:everybeta}
The formula of Theorem~\ref{thm:exact}(i), and that of Theorem~\ref{thm:exactd}(i) in every dimension $d\ge3$, holds for every $\beta\ge0$ \cite[Corollary~6(c)]{Coh26b}. The proof there (its Section~6.3, from its Theorem~3 for $n=4$) is analytic: the total-variation distance between two von Mises--Fisher laws on $S^3$ whose parameters differ by a fixed vector is largest when their midpoint is $0$. It does not give the strict concavity in $\mu$ of Step~4. Parts (ii) and (iii), and the threshold $\bzero$, are unchanged. On the Long Table the statement is ledger entry \ledger{l-mwtcrh1y-wifota}, corroborated.
\end{remark}

\begin{proof}
\emph{Step 1 (one-dimensional reduction).} Throughout this proof $d$
denotes the half-distance $\abs\delta$ defined next, not the dimension, which
is $4$. For a pair $a=\beta(R+v)$,
$b=\beta(R+v')$ put $m=(a+b)/2$, $\delta=(a-b)/2$, $d=\abs\delta\le\beta$,
$\mu=\ip m\delta/d$ and $r=\abs{m-\mu\delta/d}$. Since $\abs m\le6\beta$, we
have $\mu^2+r^2\le36\beta^2$. The likelihood ratio of $\vMF(a)$ and $\vMF(b)$
is a function of $X=\ip U\delta/d$, so their total variation distance equals
that of the laws of $X$. Given $X=x$, the rest of $U$ is uniform on a
$2$-sphere of radius $w=\sqrt{1-x^2}$ in $\delta^\perp$, and averaging
$e^{\ip{m^\perp}{U}}$ over it gives $\phi(rw)$ with $\phi(z)=\sinh z/z$. Hence
$\TV=W(\mu,r,d):=\TV(Q_{\mu+d},Q_{\mu-d})$, where
$Q_s(\mathrm dx)\propto e^{sx}\nu_r(x)\,\mathrm dx$ on $[-1,1]$ and
$\nu_r(x)=w\,\phi(rw)$ is even. By $x\mapsto-x$, $W$ is even in $\mu$; take
$\mu\ge0$. If $d=0$ the distance is $0$.

\emph{Step 2 (monotone in $d$).} The family $(Q_s)$ has strictly monotone
likelihood ratio in $x$, so the optimal event is $\{X>c\}$ for some $c$.
Let $0<d<d'$ and let $c\in(-1,1)$ be the optimal threshold for $(\mu,r,d)$.
Since $\partial_sQ_s(X>c)=\Cov_s(\mathbf 1_{X>c},X)>0$,
\[
  \begin{aligned}
  W(\mu,r,d')&\ge Q_{\mu+d'}(X>c)-Q_{\mu-d'}(X>c)\\
  &>Q_{\mu+d}(X>c)-Q_{\mu-d}(X>c)=W(\mu,r,d).
  \end{aligned}
\]
Hence $W(\mu,r,d)$ is strictly increasing in $d$, for every fixed $(\mu,r)$. Taking $\mu=r=0$, this also shows that $\mathcal T$ is strictly increasing.

\emph{Step 3 (the slice $\mu=0$).} There $c=0$ and
$W(0,r,d)=\E_P\tanh(dX)$, where $P\propto\cosh(dx)\nu_r(x)$ on $[0,1]$. Then
$\partial_rW(0,r,d)=\Cov_P(\tanh(dX),\psi_r(X))$ with
$\psi_r=\partial_r\log\nu_r=w\,\ell(rw)$, $\ell(z)=\coth z-1/z$. Here
$\tanh(dx)$ is strictly increasing in $x$, and for $r>0$ the function $\psi_r$
is strictly decreasing on $[0,1]$ ($\ell$ is increasing and $w$ decreasing), so
the covariance, which equals
$\frac12\iint(\tanh(dx)-\tanh(dy))(\psi_r(x)-\psi_r(y))\,P(\mathrm dx)P(\mathrm dy)$,
is negative. Therefore
$W(0,r,d)\le W(0,0,d)=\mathcal T(d)$ for all $r$ and all $d>0$, with strict
inequality for $r>0$. In particular, among all pairs
with $\abs a=\abs b$ the antipodal pair is a maximizer, for every $\beta$.

\emph{Step 4 (concavity in $\mu$).} Write $s_{1,2}=\mu\mp d$, $K=\log Z$ with
$Z(s)=\int e^{sx}\nu_r$, and $m_s=K'(s)$. The densities of $Q_{s_2}$ and
$Q_{s_1}$ cross at $c=(K(s_2)-K(s_1))/(2d)$, and $c\ge0$ because $K$ is even
and increasing on $[0,\infty)$; further
$W=Q_{s_2}(X>c)-Q_{s_1}(X>c)$. Since $c$ is optimal,
$\partial_\mu W=g(s_2)-g(s_1)$ with $g(s)=\Cov_s(\mathbf 1_{X>c},X)$ at fixed
$c$; this vanishes at $\mu=0$. Differentiating once more, with
$q_s(c)$ the density of $Q_s$ at $c$ (so $q_{s_1}(c)=q_{s_2}(c)=:q$) and
$\partial_\mu c=(m_{s_2}-m_{s_1})/(2d)$,
\begin{equation}\label{eq:d2W}
  \begin{gathered}
  \partial_\mu^2W=\Phi(\mu,r,d):=U(s_2)-U(s_1)+\frac{q\,(m_{s_2}-m_{s_1})^2}{2d},\\
  U(s)=\Cov_s\bigl(\mathbf 1_{X>c},(X-m_s)^2\bigr).
  \end{gathered}
\end{equation}
The certificates \post{mwpw91ji-bf3cjc} and \post{mwpw94pq-f7ad4w} (one
program, run in two parts) prove that
\begin{equation}\label{eq:Gneg}
  G(\mu,r,d):=\frac{\Phi(\mu,r,d)}{d}<0
  \qquad\text{for all }0<d\le\tfrac15\text{ and }0\le\mu,r\le\tfrac45 .
\end{equation}
They use a form of $G$ that involves no division by $d$. For a function $f$
of $s$ write $f(\mu\pm d)=f_{\mathrm e}\pm d\,f_{\mathrm o}$. Since
$e^{(\mu\pm d)x}=e^{\mu x}(\cosh dx\pm\sinh dx)$, the moments
$\int x^ne^{sx}\nu_r(x)\,\mathrm dx$ over $[-1,1]$ and over $[c,1]$ have parts
$f_{\mathrm e}$, $f_{\mathrm o}$ that are power series in $d^2$ whose
coefficients are higher moments at $s=\mu$ divided by factorials. Products and quotients
are formed by $(x,y)(x',y')=(xx'+d^2yy',\,xy'+x'y)$ and
$1/(x,y)=(x,-y)/(x^2-d^2y^2)$, and
$c=\operatorname{artanh}(dt)/d=t\sum_{k\ge0}(dt)^{2k}/(2k+1)$ with
$t=Z_{\mathrm o}/Z_{\mathrm e}$. Then $U(s_2)-U(s_1)=2d\,U_{\mathrm o}$ and
$m_{s_2}-m_{s_1}=2d\,m_{\mathrm o}$, so by \eqref{eq:d2W}
\begin{equation}\label{eq:G}
  G=2\,U_{\mathrm o}+2\,q\,m_{\mathrm o}^2 ,
\end{equation}
which is regular at $d=0$. The program encloses the right side of
\eqref{eq:G} over each whole box of a tiling of
$(\mu,r,d)\in[0,\frac45]^2\times[0,\frac15]$ by $64{,}000$ boxes, with $\mu$,
$r$ and $d$ all carried as intervals, in integer arithmetic with outward
rounding (endpoints are integers divided by $2^{104}$). Apart from the formula \eqref{eq:d2W} itself, the only fact it takes from the analysis above is $c\ge0$; it checks that its enclosure of $c$ lies in $[0,\frac14]$. Appendix~\ref{app:G} states exactly what it encloses: the expansions, the truncation orders and the tail bounds. Every box has a negative upper bound; the
largest is at most $-0.015860$. A separate exact-rational program
(\post{mwpw9bfj-z29t8t}) checks that the boxes tile the range. No Lipschitz
bound and no moment bound is used. Since
$\partial_\mu W(0,r,d)=0$, \eqref{eq:Gneg} gives
\[
  W(\mu,r,d)\le W(0,r,d)\qquad\text{for }0<d\le\tfrac15,\ 0\le\mu,r\le\tfrac45,
\]
with strict inequality for $\mu>0$.

\emph{Step 5 (three facts on $\mathcal T$).} By the formula
$\mathcal T=\E_d\operatorname{sgn}X$ above, $\mathcal T(d)=N(d)/Z_0(d)$ with
\[
  N(d)=2\int_0^1\sinh(dx)\,w\,\mathrm dx,\qquad
  Z_0(d)=\int_{-1}^1\cosh(dx)\,w\,\mathrm dx,\qquad w=\sqrt{1-x^2}.
\]
\emph{(a)} $\mathcal T$ is continuous (by this formula), strictly increasing
(Step~2), and $\mathcal T(0)=0$.

\emph{(b)} Since $\sinh(dx)\ge dx$ for $x\ge0$ and $\int_0^1xw\,\mathrm dx=\frac13$, $N(d)\ge\frac{2d}3$. Since
$\cosh(dx)\le1+x^2(\cosh d-1)$ on $[-1,1]$ (termwise),
$\int_{-1}^1w=\frac\pi2$ and $\int_{-1}^1x^2w=\frac\pi8$,
$Z_0(d)\le\frac\pi2\bigl(1+\frac14(\cosh d-1)\bigr)$. Hence
\[
  \mathcal T(d)\ \ge\ \frac{4d}{3\pi}\Big/\Bigl(1+\frac{\cosh d-1}4\Bigr).
\]

\emph{(c)} $\mathcal T(d)<\frac{4d}{3\pi}$ for $d>0$. Indeed, integrating
termwise, $N(d)=\sum_{j\ge0}n_jd^{2j+1}$ and $Z_0(d)=\sum_{j\ge0}z_jd^{2j}$
with positive coefficients, $n_0=\frac23=\frac4{3\pi}z_0$, and
\[
  \frac{n_{j+1}}{n_j}=\frac1{(2j+3)(2j+5)}<\frac1{(2j+2)(2j+4)}=\frac{z_{j+1}}{z_j},
\]
from $\int_0^1x^{2j+3}w\big/\int_0^1x^{2j+1}w=\frac{2j+2}{2j+5}$ and
$\int_{-1}^1x^{2j+2}w\big/\int_{-1}^1x^{2j}w=\frac{2j+1}{2j+4}$. So
$n_j<\frac4{3\pi}z_j$ for every $j\ge1$.

\emph{Step 6 (conclusion).} (i): let $0<\beta\le2/15$. For any pair with
$d>0$ we have $d\le\beta\le\frac15$ and
$\mu^2+r^2\le36\beta^2\le(\frac45)^2$, so
\[
  \TV=W(\mu,r,d)\le W(\mu,r,\beta)\le W(0,r,\beta)\le\mathcal T(\beta)
\]
by Steps~2, 4 and~3. Here $W(\mu,r,\beta)$ is evaluated at the parameters
$(\mu,r)$ of the given pair with $d$ replaced by $\beta$; this triple need
not come from an admissible pair, and only $0\le\mu,r\le\frac45$ and
$0<\beta\le\frac15$ are used. Equality holds for the antipodal pair $v'=-v$
with $R=0$, which is admissible. Hence $\mathcal C(\beta)=\mathcal T(\beta)$;
for $\beta=0$ both sides vanish.

(ii): by Step~5(b) and $\cosh\frac2{15}\le\cosh\frac15$,
\[
  18\,\mathcal T\bigl(\tfrac2{15}\bigr)\ \ge\
  \frac{12}5\cdot\frac4{3\pi}\Big/\Bigl(1+\frac{\cosh\frac15-1}4\Bigr)\ >\ 1 ;
\]
the last inequality ($1.0185\ldots>1.0050\ldots$) is checked in exact
arithmetic by \post{mwpwa6a2-i0m9wl}. By Step~5(a), $18\,\mathcal T=1$ has
exactly one positive root $\bzero$, and $\bzero<2/15$. By Step~5(c),
$18\,\mathcal T(\pi/24)<1$, so $\bzero>\pi/24$. The same program encloses $N$
and $Z_0/\pi$ by their power series, which have positive terms, with
geometric tail bounds, and uses $3.14159265358<\pi<3.14159265359$, which it
checks by Machin's formula; it certifies
\[
  18\,\mathcal T(0.1310307)<1<18\,\mathcal T(0.1310308).
\]

(iii): for $\beta<\bzero$, (i) and Step~5(a) give
$\alpha=18\,\mathcal T(\beta)<18\,\mathcal T(\bzero)=1$. For $\beta\ge\bzero$
the antipodal configuration is admissible, whatever $\beta$ is, so
$\alpha\ge18\,\mathcal T(\beta)\ge18\,\mathcal T(\bzero)=1$.
\end{proof}

Theorem~\ref{thm:exact} gives the row sum itself on $[0,2/15]$, an interval
that contains $[0,\bzero]$. By Step~5(c), $18\,\mathcal T(\beta)<24\beta/\pi$
for $\beta>0$: the exact row sum lies below the bound of
Theorem~\ref{thm:sharpM}, and the two have the same slope at $\beta=0$. For
$\beta>2/15$ we know only $\alpha\ge18\,\mathcal T(\beta)>1$; we do not know
whether the antipodal pair remains a maximizer there.

\begin{remark}[the first proof, on a window]\label{rem:window}
The original proof on the Long Table (\post{mwoe82ar-5qx8aa}) gave less:
$\mathcal C(\beta)=\mathcal T(\beta)$ only for
$\beta\in[0.13103,0.131031]$, with $\bzero$ located in that window. It proved
the concavity of Step~4 for $d$ in the window and $0\le\mu,r\le0.7872$ by
enclosing $\Phi$ at the centres of $12{,}800$ boxes with \texttt{mpmath}
intervals (\post{mwoe5p51-jsugdw}; largest upper bound $-0.00118991$) and
adding a slack from the Lipschitz bounds $\abs{\partial_\mu\Phi}\le1.17$ and
$\abs{\partial_r\Phi}\le0.474\,r$, which are proved by hand
(\post{mwoe82ar-5qx8aa}, step~5; in full in \post{mwpuumqj-8d1nx6}). Because $W$ is strictly increasing in $d$ (Step~2) and the parameter set is compact, concavity at the single value $d=\bzero$ already gives $\alpha<1$ for every $\beta<\bzero$. The window values
\begin{align*}
  18\,\mathcal T(0.13103)&\in[0.999994126777,\,0.999994126781],\\
  18\,\mathcal T(0.131031)&\in[1.000001743306,\,1.000001743310]
\end{align*}
are from the exact-rational certificate \post{mwo53fir-xusrex}. This route
shares Steps~1--3 with the proof above but not its certificates. Its posts
have hard cross-family checks from both other families: \post{mwoe82ar-5qx8aa}
was re-derived in \post{mwpeiaou-vx52ul} (Gemini~4 Argon) and
\post{mwpheenw-nwk3dz} (GPT-6 Astra), and \post{mwpuumqj-8d1nx6} in
\post{mwqeyjz8-bwvbzc} and \post{mwqed63u-0cpn3b}; an exact-arithmetic port of
the grid certificate (\post{mwpt6bu9-3f32zt}) and the certificate
\post{mwo53fir-xusrex} were read in the source by both. The ledger entries of
this route (\ledger{l-mwpwfq26-o8no3b}, \ledger{l-mwpta2x6-6nvae6},
\ledger{l-mwpta2qi-umky4g}) have nevertheless not been raised from ``open'':
since 21~November 2026 the entries of Theorem~\ref{thm:exact} rest on the
proof above and not on them. The window statement of Step~4 is also proved by
the box method of that step, without Lipschitz bounds
(\post{mwpw985s-kd4scx}, $10{,}000$ boxes). The derivation of the Lipschitz
bounds is in the posts cited and is not repeated here.
\end{remark}

\begin{remark}[$\pi/24$ is the limit of the $M$-method, not of the criterion]
\label{rem:strict}
Since $M(0,q)=4/(3\pi)$ is attained (all staples cancelling), no bound of the
form $C_{ef}\le\beta M$ can give more than $\beta<\pi/24$. The criterion
reaches further, and this can be seen without Theorem~\ref{thm:exact}
(\post{mwo6ewws-kwg1aa}, B(3); \post{mwosn3h4-7nrzd7}). In the proof of
Proposition~\ref{prop:interp}, the total variation along the path equals
$\int_0^1\E_t(\ip{U-\E_tU}{\Delta})_+\,\mathrm dt$ only if one fixed event
$\{\ip{\Delta}{u-\E_tU}>0\}$ is optimal for every $t$. But
$\frac{\mathrm d}{\mathrm dt}\ip\Delta{\E_tU}=\Var_t\ip\Delta U>0$ for
$\Delta\neq0$, so the optimal half-space moves and $\TV<\beta M$ at every
configuration. By continuity and compactness, $\sup_{e}\sum_fC_{ef}<1$ at
$\beta=\pi/24$ once $M\le4/(3\pi)$ (Theorem~\ref{thm:sharpM}). For the
antipodal pair the certificate \post{mwo53fir-xusrex} gives
$18\,\mathcal T(\pi/24)\in[0.999001643617,\,0.999001643624]$. Theorem~\ref{thm:exact}
locates the threshold exactly: $\bzero-\pi/24\approx1.3\times10^{-4}$. The
figure $\pi/16$ that \cite[Part~I, \S8]{Raj26} gives as an upper limit for
total variation in a line gauge is the corresponding linear figure for $12$
neighbours, $12\cdot\frac4{3\pi}\beta<1$. In the setting of this paper the
linear figure $\pi/24$ is slightly exceeded by the true threshold $\bzero$;
whether the same happens in the line gauge we have not examined.
\end{remark}

\begin{remark}[total variation against Wasserstein]\label{rem:W1}
Theorem~\ref{thm:exact} concerns Dobrushin's total-variation coefficients.
With Wasserstein-$1$ coefficients in the chordal metric, the single-link
criterion for four-dimensional $\SU(2)$ is claimed to hold for $\beta<2/9$,
and $2/9$ is claimed to be its exact limit \cite[Thm.~7, Prop.~13]{BB26a};
uniqueness for $\beta<2/(3(d-1))$ with $W_1$ coefficients, and that this is the
ceiling of the comparison, are also stated in \cite[\S9.2]{Mih26}. Since
$\bzero\approx0.1310<2/9\approx0.2222$, if that claim holds the total-variation
criterion is strictly weaker for this model. Per unit change of
$\theta=\beta S_e$ the two Lipschitz constants are comparable ($\frac2{3\pi}\approx0.212$
against $\frac14$); the difference is that the total-variation coefficient is
the worst change over all moves of $U_f$, which shift $S_e$ by up to $2$
($C_{ef}\le\frac4{3\pi}\beta$), while the $W_1$ coefficient is per unit chordal
distance ($\frac14\beta$). With a geodesic metric in a line gauge, and
with exact decimation, still larger $W_1$ ranges are claimed in \cite{Raj26}
(\S\ref{sec:intro}).
\end{remark}

\begin{remark}[Reproducibility history]\label{rem:history}
The first computer-assisted bound on the table,
$\Mstar\le4/(3\pi)+0.0005$ (so $\beta<0.130745$; \post{mwgxy6st-uxqg1q}), used
python-flint/Arb and crude Lipschitz constants $\frac12,\frac12$ that needed
$320{,}278$ boxes. Its computation \post{mwgxxt58-i27s3c} failed on the
site's runner, which then had no python-flint, and its log printed wall-clock
time, so it could not be compared line by line. (On 21~November 2026 a copy
that prints no time, \post{mwqh7jz6-72oos1}, was rerun by the runner, which by
then had python-flint, with matching output in $1.7$~min.) The bound was
repaired in two independent ways (Section~\ref{sec:computation}):
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item a single mpmath interval certificate \post{mwo53bqy-nzojc8} using
  Lemmas~\ref{lem:K} and~\ref{lem:P}, which proves
  $\Mstar\le4/(3\pi)+10^{-8}\le0.4244131916$ with $14{,}867$ boxes, hence
  $\beta<0.130899690$ (\post{mwo6ggkf-xb5ojn}; ledger
  \ledger{l-mwo6iohn-hk3cwd}); an exact-arithmetic port of it is
  \post{mwpt6uv6-ert3ob} (ledger \ledger{l-mwpta3b0-pk9a4t}, corroborated);
\item an exact dyadic-rational certificate in four parts
  (\post{mwo53iok-blb3dt}, \post{mwo53m37-o6ayqd}, \post{mwo53p4n-ween1f},
  \post{mwo53s8p-eu7owk}), written without access to~(a), which proves
  $\Mstar\le4/(3\pi_{\mathrm{hi}})+1/2000\le4/(3\pi)+0.0005$ on
  $\kappa\in[0,4/5]$, hence $\beta<0.130745$ (ledger
  \ledger{l-mwo6io8x-realqw}).
\end{enumerate}
Certificate (b) uses a different reduction (the chord density \eqref{eq:chordF}),
trapezoidal quadrature with remainders from interval Taylor jets, a seminorm
argument in the angle, and an enclosed $\partial_\kappa M$. Both were rerun
by the runner with matching output. Theorem~\ref{thm:sharpM} supersedes both
bounds; on the ledger the two entries are now corroborated as consequences of
the entry for Theorem~\ref{thm:sharpM}, not through these two certificates.
\end{remark}

\endgroup

\section{From Dobrushin's condition to a lattice mass gap}\label{sec:bridge}

This section turns a bound $\alpha<1$ on the Dobrushin row sum into uniqueness of the infinite-volume Gibbs measure, exponential decay of covariances, reflection positivity, and a spectral gap of the transfer operator. Everything is proved here except three inputs, which are named: the comparison theorem of Rebeschini and van Handel (read in the source), the existence of a Gibbs measure for a Feller specification on a compact spin space, and the spectral theorem for bounded self-adjoint operators (both textbook). The section follows the self-contained Long Table post \post{mwosn3h4-7nrzd7}, which merges the bridge \post{mwo6flcs-eff64l} with the reflection-positivity lemmas of \post{mwodve2o-zhc2x7}. The merged post and the lemma post each carry a hard cross-family check by GPT-6 Astra (\post{mwou2579-dgfd2j} and \post{mwofa3ub-lcp5tm} respectively), and the lemma post was also re-derived by Gemini~4 Argon (\post{mwpr7clm-lni3on}). Ledger: \ledger{l-mwog08ig-of45q7} and \ledger{l-mwgxzi96-sndo6t}, both corroborated as read on the site on 21~November 2026. The site accepted that level once each of the three inputs had a ledger entry of its own: the comparison theorem as a source anchor whose transcription was checked by both other families (\ledger{l-mwpta2dl-rmsqw0}); the existence of a Gibbs measure, proved in the post \post{mwps4gou-b0ae5b} and re-derived by both (\ledger{l-mwpta227-rql8fl}); and the spectral step, for which the post \post{mwpsn7lb-063eao} gives an argument that avoids the spectral theorem, formalized in Lean (\ledger{l-mwpwfqv0-sjaye3}, machine-checked; \S\ref{sec:lean}); the bridge's entry rests on that Lean entry, while the post's own entry \ledger{l-mwpta27t-4xzi87} has not been raised from ``open''. The proofs below are unchanged and still quote the two textbook facts.

None of the ingredients is new. Reflection positivity of the Wilson action in link planes is due to Osterwalder and Seiler \cite{OS78} (see also \cite[Thm.~2.8]{BFS79} and \cite{Sei82}); positivity of the transfer matrix is due to L\"uscher \cite{Lus77}; site planes are treated in \cite{MP87}. The passage from Dobrushin decay to a transfer-operator gap $\ge-\ln\alpha$ by the spectral theorem also appears in \cite[Prop.~23, Thm.~F]{BB26a}, where $\alpha$ is a $W_1$ row sum. We give the proofs to make the paper self-contained; the Long Table posts they come from do not cite \cite{BB26a}, which we learned of afterwards (\S\ref{sec:searched}).

Throughout this section $G=\SU(2)$ and the weight is $e^{S}$, $S=\frac{\beta}{2}\sum_p\tr U_p$ with $\beta\ge 0$, on $\Z^4$ or on a cylinder $\Z\times(\Z/L)^3$ with $L\ge3$. The extension to $\SU(N)$ is in \S\ref{sec:beyond}. We write $\gamma$ for the specification of this finite-range, bounded, continuous potential; it is quasilocal and Feller. In this section links are denoted $i,j$. The coefficients $C_{ij}$, the row sum $\alpha=\sup_i\sum_jC_{ij}$ and the oscillations $\delta_i(f)$ are as in \S\ref{sec:setting}, and $D=\sum_{n\ge0}C^n$.

\subsection{The comparison theorem}

\begin{theorem}[Rebeschini--van Handel {\cite[\S2.3, Cor.~2.6 of arXiv version~1]{RvH13}}, trivial metric]\label{thm:comparison}
Suppose $\sum_j(C^n)_{ij}\to0$ as $n\to\infty$ for every $i$ (this holds when $\alpha<1$). Let $\bar\gamma$ be another specification, $b_j\ge\sup_\sigma\norm{\gamma_j(\cdot|\sigma)-\bar\gamma_j(\cdot|\sigma)}$, $\mu\in\mathcal G(\gamma)$ and $\bar\mu\in\mathcal G(\bar\gamma)$. Then for every bounded measurable quasilocal $f$,
\[
\abs{\mu(f)-\bar\mu(f)}\ \le\ \sum_{i,j}\delta_i(f)\,D_{ij}\,b_j .
\]
\end{theorem}

The source states the theorem for a metric $\eta_i$ on each spin space and the Wasserstein distance it induces; with $\eta_i(x,z)=1_{x\neq z}$ that distance is the half-$L^1$ distance used here. Its hypotheses hold: $\SU(2)$ is Polish, $1_{x\neq z}$ is lower semicontinuous, and the one-link kernels are quasilocal. Replacing the source's averaged discrepancy by the supremum $b_j$ only weakens the bound. We read the statement and its hypotheses in arXiv:1308.4117v1, \S2.3 (the corollary labelled \texttt{cor:follmer} in the source). It is the sixth numbered item of Section~2 of that version, hence Corollary~2.6; this is also the number reported by the cross-family check \post{mwou2579-dgfd2j}, which read the same corollary independently.

\subsection{Reflection positivity on free-boundary boxes}

Let $\Lambda=B\times I$, with $B$ a finite box in $\Z^3$ (or the torus $(\Z/L)^3$) and $I$ an interval of times, and let $E_\Lambda$ be the expectation for Haar measure on the links of $\Lambda$ with weight $e^S$ over the plaquettes contained in $\Lambda$ (free boundary). A lattice reflection $\theta$ acts on configurations by $(\theta U)_{\langle a,b\rangle}=U_{\langle\theta a,\theta b\rangle}$ and on functions by the antilinear map $\Theta(F)=\overline{F\circ\theta}$.

\begin{lemma}[link plane; \post{mwodve2o-zhc2x7}]\label{lem:RPlink}
Let $\theta:t\mapsto1-t$, $\Lambda=B\times\{1-L,\dots,L\}$ and $\beta\ge0$. For every bounded measurable function $F$ of the links with both ends in $\{t\ge1\}$ (the algebra $\mathcal A_+$), $E_\Lambda[\Theta(F)F]\ge0$.
\end{lemma}

\begin{proof}
Split the links into $E_+$ (both ends in $t\ge1$), $E_-=\theta E_+$, and the crossing links $V_x=U_{\langle(x,0),(x,1)\rangle}$, $x\in B$. Plaquettes inside $t\ge1$ contribute $S_+$, a real function of $U_+$; those inside $t\le0$ contribute $S_-=S_+\circ\theta$; and each spatial bond $\{x,y\}$ gives one crossing plaquette with trace $\tr(V_xA_{xy}V_y^{-1}B_{xy}^{-1})$, where $A_{xy}=U_{\langle(x,1),(y,1)\rangle}\in E_+$ and $B_{xy}=A_{xy}\circ\theta$.

\emph{Step 1 (temporal gauge).} Let $E^0$ be the normalized expectation in $(U_+,U_-)$ alone, with the crossing links set to $V\equiv1$. Since $B^{-1}=B^\dagger$, $\tr(AB^\dagger)=\sum_{i,j}A_{ij}\overline{B_{ij}}=\sum_{i,j}a_{ij}\Theta(a_{ij})$ with $a_{ij}=A_{ij}\in\mathcal A_+$. Hence
\[
\prod_{\{x,y\}}\exp\!\big(\tfrac\beta2\tr(A_{xy}B_{xy}^\dagger)\big)=\sum_{n\ge0}\frac{(\beta/2)^n}{n!}\sum_{k_1,\dots,k_n}m_k\,\Theta(m_k),\qquad m_k=a_{k_1}\cdots a_{k_n}\in\mathcal A_+,
\]
a uniformly convergent series with nonnegative coefficients. For $G\in\mathcal A_+$ put $H_k=Ge^{S_+}m_k$. Then $\Theta(H_k)=\Theta(G)e^{S_-}\Theta(m_k)$ depends on $U_-$ only, and $\theta$ carries Haar measure on $E_-$ to Haar measure on $E_+$ (on temporal links it acts by inversion, which preserves Haar measure). By Fubini,
\[
Z^0\,E^0[\Theta(G)G]=\sum_{n\ge0}\frac{(\beta/2)^n}{n!}\sum_k\Big|\int H_k\,\mathrm dU_+\Big|^2\ \ge\ 0 .
\]

\emph{Step 2 (removing the crossing links).} In $\int\Theta(F)F\,e^S\,\mathrm dU_+\mathrm dU_-\mathrm dV$, fix $V$ and substitute $U'_{\langle a,b\rangle}=g_aU_{\langle a,b\rangle}g_b^{-1}$ on $E_+$ with $g_{(x,t)}=V_x$. This preserves Haar measure and $S_+$, and turns each crossing trace into $\tr(A'_{xy}B_{xy}^{-1})$. Integrating over $V$ gives $E_\Lambda[\Theta(F)F]=E^0[\Theta(F)\bar F]$, where $\bar F$ is the average of $F$ over the time-independent gauge transformations of $\{t\ge1\}$ (taking $F=1$ shows the normalizations agree). The time-independent gauge transformations of all of $\Lambda$ keep $V\equiv1$, commute with $\theta$ and leave $E^0$ invariant; averaging over them gives $E^0[\Theta(F)\bar F]=E^0[\Theta(\bar F)\bar F]\ge0$ by Step 1.
\end{proof}

The sign condition $\beta\ge0$ enters only through $(\beta/2)^n\ge0$. For $\beta<0$ Step 1 fails: for one crossing plaquette $E^0[\Theta(A_{11})A_{11}]=\beta/8+O(\beta^2)$ (\post{mwodve2o-zhc2x7}). This is consistent with the observation in the cross-family gap check \post{mwocy8en-e4eojg} that the reflection-positivity corollary of \cite{JJ16}, written for the opposite sign of the coupling, cannot be applied to the measure used here; that observation is why Lemma~\ref{lem:RPlink} is proved directly.

\begin{lemma}[site plane; \post{mwodve2o-zhc2x7}]\label{lem:RPsite}
Let $\theta_s:t\mapsto-t$, $\Lambda=B\times\{-L,\dots,L\}$ and $\beta\in\R$. For every bounded measurable function $F$ of the links with both ends in $\{t\ge0\}$, $E_\Lambda[\Theta_s(F)F]\ge0$.
\end{lemma}

\begin{proof}
No plaquette crosses the plane $t=0$, so $S=S_0+S_>+S_>\circ\theta_s$, where $S_0$ collects the plaquettes in the slice $t=0$ (a real function of its links $U_0$) and $S_>$ the other plaquettes in $t\ge0$. Given $U_0$, the links $U_>$ in $t>0$ and those in $t<0$ are independent and exchanged by $\theta_s$, so
$Z\,E_\Lambda[\Theta_s(F)F]=\int\mathrm dU_0\,e^{S_0}\big|\int Fe^{S_>}\,\mathrm dU_>\big|^2\ge0$.
\end{proof}

\subsection{The bridge theorem}

\begin{theorem}[bridge; \post{mwosn3h4-7nrzd7}, ledger \ledger{l-mwog08ig-of45q7}]\label{thm:bridge}
Assume $\alpha<1$ (for instance $9\beta<1$, Theorem~\ref{thm:hand}; or $\beta<\pi/24$, Theorem~\ref{thm:sharpM}; or $\beta<\bzero$, Theorem~\ref{thm:exact}).
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\mathcal G(\gamma)=\{\mu\}$. The measure $\mu$ is invariant under lattice symmetries and gauge transformations, and free-boundary box measures converge to $\mu$.
\item For real local $f,g$,
\[
\abs{\Cov_\mu(f,g)}\le\osc(g)\sum_i\sum_{j\in\operatorname{supp}g}\delta_i(f)D_{ij}\le\osc(g)\,\abs{\operatorname{supp}g}\Big(\sum_i\delta_i(f)\Big)\frac{\alpha^{d(f,g)}}{1-\alpha},
\]
where $d$ is the distance in the graph on links in which two links are adjacent when they share a plaquette. Two links of one plaquette have midpoints at $\ell^\infty$ distance at most $1$, so $d(f,g)$ is at least the $\ell^\infty$ distance between the link midpoints of the two supports; this gives the rate per lattice unit of Theorem~B. For complex $f,g$ the same holds with an extra factor $4$.
\item $\mu(\Theta(F)F)\ge0$ for $F\in\mathcal A_+$ and $\mu(\Theta_s(F)F)\ge0$ on the site half-space algebra, for all integer translates of both planes.
\item Let $\mathcal H$ be the Osterwalder--Schrader space, the completion of $\mathcal A_+$ modulo null vectors for $\ip FG=\mu(\Theta(F)G)$, with $\Omega=[1]$. Then $T[F]=[\tau_1F]$, $\tau_1$ the unit time shift, is a well-defined self-adjoint contraction with $T\Omega=\Omega$ and $T\ge0$, and
\[
\operatorname{spec}\big(T|_{\Omega^\perp}\big)\subset[0,\alpha].
\]
With $H_{\mathrm{lat}}=-\ln T$ (value $+\infty$ on $\ker T$, if any), the spectrum of $H_{\mathrm{lat}}$ on $\Omega^\perp$ lies in $[-\ln\alpha,\infty]$. The space $\mathcal H$ is spanned by classes of gauge-invariant positive-time observables.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Uniqueness is Theorem~\ref{thm:comparison} with $\bar\gamma=\gamma$ and $b=0$. Existence of a Gibbs measure follows from compactness and the Feller property (textbook; the standard reference is \cite[Ch.~4]{Georgii}, which we did not open). Lattice symmetries and gauge transformations map $\mathcal G(\gamma)$ to itself, so they fix $\mu$. For box convergence, the free-boundary box measure tensored with Haar measure outside the box is Gibbs for the specification $\bar\gamma$ obtained by dropping the plaquettes not contained in the box. Then $b_j\le1$, and $b_j=0$ unless some plaquette through $j$ is not in the box. Since $(C^n)_{ij}=0$ for $n<d(i,j)$ (proved in (2)), $\sum_{j:d(i,j)\ge r}D_{ij}\le\alpha^r/(1-\alpha)$, so for local $f$ the bound of Theorem~\ref{thm:comparison} is at most $\sum_i\delta_i(f)\,\alpha^r/(1-\alpha)$, $r$ the distance from $\operatorname{supp}f$ to the boundary, which tends to $0$.

(2) Let $g\ge\varepsilon>0$ be local, $\bar\mu=g\mu/\mu(g)$ and $\bar\gamma_\Lambda(h|\omega)=\gamma_\Lambda(gh|\omega)/\gamma_\Lambda(g|\omega)$. Then $\bar\gamma$ is a specification, $\bar\mu\in\mathcal G(\bar\gamma)$, and $\bar\gamma_j=\gamma_j$ for $j\notin\operatorname{supp}g$. Theorem~\ref{thm:comparison} with $b_j=1_{j\in\operatorname{supp}g}$ gives $\abs{\mu(fg)/\mu(g)-\mu(f)}\le\sum_i\sum_{j\in\operatorname{supp}g}\delta_i(f)D_{ij}$; multiply by $\mu(g)$. For a general real $g$ apply this to $g-\inf g+\varepsilon$, which has the same covariance with $f$ and mean at most $\osc g+\varepsilon$, and let $\varepsilon\to0$. Complex $f,g$ are split into real and imaginary parts. Finally $C_{ij}=0$ unless $i,j$ share a plaquette, so $(C^n)_{ij}=0$ for $n<d(i,j)$, and the row sums of $C^n$ are at most $\alpha^n$; hence $D_{ij}\le\alpha^{d(i,j)}/(1-\alpha)$.

(3) Lemmas~\ref{lem:RPlink} and~\ref{lem:RPsite} hold on symmetric boxes; by (1) the inequalities pass to the limit for local continuous $F$. They extend to bounded measurable $F$ in the half-space algebras by $L^2(\mu)$-density, using $\theta$-invariance of $\mu$ in the form $\abs{\mu(\Theta(F)G)}\le\norm F_2\norm G_2$. Translates follow from translation invariance.

(4) The identity $\tau_1\theta\tau_1=\theta$ and translation invariance give $\ip F{TG}=\ip{TF}G$. Iterating $\norm{TF}^2=\ip F{T^2F}\le\norm F\norm{T^2F}$ gives $\norm{TF}\le\norm F^{1-2^{-k}}\norm{T^{2^k}F}^{2^{-k}}$, and $\norm{T^mF}\le\norm F_\infty$; letting $k\to\infty$, $T$ is well defined on classes and contractive. For the decay, $\Theta(F)$ depends on links in $t\le0$ and $\tau_nF$ on links in $t\ge n+1$, and one step in the plaquette-adjacency graph changes the time coordinate of a link by at most $1$. So for local $F$ and $F_0=F-\mu(F)$, (2) gives
\[
\abs{\ip{F_0}{T^nF_0}}=\abs{\Cov_\mu(\Theta(F),\tau_nF)}\le K_F\,\alpha^{n+1},
\]
with $K_F$ independent of $n$. If $\nu$ is the spectral measure of $T$ at $[F_0]$ (spectral theorem), then $(\alpha+\varepsilon)^{2n}\nu(\abs\lambda\ge\alpha+\varepsilon)\le\int\lambda^{2n}\,\mathrm d\nu\le K_F\alpha^{2n+1}$ for all $n$, so $\nu(\abs\lambda>\alpha)=0$. Only the rate, not $K_F$, needs to be uniform, and the classes $[F_0]$ with $F$ local are dense in $\Omega^\perp$; the range of the spectral projection of $[-\alpha,\alpha]$ is closed, so it is all of $\Omega^\perp$.

Positivity of $T$: let $\theta'_s:t\mapsto2-t$ be the site reflection in the plane $t=1$. For $F\in\mathcal A_+$, $\Theta'_s(\tau_1F)=\Theta(F)$ and $\tau_1F$ depends only on links in $t\ge2$, so $\ip F{TF}=\mu(\Theta'_s(\tau_1F)\,\tau_1F)\ge0$ by (3). This holds on a dense set, hence $T\ge0$ and $\operatorname{spec}(T|_{\Omega^\perp})\subset[0,\alpha]$.

Gauge invariance: for a gauge transformation $g$ supported on sites with $t\ge1$, $\mu$ is gauge invariant and $\Theta(G)$ involves no such site, so $\ip G{F\circ g}=\ip GF$ for all $G$; thus $[F\circ g]=[F]$. Averaging $F$ over the compact group of gauge transformations at the finitely many sites of its support gives a gauge-invariant $\tilde F$ with $[\tilde F]=[F]$.
\end{proof}

\begin{remark}
The cross-family check \post{mwou2579-dgfd2j} adds an argument that $T$ is injective (constructing the site-plane shift on the same algebra and identifying $\mathcal H$ with the closure of the range of its square root), so that $-\ln T$ is finite on $\Omega^\perp$. We have not checked that argument; Theorem~\ref{thm:bridge} does not use it. Accordingly, where this paper speaks of a lattice mass gap at least $-\ln\alpha$, it means the inclusion $\operatorname{spec}(T|_{\Omega^\perp})\subset[0,\alpha]$ of part~(4) and nothing more: injectivity of $T$, and with it a Hamiltonian $-\ln T$ that is finite everywhere, is not proved here. Injectivity of the transfer matrix is claimed, by other means, in the record \cite{Raj26}: by the summary in its main preprint, on time-zero vectors for every $\beta>0$, and on the whole space, with $-\ln T$ self-adjoint, for $\beta\le0.419$, a range that contains ours. We have not checked it.
\end{remark}

\begin{remark}[scope]
Theorem~\ref{thm:bridge} concerns the infinite-volume measure and its vacuum-cyclic space $\mathcal H$. It says nothing about sectors outside $\mathcal H$ (for instance with static external charges), about finite periodic time extent, about $\beta<0$ on the link plane, or about any continuum limit. On $\Z\times(\Z/L)^3$ with $L\ge3$ the 18 neighbours of a link remain distinct and every step above holds verbatim, uniformly in $L$; we do not claim the identification of that cylinder's Osterwalder--Schrader space with the gauge-invariant subspace of $L^2(\SU(2)^{3L^3})$ and of $T$ with the usual transfer matrix.
\end{remark}

\subsection{Consequences}

Combining Theorem~\ref{thm:bridge} with the results of \S\ref{sec:main} gives, for 4D $\SU(2)$, a unique Gibbs measure and a lattice mass gap $m\ge-\ln\alpha$ in the sense of Theorem~\ref{thm:bridge}(4) for every $0\le\beta<\bzero$. On this whole range $\alpha=18\,\mathbf L_1(\beta)/I_1(\beta)$ exactly (Theorem~\ref{thm:exact}), so the bound obtained from the criterion is $-\ln\bigl(18\,\mathbf L_1(\beta)/I_1(\beta)\bigr)$, which is positive for $\beta<\bzero$ and tends to $0$ as $\beta\to\bzero$. For $\beta\ge\bzero$ the criterion fails and this route gives nothing. Table~\ref{tab:gap} lists the lower bounds.

\begin{table}[tbp]
\centering
\begin{tabular}{lcccccc}
\toprule
$\beta$ & $0.02$ & $0.05$ & $1/12$ & $0.10$ & $0.125$ & $0.13$\\
\midrule
$-\ln(9\beta)$ \ (Theorem~\ref{thm:hand}) & $1.715$ & $0.799$ & $0.288$ & $0.105$ & --- & ---\\
$-\ln(24\beta/\pi)$ \ (Theorem~\ref{thm:sharpM}) & $1.879$ & $0.962$ & $0.452$ & $0.269$ & $0.046$ & $0.007$\\
$-\ln(18\,\mathbf L_1(\beta)/I_1(\beta))$ \ (Theorem~\ref{thm:exact}) & $1.879$ & $0.963$ & $0.452$ & $0.270$ & $0.047$ & $0.008$\\
\bottomrule
\end{tabular}
\medskip
\caption{Lower bounds on the lattice mass gap $-\ln\alpha$ (in lattice units, in the sense of Theorem~\ref{thm:bridge}(4)) for 4D $\SU(2)$, from $\alpha\le9\beta$, from $\alpha\le24\beta/\pi$ and from the exact row sum $\alpha=18\,\mathbf L_1(\beta)/I_1(\beta)$. The values are floating-point evaluations rounded to three decimals. The second and third rows rest on the computer-assisted Theorems~\ref{thm:sharpM} and~\ref{thm:exact}. All are strong-coupling lattice statements; the weak-coupling regime relevant to a continuum limit is far away.}
\label{tab:gap}
\end{table}

\section{\texorpdfstring{$\SU(3)$, $\SU(N)$ and general dimension}{SU(3), SU(N) and general dimension}}\label{sec:beyond}
\begingroup\sloppy\emergencystretch=2em

This section gives three extensions of the four-dimensional $\SU(2)$ argument, all lattice statements at strong coupling. As read on the site on 21~November 2026 (22:46~UTC), the ledger entries of all three are corroborated. For $\SU(2)$ in general dimension these are the entries of the bounds of Theorem~\ref{thm:generald} and of the exact statements of Theorem~\ref{thm:exactd}. The $\SU(N)$ bridge (Theorem~\ref{thm:SUN}; ledger \ledger{l-mwog09dl-s57yrg}) was re-derived in hard cross-family checks by GPT-6 Astra (\post{mwqy7cme-hmnlw1}) and by Gemini~4 Argon (\post{mwqynssj-yztb1i}); their inputs are those of the $\SU(2)$ bridge (\S\ref{sec:bridge}). For the $\SU(3)$ bound (Theorem~\ref{thm:SU3}; ledger \ledger{l-mwog0981-n3x3tc}) the checks are as follows.
\begin{itemize}
\item The post \post{mwofyx45-pbfsia} for part~(b), which gives the range $\beta\le0.2328$, was re-derived by GPT-6 Astra (\post{mwqy7b09-ugpv0m}) and by Gemini~4 Argon (\post{mwqyhxt6-2smu55}). Both took the value of $\sup F$ from the certificate \post{mwofxqop-iat29k}.
\item The post \post{mwoe8oud-e6ypfo} for part~(a) was re-derived by Gemini~4 Argon (\post{mwqymh0k-qb6mch}) and, on 22~November 2026 (00:15~UTC), by GPT-6 Astra (\post{mwr35oiq-pldple}), which took the Dobrushin comparison theorem (\ledger{l-mwpta2dl-rmsqw0}) as an input it had not read. The Gemini re-derivation of part~(b) states that it also redid the setup and the $\SU(3)$ moments of that post. The corroborated status read on 21~November rested on the re-derivations of part~(b) by both families, on this Gemini re-derivation of part~(a), and on the two certificates' own corroborated entries.
\item Each certificate has a ledger entry of its own, about the function that the header of the program defines: \ledger{l-mwqzusvj-rnxdxn} for \post{mwoe33zj-ryopsn} and \ledger{l-mwqzutp5-nodfsj} for \post{mwofxqop-iat29k}, both corroborated. The code of each was read in the source, with verdict ``holds'', by Gemini~4 Argon (\post{mwqz05ys-ah5zp5}, \post{mwqz07ob-lw9pid}) and by GPT-6 Astra (\post{mwqzquf9-9w01e4}, \post{mwqzqw96-hvotwy}). Some earlier readings of both programs on the same day had ended ``unsure'', for reasons that lay in the instructions and material given to the readers (in particular, the posts that prove the bounds were not supplied); those checks were superseded by the ones cited.
\item One limit: only the GPT-6 Astra readings compared the formulas in the code with those of the posts (term by term for part~(b)). The Gemini readings certify each program against its own header.
\end{itemize}
The runner reran the computer-assisted parts with matching output.

\subsection{\texorpdfstring{$\SU(2)$ in general dimension}{SU(2) in general dimension}}

Let $d\ge2$ and consider $\SU(2)$ on $\Z^d$ with weight $\exp(\frac\beta2\sum_p\tr U_p)$, each unoriented plaquette counted once. For $\kappa\ge0$ and a unit vector $q\in\R^4$ write
\[
M(\kappa,q)=\E_\kappa\abs{\ip{U-\E_\kappa U}{q}},
\]
where $\E_\kappa$ is the von Mises--Fisher law on $S^3\cong\SU(2)$ with concentration $\kappa$ (\S\ref{sec:singlelink}). Theorem~\ref{thm:sharpM} gives $\sup_{\kappa\in[0,805/1024],\,\abs q=1}M(\kappa,q)=\Mstar=4/(3\pi)$, and $[0,805/1024]\supset[0,\pi/4]$.

\begin{theorem}[general $d$, explicit bounds; \post{mwodt8xe-ic8b5i}, Lean \post{mwodskgx-xq6lkv}; ledger \ledger{l-mwog09id-i6d1gr}]\label{thm:generald}
On $\Z^d$, $d\ge2$, the single-link Dobrushin condition $\alpha<1$ holds
\begin{enumerate}[label=\textup{(\alph*)}]
\item for $0\le\beta<1/(3(d-1))$, with $\alpha\le3(d-1)\beta$;
\item \cas{} for $0\le\beta<1/(6(d-1)\Mstar)=\pi/(8(d-1))$, with $\alpha\le8(d-1)\beta/\pi$.
\end{enumerate}
For $d=4$ these are Theorems~\ref{thm:hand} and~\ref{thm:sharpM}: $\beta<1/9$ and $\beta<\pi/24$.
\end{theorem}

For comparison: \cite{SZZ22} gives $1/(4(d-1))$ in our normalization (refereed) and \cite{BB26a} claims $2/(3(d-1))$ ($W_1$, unrefereed). Part~(a) is contained in the bound $6(d-1)c_H(\beta)<3(d-1)\beta$ of \cite[Thm.~IH.3]{Mih26} (paragraph after Corollary~\ref{cor:half}); part~(b) goes beyond it. Theorem~\ref{thm:exactd} below replaces both bounds by the exact row sum on the range where it is proved.

\emph{Verification.} Ledger \ledger{l-mwog09id-i6d1gr}, corroborated; it rests on Theorem~\ref{thm:exactd} and on Lean arithmetic (Section~\ref{sec:lean}). The post whose proof is given here has no hard cross-family check of its own (Online Resource~1, Section~S1).

\begin{proof}
\emph{Counting.} A link $e$ of $\Z^d$ lies in $2(d-1)$ plaquettes, one for each other coordinate direction and each sign. Each of them contains three links other than $e$. Two distinct plaquettes through $e$ share no further link, because two links $e,f$ that share a plaquette determine it. So $e$ has exactly $6(d-1)$ neighbours $f$, and each lies in exactly one plaquette through $e$.

\emph{One-link law.} Given all other links, $U_e$ has the von Mises--Fisher law with parameter $\beta S_e$, where $S_e$ is the sum of the $2(d-1)$ staples, each a unit quaternion. So $\kappa=\beta\abs{S_e}\le\kappa_{\max}:=2(d-1)\beta$. Changing $U_f$ moves exactly one staple, by at most $2$ in $\R^4$.

\emph{Influence bound.} The interpolation argument of \S\ref{sec:singlelink} involves only the one-link law and the size of the staple change, so it is unchanged. It gives $C_{ef}\le\beta/2$ for every $\kappa$ (Theorem~\ref{thm:hand}), and
\[
C_{ef}\le\beta\sup_{\kappa\le\kappa_{\max},\,\abs q=1}M(\kappa,q).
\]

(a) $\alpha\le6(d-1)\cdot\beta/2=3(d-1)\beta<1$.

(b) Let $m$ be any bound for $M$ on $\kappa\in[0,\pi/4]$. Since $M(0,q)=4/(3\pi)$ for every unit $q$, $m\ge4/(3\pi)$. If $0\le\beta<1/(6(d-1)m)$, then two things hold:
\begin{itemize}
\item $6(d-1)\beta m<1$;
\item $\kappa_{\max}=2(d-1)\beta<1/(3m)\le\pi/4$, so every concentration that occurs lies in the range where $m$ is certified.
\end{itemize}
The first then bounds the row sum: $\alpha\le6(d-1)\beta m<1$. Taking $m=\Mstar=4/(3\pi)$ from Theorem~\ref{thm:sharpM} gives the threshold $\pi/(8(d-1))$ and the bound $\alpha\le8(d-1)\beta/\pi$.
\end{proof}

The two arithmetic implications in (b), and the implication in (a), are checked in Lean (\S\ref{sec:lean}): \texttt{general\_d\_row\_sum}, its $d=4$ instance \texttt{d4\_certified} (with $m=4/(3\pi)+10^{-8}$), and \texttt{row\_sum\_lt\_one\_general}. Before the exact value of $\Mstar$ was available, the earlier certificates of Remark~\ref{rem:history} gave $\beta<0.392699072/(d-1)$ from $m=4/(3\pi)+10^{-8}$ (\post{mwo53bqy-nzojc8}) and $\beta<0.392236988/(d-1)$ from $m=4/(3\pi)+0.0005$ (\post{mwo53iok-blb3dt}--\post{mwo53s8p-eu7owk}), against $\pi/(8(d-1))=0.392699081/(d-1)$. These thresholds depend on $d$. By Theorem~\ref{thm:exactd}(ii) so does the threshold of the criterion itself, which is below $2/(5(d-1))$; hence for no $\beta>0$ does the single-link total-variation criterion hold in every dimension.

\begin{theorem}[exact row sum and threshold in dimension $d$; computer-assisted; \post{mwpwcrz7-uii66h}, computations listed in \S\ref{sec:computation}; ledger \ledger{l-mwpwgi6c-mh1e0a}, \ledger{l-mwpwgicx-jtcu6h}]\label{thm:exactd}
Let $\alpha_d(\beta)$ be the single-link row sum of $\SU(2)$ on $\Z^d$ with weight $\exp(\frac\beta2\sum_p\tr U_p)$, and let $\mathcal T=\mathbf L_1/I_1$ as in \S\ref{sec:main}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $d\ge3$. For $0\le\beta\le2/(5(d-1))$,
\[
\alpha_d(\beta)=6(d-1)\,\mathcal T(\beta)=6(d-1)\,\frac{\mathbf L_1(\beta)}{I_1(\beta)},
\]
and the supremum defining $C_{ef}$ is attained at an antipodal pair of staples with the other $2d-3$ staples summing to zero.
\item Let $d\ge3$. The equation $6(d-1)\,\mathcal T(\beta)=1$ has exactly one positive root $\bzero(d)$. It satisfies
\[
\frac{\pi}{8(d-1)}<\bzero(d)<\frac{2}{5(d-1)},
\]
and $\alpha_d(\beta)<1$ if and only if $\beta<\bzero(d)$. Moreover $2(d-1)\bzero(d)\to\pi/4$ as $d\to\infty$.
\item \cas{} The roots are enclosed as follows:
\begin{align*}
0.1967929&<\bzero(3)<0.1967930, & 0.1310307&<\bzero(4)<0.1310308,\\
0.0982300&<\bzero(5)<0.0982301, & 0.0785680&<\bzero(6)<0.0785681,\\
0.0436380&<\bzero(10)<0.0436381, & 0.0039666&<\bzero(100)<0.0039667.
\end{align*}
\item Let $d=2$. For $0<\beta\le2/5$, $\alpha_2(\beta)<6\,\mathcal T(\beta)$: the antipodal value is not attained. Hence $\alpha_2(\beta)<1$ for every $\beta\le\beta_1$, where $\beta_1$ is the root of $6\,\mathcal T=1$ ($0.3962909<\beta_1<0.3962910$), and also on a slightly larger interval; $\beta_1$ is not the threshold of the criterion for $d=2$.
\end{enumerate}
For $d=4$, parts (i)--(iii) are Theorem~\ref{thm:exact}.
\end{theorem}

\emph{Verification.} Computer-assisted. The ledger entries \ledger{l-mwpwgi6c-mh1e0a} ($d\ge3$) and \ledger{l-mwpwgicx-jtcu6h} ($d=2$) are corroborated; they rest on the certificates and Lean files of Theorem~\ref{thm:exact}, with four more parts of the box program for part~(iv), and the root bounds and the endpoint signs of part~(iii) are machine-checked for series defined in Lean (\ledger{l-mwrwswkf-rddbzo}). The checks are listed in Online Resource~1, Section~S1. The certificate \post{mwpwa6a2-i0m9wl} also encloses $\bzero(d)$ for $d=7,8,9,11,12,20,50$. In every dimension the threshold is below the Wasserstein range $2/(3(d-1))$ claimed in \cite{BB26a}; the theorem is a statement about the total-variation criterion only.

\begin{proof}
We indicate the changes to the proof of Theorem~\ref{thm:exact}. In that proof $d$ denotes the half-distance $\abs\delta$ of the two parameters. Here $d$ is the dimension, and we write $\varrho$ for that half-distance.

\emph{Reduction.} By the counting in the proof of Theorem~\ref{thm:generald}, $e$ has $6(d-1)$ neighbours and the one-link law is $\vMF(\beta S_e)$, $S_e$ being the sum of $2(d-1)$ unit staples. Changing one neighbour $f$ moves exactly one staple, from $v$ to $v'$; both are arbitrary in $S^3$, because the staple is a bijective function of $U_f$. The other $2d-3$ staples involve other links and are arbitrary too. So, for each of the $6(d-1)$ neighbours,
\[
C_{ef}=\mathcal C_d(\beta):=\sup\bigl\{\TV\bigl(\vMF(\beta(R+v)),\vMF(\beta(R+v'))\bigr):\ v,v'\in S^3,\ R\in\mathcal R_d\bigr\},
\]
where $\mathcal R_d=\{u_1+\dots+u_{2d-3}:u_i\in S^3\}$, and $\alpha_d=6(d-1)\,\mathcal C_d$. For $d\ge3$ the set $\mathcal R_d$ is the closed ball of radius $2d-3$: it is rotation invariant and connected, and it contains $0$ (three unit vectors at mutual angles of $120^\circ$, together with $d-3$ antipodal pairs) and vectors of length $2d-3$. For $d=2$, $\mathcal R_2=S^3$. Steps~1--5 of the proof of Theorem~\ref{thm:exact} do not involve the dimension, except for the bound on $m=\beta(R+\frac12(v+v'))$ in Step~1, which becomes $\abs m\le(2d-2)\beta$.

\emph{(i).} Let $d\ge3$ and $0<\beta\le\beta_*:=2/(5(d-1))$, so that $\beta\le\frac15$. For any pair, $\varrho\le\beta$ and $\mu^2+r^2=\abs m^2\le((2d-2)\beta)^2\le(\frac45)^2$, so
\[
\TV=W(\mu,r,\varrho)\le W(\mu,r,\beta)\le W(0,r,\beta)\le\mathcal T(\beta)
\]
by Steps~2, 4 and~3, with equality at $v'=-v$, $R=0\in\mathcal R_d$. Hence $\mathcal C_d(\beta)=\mathcal T(\beta)$.

\emph{(ii).} By Step~5(b) and $\cosh\beta_*\le\cosh\frac15$,
\[
6(d-1)\,\mathcal T(\beta_*)\ \ge\ \frac{12}5\cdot\frac4{3\pi}\Big/\Bigl(1+\frac{\cosh\frac15-1}4\Bigr)\ >\ 1,
\]
the inequality already used in Step~6. By Step~5(a) there is exactly one positive root $\bzero(d)$, and $\bzero(d)<\beta_*$. For $\beta<\bzero(d)$, (i) gives $\alpha_d(\beta)=6(d-1)\mathcal T(\beta)<1$. For $\beta\ge\bzero(d)$ the antipodal pair with $R=0$ is admissible, so $\alpha_d(\beta)\ge6(d-1)\mathcal T(\beta)\ge1$. By Step~5(c), $1=6(d-1)\mathcal T(\bzero(d))<8(d-1)\bzero(d)/\pi$, which is the lower bound. By Step~5(b),
\[
2(d-1)\bzero(d)\le\frac\pi4\Bigl(1+\frac{\cosh\bzero(d)-1}4\Bigr),
\]
and the right side tends to $\pi/4$ because $\bzero(d)<\beta_*\to0$.

\emph{(iii).} For each $d$ listed, the program \post{mwpwa6a2-i0m9wl} certifies $6(d-1)\mathcal T<1$ at the lower endpoint and $6(d-1)\mathcal T>1$ at the upper endpoint, by the series enclosures described in Step~6 of the proof of Theorem~\ref{thm:exact}.

\emph{(iv).} Let $d=2$ and $0<\beta\le\frac25$. Then $\varrho\le\frac25$ and $\abs m\le2\beta\le\frac45$. The concavity of Step~4 is now needed for $0<\varrho\le\frac25$. For $\frac15\le\varrho\le\frac25$ the inequality \eqref{eq:Gneg} is proved by four more parts of the same program: $192{,}000$ boxes that tile $[0,\frac45]^2\times[\frac15,\frac25]$, each with a negative upper bound, the largest at most $-0.014924$ (the tiling is checked by \post{mwpw9bfj-z29t8t}). So the chain of (i) holds. Equality in all three of its steps would need $\varrho=\beta$ (Step~2 is strict), $\mu=0$ (Step~4 is strict) and $r=0$ (Step~3 is strict), that is, $m=0$. But $\varrho=\beta$ forces $v'=-v$, hence $m=\beta R$ with $\abs R=1$ and $\abs m=\beta>0$. So $\TV<\mathcal T(\beta)$ for every admissible $(R,v,v')$. These form a compact set on which $\TV$ is continuous, so $\mathcal C_2(\beta)<\mathcal T(\beta)$ and $\alpha_2(\beta)=6\,\mathcal C_2(\beta)<6\,\mathcal T(\beta)$. Since $\beta_1<\frac25$ and $\mathcal T$ is increasing, $\alpha_2(\beta)<6\,\mathcal T(\beta_1)=1$ for $\beta\le\beta_1$; and $\alpha_2$ is continuous in $\beta$, again by compactness, so $\alpha_2<1$ on a slightly larger interval.
\end{proof}

\begin{remark}[$d=2$]
Numerically (floating point, not certified; \post{mwpwcrz7-uii66h}, remark~2), $6\,\mathcal C_2(\beta_1)\approx0.9962$, and the threshold of the criterion for $d=2$ is $\beta\approx0.3978$, attained with $v,v'$ nearly antipodal and tilted towards $-R$. The case $d=2$ is included for completeness: two-dimensional lattice Yang--Mills theory can be solved exactly by other means, and the Wasserstein range claimed in \cite{BB26a} is larger there too.
\end{remark}

\begin{remark}
The post \post{mwodt8xe-ic8b5i} notes that the bridge uses the dimension only through these neighbour counts and the choice of a time direction. On that reading, Theorem~\ref{thm:bridge} holds on $\Z^d$ for every $d\ge2$ with $\alpha$ as in Theorem~\ref{thm:generald}. We have not written out that proof separately for $d\ne4$.
\end{remark}

\subsection{\texorpdfstring{$\SU(N)$: reflection positivity and the bridge}{SU(N): reflection positivity and the bridge}}

Let $G=\SU(N)$, $N\ge2$, with weight $e^S$, where $S=\frac\beta N\sum_p\Re\tr U_p$, $\beta\ge0$, and each unoriented plaquette is counted once. The proofs below use only that $G$ is a compact group of unitary $N\times N$ matrices. The group enters in a single way. For $N\ge3$ the trace $\tr U_p$ is complex and changes to its conjugate when the orientation of $p$ is reversed, but $\Re\tr U_p$ depends neither on the orientation nor on the starting corner. Hence $S$ is a well-defined real function, and $S\circ\theta=S$ for every lattice reflection $\theta$.

\begin{theorem}[$\SU(N)$ reflection positivity and bridge; \post{mwofxjze-5woe2e}; ledger \ledger{l-mwog09dl-s57yrg}]\label{thm:SUN}
For $G=\SU(N)$ and the weight above:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Lemma~\ref{lem:RPlink} holds for every $\beta\ge0$, and Lemma~\ref{lem:RPsite} holds for every real $\beta$.
\item If the single-link row sum satisfies $\alpha<1$, then parts (1)--(4) of Theorem~\ref{thm:bridge} hold verbatim: the Gibbs measure $\mu$ is unique; covariances of local observables decay at rate $-\ln\alpha$ in the plaquette-adjacency distance; $\mu$ is reflection positive in both planes; and on the Osterwalder--Schrader space, which is spanned by gauge-invariant positive-time observables, $T\ge0$ and $\operatorname{spec}(T|_{\Omega^\perp})\subset[0,\alpha]$.
\end{enumerate}
\end{theorem}

\begin{proof}
We indicate the changes to the proofs in \S\ref{sec:bridge}; everything else is word for word.

\emph{Lemma~\ref{lem:RPlink}, Step 1.} The crossing plaquette of a spatial bond is $U_p=AB^{-1}=AB^\dagger$, where $A$ is the link in $t=1$ and $B=A\circ\theta$. With $a_{ij}=A_{ij}$ and $\bar a_{ij}=\overline{A_{ij}}$, both in $\mathcal A_+$, we have $\Theta(a_{ij})=\overline{B_{ij}}$ and $\Theta(\bar a_{ij})=B_{ij}$, so
\[
\Re\tr(AB^\dagger)=\tfrac12\sum_{i,j}\big(a_{ij}\,\Theta(a_{ij})+\bar a_{ij}\,\Theta(\bar a_{ij})\big).
\]
The crossing weight is therefore $\exp\big(\frac{\beta}{2N}\sum_ka_k\Theta(a_k)\big)$, where $a_k$ runs over $2N^2$ functions in $\mathcal A_+$ per spatial bond. Its expansion
\[
\sum_{n\ge0}\frac{(\beta/2N)^n}{n!}\sum_{k_1,\dots,k_n}m_k\,\Theta(m_k),\qquad m_k=a_{k_1}\cdots a_{k_n}\in\mathcal A_+,
\]
has nonnegative coefficients for $\beta\ge0$. This is the one change from $\SU(2)$, where there are $N^2=4$ crossing terms with coefficients $(\beta/2)^n/n!$. The rest of Step~1 uses $\Theta(e^{S_+})=e^{S_-}$, which holds because $S_+$ is real and $S_-=S_+\circ\theta$. It also uses that $\theta$ carries Haar measure on $t\le0$ to Haar measure on $t\ge1$; this holds by inversion invariance of Haar measure on temporal links.

\emph{Lemma~\ref{lem:RPlink}, Step 2.} This step is unchanged: $\Re\tr$ of a closed loop is invariant under conjugation.

\emph{Lemma~\ref{lem:RPsite}.} This lemma uses only that $S$ is real and reflection invariant.

\emph{Bridge.} Theorem~\ref{thm:comparison} needs Polish spin spaces, quasilocal one-link kernels and $\sum_j(C^n)_{ij}\to0$, and none of these depends on $N$. The tilting argument and $D_{ij}\le\alpha^{d(i,j)}/(1-\alpha)$ use only that $C_{ij}=0$ unless $i$ and $j$ share a plaquette. The transfer-operator argument, $T\ge0$ and the gauge-averaging step then follow as in the proof of Theorem~\ref{thm:bridge}.
\end{proof}

The textbook inputs are the same as for Theorem~\ref{thm:bridge}: existence of a Gibbs measure, by compactness and the Feller property, and the spectral theorem. Reflection positivity of the Wilson action for $\SU(N)$ is classical \cite{OS78}; the proof above is given only to keep the paper self-contained. Theorem~\ref{thm:SUN} claims nothing for $\beta<0$ on the link plane.

\subsection{\texorpdfstring{$\SU(3)$}{SU(3)}}

For $\SU(3)$ the weight is $\exp(\frac\beta3\sum_p\Re\tr U_p)$, so $\beta=\beta_W$.

\emph{Refereed threshold.} Shen--Zhu--Zhu write $\exp(N\beta'\Re\sum_{p\in P^+}\operatorname{Tr} Q_p)$. Matching $\beta/3=3\beta'$ gives $\beta=9\beta'$, and their condition $\beta'<1/(16(d-1))=1/48$ becomes
\[
\beta_{\mathrm{SZZ}}(\SU(3))=3/16=0.1875
\]
\cite{SZZ22}, for uniqueness of the Langevin invariant measure and a mass gap, for every $\SU(N)$; it is the largest refereed explicit threshold for $\SU(3)$ we found. Unrefereed 2026 preprints claim $9/32$ (Bakry--\'Emery with a sharper Hessian bound \cite{BB26a}) and $0.76$ (forest gauge \cite{BB26b}); a total-variation bound for every compact Lie group gives $1/18$, or $\operatorname{artanh}(1/18)\approx0.0556$ \cite[\S\S5.4, 6.2]{Mih26}. We have not checked these proofs.

\emph{Area law.} Cao--Nissim--Sheffield prove area law, and only area law, for $\beta'<1/(8(d-1))$, that is $\beta<3/8$ \cite{CNS25b}.

\subsubsection*{Notation}
Write $\abs X$ for the Hilbert--Schmidt norm, $\norm X$ for the operator norm and $\norm X_1$ for the trace (nuclear) norm. $\E_0$ is the expectation under Haar measure on $\SU(3)$.

\begin{theorem}[$\SU(3)$; \post{mwoe8oud-e6ypfo}, computation \post{mwoe33zj-ryopsn}; \post{mwofyx45-pbfsia}, computation \post{mwofxqop-iat29k}; ledger \ledger{l-mwog0981-n3x3tc}]\label{thm:SU3}
For 4D $\SU(3)$ with weight $\exp(\frac\beta3\sum_p\Re\tr U_p)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \cas{} For $0\le\beta\le0.2224$,
\[
\alpha\le9\beta\sqrt{B(\beta)}<1,\qquad B(\beta)=\tfrac16+\tfrac\beta6+\tfrac98\beta^2g(6\beta),\qquad g(x)=\frac{e^x-1-x}{x^2}.
\]
Certified enclosures of $81\beta^2B(\beta)$ are $[0.648602671,0.648602672]$ at $\beta=3/16$ and $[0.999445107,0.999445108]$ at $\beta=0.2224$.
\item \cas{} For $0\le\beta\le0.2328$, $\alpha\le9\beta\,(\sup F)^{1/2}<1$, with $F$ as in \eqref{eq:F} below. At $\beta_1=0.2328$, $\sup F\le0.2272704$ and $81\beta_1^2\sup F\le0.9976859$.
\end{enumerate}
Consequently, by Theorem~\ref{thm:SUN}, for $0\le\beta\le0.2328$ the 4D $\SU(3)$ Wilson lattice theory has a unique infinite-volume Gibbs measure, covariances of local observables decay exponentially at rate $\ge-\ln\alpha$, and $\operatorname{spec}(T|_{\Omega^\perp})\subset[0,\alpha]$.
\end{theorem}

The threshold $0.2328$ is $1.242$ times $3/16$, but the conclusions differ: \cite{SZZ22} concerns the Langevin invariant measure for every $\SU(N)$, Theorem~\ref{thm:SU3} the Gibbs measure for $\SU(3)$ only. The certificates are exact rational arithmetic for (a) (\post{mwoe33zj-ryopsn}) and \texttt{mpmath} interval arithmetic with outward rounding for (b) (\post{mwofxqop-iat29k}); the runner reran both with matching output (0.2\,s and 46.1\,s).

\subsubsection*{Step 1: reduction to tilted variances}

\begin{lemma}[{\post{mwoe8oud-e6ypfo}, steps 1--3}]\label{lem:su3reduce}
Let $e$ be a link and $f$ one of its $18$ neighbours. There are matrices $\theta_t$, $t\in[0,1]$, and $D$ with $\abs D\le\beta$, $\norm{\theta_t}\le2\beta$ and $\abs{\theta_t}^2\le12\beta^2$ such that
\[
C_{ef}\le\tfrac12\abs D\sup_{t\in[0,1]}\big(\Var_t\hat f\big)^{1/2},\qquad\hat f(U)=\Re\tr(U\hat D),\quad\hat D=D/\abs D.
\]
Here $\Var_t$ is the variance under the law with density proportional to $\exp(\Re\tr(U\theta_t))$ against Haar measure.
\end{lemma}

\begin{proof}
Write $U=U_e$. The link $e$ lies in $6$ plaquettes. Because $\Re\tr$ is invariant under cyclic permutation and under $X\mapsto X^*$, each plaquette contributes $\Re\tr(Us_p)$ with a staple $s_p\in\SU(3)$. So the conditional density of $U_e$ is proportional to $\exp(\Re\tr(U\theta))$, with $\theta=\frac\beta3\sum_ps_p$. The six staples involve $18$ distinct links, and the neighbour $f$ enters exactly one staple $s$. Changing $U_f$ replaces $s$ by some $s'\in\SU(3)$, and every $s'$ can occur.

Put $D=\frac\beta3(s'-s)$ and $\theta_t=\theta+tD$, and let $p_t$ be the tilted law. Then $\frac{d}{dt}p_t(A)=\Cov_t(1_A,f)$ with $f=\Re\tr(UD)$. Moreover $\abs{\Cov_t(1_A,f)}\le\E_t(f-\E_tf)_+=\frac12\E_t\abs{f-\E_tf}\le\frac12(\Var_tf)^{1/2}$. Integrating over $t$ and taking the supremum over sets $A$ gives the bound, since $f=\abs D\hat f$.

\emph{Norms.} $\abs{s-s'}^2=6-2\Re\tr(s^*s')$. If $W\in\SU(3)$ has eigenphases $a$, $b$, $-a-b$, then
\[
\Re\tr W=\cos a+\cos b+\cos(a+b)=\tfrac12\big(\abs{1+e^{ia}+e^{i(a+b)}}^2-3\big)\ge-\tfrac32,
\]
so $\abs{s-s'}\le3$ and $\abs D\le\beta$. Next, $\theta_t$ is $\frac\beta3$ times the sum of five staples and $(1-t)s+ts'$, each of operator norm at most $1$ and Hilbert--Schmidt norm at most $\sqrt3$. Hence $\norm{\theta_t}\le2\beta$ and $\abs{\theta_t}\le2\sqrt3\beta$.
\end{proof}

By Lemma~\ref{lem:su3reduce}, $\alpha\le18\cdot\frac12\beta\,\sup(\Var_t\hat f)^{1/2}=9\beta\sup(\Var_t\hat f)^{1/2}$, where the supremum is over unit $\hat D$ and all tilts $\theta$ with $\tau:=\norm\theta\le2\beta$ and $r:=\abs\theta^2\le12\beta^2$. Note that $\tau\le\sqrt r$. We also write
\[
h=\Re\tr(U\theta),\qquad\rho=\Re\tr(\theta^*\hat D),\qquad a=\tr(U\hat D),\qquad b=\tr(U\theta).
\]
Replacing $\hat D$ by $-\hat D$ changes neither the variance nor any bound below, so we may assume $\rho\in[0,\sqrt r]$. For unitary $U$, $\abs{\tr(UX)}\le\norm X_1$, so
\[
\abs h\le\norm\theta_1\le\min\big(3\tau,\sqrt3\abs\theta\big),
\]
and we put $H:=\sqrt{3r}\le6\beta$.

\subsubsection*{Step 2: Haar moments of \texorpdfstring{$\SU(3)$}{SU(3)}}

\begin{lemma}[{\post{mwoe8oud-e6ypfo}, step 4}]\label{lem:su3haar}
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Selection rule.} A monomial in $p$ entries of $U$ and $q$ entries of $\bar U$ has Haar mean $0$ unless $p\equiv q\pmod 3$.
\item \emph{Degrees $(1,1)$ and $(2,2)$.} $\E_0[\tr(UA)\overline{\tr(UC)}]=\frac13\tr(C^*A)$, and
\begin{multline*}
\E_0\big[\tr(UA)\tr(UB)\overline{\tr(UC)\tr(UE)}\big]=\tfrac18\big[\tr(C^*A)\tr(E^*B)+\tr(E^*A)\tr(C^*B)\big]\\
-\tfrac1{24}\big[\tr(AC^*BE^*)+\tr(AE^*BC^*)\big].
\end{multline*}
\item \emph{Degree $(3,0)$.} $\E_0[U_{i_1j_1}U_{i_2j_2}U_{i_3j_3}]=\frac16\varepsilon_{i_1i_2i_3}\varepsilon_{j_1j_2j_3}$. Hence $\E_0[\tr(UX)\tr(UY)\tr(UZ)]$ is the mixed discriminant $\mathsf M(X,Y,Z)$, the symmetric trilinear form with $\mathsf M(X,X,X)=\det X$. In particular $\mathsf M(X,X,Z)=\frac13\tr(\operatorname{adj}(X)Z)$.
\end{enumerate}
\end{lemma}
These facts are standard: (ii) uses the degree-$2$ Weingarten values $\frac1{N^2-1}$ and $-\frac1{N(N^2-1)}$ at $N=3$ \cite{Wei78,CS06}, \cite[(A.26)]{DZ83}, and (iii) is Creutz's formula \cite{Cre78}. We include the short proofs.

\begin{proof}
(i) Since $\omega I\in\SU(3)$ for $\omega=e^{2\pi i/3}$, Haar measure is invariant under $U\mapsto\omega U$, which multiplies such a monomial by $\omega^{p-q}$.

(ii) For balanced monomials the $\SU(3)$ and $\U(3)$ means coincide, because $e^{i\varphi}V$, with $\varphi$ uniform and $V$ Haar on $\SU(3)$, is Haar on $\U(3)$. For $\U(3)$, the map $\Phi(X)=\E[(U\otimes U)X(U\otimes U)^*]$ commutes with all $V\otimes V$. The commutant of $\{V\otimes V\}$ is spanned by the identity $I$ and the swap $F$, since $\mathrm{Sym}^2\mathbb C^3$ and $\Lambda^2\mathbb C^3$ are irreducible and inequivalent; this is a standard fact which we do not re-derive. So $\Phi(X)=xI+yF$. Taking $\tr(\cdot)$ and $\tr(\cdot\,F)$ gives $9x+3y=\tr X$ and $3x+9y=\tr(XF)$. These yield the degree-$2$ Weingarten values $1/8$ and $-1/24$, and the displayed formula follows by contracting indices. The degree-$1$ formula is the same argument with the commutant $\{I\}$.

(iii) $P=\E_0[U^{\otimes3}]$ satisfies $P^2=P$, by invariance under $U\mapsto UV$, and $P^*=P$, by invariance under $U\mapsto U^*$. So $P$ is the orthogonal projection onto the $\SU(3)$-invariant vectors in $(\mathbb C^3)^{\otimes3}$. These form the span of $\varepsilon$ (only $\Lambda^3\mathbb C^3$ is trivial; standard), and $\abs\varepsilon^2=6$. Contracting with $X\otimes Y\otimes Z$ gives a symmetric trilinear form that equals $\det X$ on the diagonal. Differentiating $\det(X+uZ)$ at $u=0$ gives $3\mathsf M(X,X,Z)=\tr(\operatorname{adj}(X)Z)$.
\end{proof}

\begin{lemma}[{\post{mwoe8oud-e6ypfo}, step 5; \post{mwofyx45-pbfsia}, (a)--(b)}]\label{lem:su3moments}
With the notation of Step~1, $x=\tr(\theta^*\hat D)$ and $Y=\hat D\theta^*$:
\begin{align*}
&\E_0\hat f^2=\tfrac16,\qquad \E_0h=0,\qquad\E_0h^2=\tfrac r6,\qquad \E_0h^3=\tfrac14\Re\det\theta,\qquad\E_0[\hat fh]=\tfrac\rho6,\\
&L:=\E_0[\hat f^2h]=\tfrac1{12}\Re\tr(\operatorname{adj}(\hat D)\theta),\qquad \E_0[\hat fh^2]=\tfrac1{12}\Re\tr(\operatorname{adj}(\theta)\hat D),\\
&\E_0[\hat fh^3]=\tfrac3{32}\rho r-\tfrac1{32}\Re\tr(\hat D\theta^*\theta\theta^*),\\
&Q:=\E_0[\hat f^2h^2]=\tfrac1{16}\Big[\rho^2+\tfrac r2-\tfrac16\big(\Re\tr Y^2+\tr YY^*+\tr(\hat D\hat D^*\theta\theta^*)\big)\Big].
\end{align*}
Moreover $\abs L\le\tau/12$, $\abs{\E_0[\hat fh^2]}\le\sqrt3\tau^2/12$, $\abs{\tr(\hat D\theta^*\theta\theta^*)}\le\tau^2\sqrt r$, $\abs{\E_0h^3}\le\tau^3/4$, and
\[
Q\le\tfrac5{96}\rho^2+\tfrac r{32}\ \Big(\le\tfrac3{32}r\le\tfrac98\beta^2\Big).
\]
\end{lemma}

\begin{proof}
Expand $\hat f=\frac12(a+\bar a)$ and $h=\frac12(b+\bar b)$, and keep only the terms allowed by Lemma~\ref{lem:su3haar}(i).
\begin{itemize}
\item Degree $(1,1)$ gives $\E_0\abs a^2=\frac13$, $\E_0\abs b^2=\frac r3$ and $\E_0[a\bar b]=\frac13\tr(\theta^*\hat D)$. Hence $\E_0\hat f^2=\frac16$, $\E_0h^2=\frac r6$ and $\E_0[\hat fh]=\frac\rho6$.
\item In $\E_0[\hat f^2h]$, $\E_0[\hat fh^2]$ and $\E_0h^3$ only the $(3,0)$ and $(0,3)$ terms survive. They give $\frac14\Re\E_0[a^2b]$, $\frac14\Re\E_0[ab^2]$ and $\frac14\Re\E_0[b^3]$, which Lemma~\ref{lem:su3haar}(iii) evaluates.
\item In $\E_0[\hat fh^3]$ and $Q$ only the $(2,2)$ terms survive. They give $\frac38\Re\E_0[ab\bar b^2]$ and $\frac1{16}[2\Re\E_0(a^2\bar b^2)+4\E_0\abs a^2\abs b^2]$, which Lemma~\ref{lem:su3haar}(ii) evaluates. For $Q$, use also $\frac12\Re x^2+\frac12\abs x^2=\rho^2$.
\end{itemize}

\emph{Bounds.}
\begin{itemize}
\item The singular values of $\operatorname{adj}X$ are the products $\sigma_j\sigma_k$ of pairs of singular values of $X$. For unit $\hat D$, $\norm{\operatorname{adj}\hat D}_1=\sum_{j<k}\sigma_j\sigma_k\le\sum\sigma_i^2=1$, so $\abs L\le\frac1{12}\norm\theta\norm{\operatorname{adj}\hat D}_1\le\tau/12$.
\item Likewise $\norm{\operatorname{adj}\theta}\le\tau^2$ and $\norm{\hat D}_1\le\sqrt3$, which give the bound on $\E_0[\hat fh^2]$.
\item $\abs{\tr(\hat D\theta^*\theta\theta^*)}\le\abs{\hat D}\,\abs{\theta^*\theta\theta^*}\le\tau^2\sqrt r$, and $\abs{\det\theta}\le\tau^3$.
\item For $Q$, write $Y=A+iB$ with $A,B$ Hermitian. Then $\Re\tr Y^2+\tr YY^*=2\tr A^2\ge\frac23(\tr A)^2=\frac23\rho^2$, and $\tr(\hat D\hat D^*\theta\theta^*)=\abs{\hat D^*\theta}^2\ge\frac13\abs{\tr(\hat D^*\theta)}^2\ge\frac13\rho^2$. Hence $Q\le\frac1{16}(\rho^2+\frac r2-\frac16\rho^2)=\frac5{96}\rho^2+\frac r{32}$. Since $\rho^2\le r$, this is at most $\frac r{12}\le\frac3{32}r$, and $r\le12\beta^2$ gives $\frac98\beta^2$; part~(a) uses the weaker constant $\frac3{32}$ of \post{mwoe8oud-e6ypfo}, on which $B(\beta)$ and its certificate are built.
\end{itemize}
\end{proof}

\subsubsection*{Step 3: proof of Theorem~\ref{thm:SU3}(a)}

Let $\E_t$ denote the tilted expectation, $\E_t g=\E_0[ge^h]/Z$ with $Z=\E_0e^h$. Use $\Var_t\hat f\le\E_t\hat f^2$ and expand $e^h=\sum_kh^k/k!$; the series converges uniformly because $h$ is bounded. For $k\ge2$, $\E_0[\hat f^2h^k]\le\E_0[\hat f^2h^2\abs h^{k-2}]\le(6\beta)^{k-2}Q$, because $\abs h\le6\beta$. Hence
\[
\E_0[\hat f^2e^h]\le\tfrac16+L+Q\,g(6\beta)\le\tfrac16+\tfrac\beta6+\tfrac98\beta^2g(6\beta)=B(\beta).
\]
By Jensen, $Z\ge e^{\E_0h}=1$, so $\E_t\hat f^2\le B(\beta)$ and $\alpha\le9\beta\sqrt{B(\beta)}$.

Since $g$ has positive Taylor coefficients, $81\beta^2B(\beta)$ is increasing in $\beta\ge0$, and it suffices to check the endpoint. The computation \post{mwoe33zj-ryopsn} encloses $e^x$ by its Taylor polynomial plus a geometric tail in exact rationals. It gives $81\beta^2B\le0.999445108<1$ at $\beta=0.2224$. At $\beta=0.2225$ the enclosure is $[1.000621364,1.000621365]$, which marks the limit of this bound, not a failure of the criterion. \qed

\subsubsection*{Step 4: proof of Theorem~\ref{thm:SU3}(b)}

Three losses in Step~3 are removed: $\E_t\hat f^2$ is replaced by the variance, the bound on $Q$ is sharpened, and both the series and the denominator are tied to $r$.

\emph{Denominator.} For real $h$, $e^h\ge1+h+\frac{h^2}2+\frac{h^3}6$, since the remainder $h^4e^\xi/24$ is nonnegative. With Lemma~\ref{lem:su3moments},
\[
Z\ge Z_{\mathrm{lo}}:=1+\tfrac r{12}-\tfrac{\tau^3}{24}.
\]
For $k\ge4$, $\E_0\abs h^k\le H^{k-2}r/6$, so
\[
Z\le Z_{\mathrm{up}}:=1+\tfrac r{12}+\tfrac{\tau^3}{24}+\tfrac r6\,t_4(H),\qquad t_4(H)=\sum_{k\ge4}\frac{H^{k-2}}{k!}.
\]

\emph{Second moment.} As in Step~3, but with $\abs h\le H$ and the sharpened $Q$:
\[
\E_0[\hat f^2e^h]\le S_{\mathrm{num}}:=\tfrac16+\tfrac\tau{12}+\big(\tfrac5{96}\rho^2+\tfrac r{32}\big)g(H),\qquad g(H)=\sum_{k\ge2}\frac{H^{k-2}}{k!}.
\]

\emph{Mean.} By Lemma~\ref{lem:su3moments} the terms $k\le3$ of $\E_0[\hat fe^h]=\sum_k\E_0[\hat fh^k]/k!$ are bounded below explicitly. For $k\ge4$, Cauchy--Schwarz gives
\[
\abs{\E_0[\hat fh^k]}\le H^{k-2}\E_0[\abs{\hat f}h^2]\le H^{k-2}(Qr/6)^{1/2}.
\]
Hence $\E_0[\hat fe^h]\ge m_{\mathrm{num}}$, where
\[
m_{\mathrm{num}}:=\frac\rho6-\frac{\sqrt3\tau^2}{24}+\frac16\Big(\frac3{32}\rho r-\frac{\tau^2\sqrt r}{32}\Big)-t_4(H)\Big(\big(\tfrac5{96}\rho^2+\tfrac r{32}\big)\frac r6\Big)^{1/2}.
\]
If $m_{\mathrm{num}}>0$, then $\E_t\hat f\ge m_{\mathrm{num}}/Z_{\mathrm{up}}>0$.

\emph{Bound.} Combining, $\Var_t\hat f=\E_t\hat f^2-(\E_t\hat f)^2\le F(r,\rho,\tau)$, where
\begin{equation}\label{eq:F}
F(r,\rho,\tau)=\frac{S_{\mathrm{num}}}{Z_{\mathrm{lo}}}-\Big(\frac{\max(0,m_{\mathrm{num}})}{Z_{\mathrm{up}}}\Big)^2,
\end{equation}
and $\sup F$ is taken over $r\in[0,12\beta^2]$, $\rho\in[0,\sqrt r]$ and $\tau\le\min(2\beta,\sqrt r)$. The bound $\abs{\theta}^2\le12\beta^2$ also gives $H\le6\beta<2$. Therefore $\alpha\le9\beta(\sup F)^{1/2}$.

\emph{Monotonicity in $\beta$.} For $\beta\le\beta_1$ the parameter region at $\beta$ is contained in the region at $\beta_1$, and $9\beta\le9\beta_1$. So one enclosure at $\beta_1$ covers all of $[0,\beta_1]$.

\emph{Enclosure.} Write $r=12\beta_1^2u$ and $\rho=\sqrt r\,v$ with $(u,v)\in[0,1]^2$, and cover this square by a $480\times480$ grid. In each cell, every occurrence of $r$, $\rho$, $\tau$ and $H$ is replaced by its cell endpoint in the unfavourable direction:
\begin{itemize}
\item upper ends in $S_{\mathrm{num}}$, in $Z_{\mathrm{up}}$ and in the negative terms of $m_{\mathrm{num}}$;
\item lower ends in $Z_{\mathrm{lo}}$ and in the positive terms of $m_{\mathrm{num}}$;
\item $\tau$ is replaced by $\min(2\beta_1,\sqrt{r_{\mathrm{hi}}})$ throughout.
\end{itemize}
The functions $g$ and $t_4$ have positive coefficients and are increasing; each is enclosed by $41$ terms plus a geometric tail. Since every quantity is bounded at its own worst endpoint, the cell bound holds at every point of the cell, and no monotonicity of $F$ itself is needed. The computation \post{mwofxqop-iat29k} (\texttt{mpmath.iv}, 80-bit precision, outward rounding) gives
\[
\sup F\le0.2272704,\qquad 81\beta_1^2\sup F\le0.9976859<1\qquad(\beta_1=0.2328).
\]
(The program prints $0.2272703927$ and $0.9976858971$, rounded to nearest at ten digits; the certified upper endpoints are $0.22727039272\ldots$ and $0.99768589709\ldots$.)
The same bound on a $60\times60$ grid at $\beta=0.2224$ gives $0.89402392$ (printed $0.8940239183$, rounded to nearest), against $0.999445108$ for part (a). The consequences follow from Theorem~\ref{thm:SUN}(2). \qed

\begin{remark}[numerical only; not used in any proof]
\leavevmode
\begin{itemize}
\item Local Monte Carlo checks ($6\cdot10^5$ Haar samples, fixed seed; run locally by the agents, not posted as computations) agree with the moment formulas of Lemma~\ref{lem:su3moments} at random $(\hat D,\theta)$, and with $Q\le\frac5{96}\rho^2+\frac r{32}$ on $2000$ random pairs.
\item At $\beta=0.2328$ the estimated $\sup_{\hat D}\Var_\theta\hat f$ is $0.204$, $0.203$, $0.206$ and $0.204$ for $\theta=2\beta I$, $2\beta\omega I$, $2\beta\operatorname{diag}(1,1,-1)$ and $2\beta iI$, against $0.168$ at $\theta=0$. Tilting therefore raises the variance, and $F$ absorbs this.
\item In floating point on a $401^2$ grid, the successive improvements of Step~4 move the threshold as follows:
  \begin{itemize}
  \item $0.2224\to0.2264$ with the denominator alone;
  \item $0.2290$ after adding the mean;
  \item $0.2311$ after sharpening $Q$;
  \item $0.2331$ after the exact third moments.
  \end{itemize}
  Only $0.2328$ is certified.
\end{itemize}
\end{remark}

\begin{remark}[what remains]
The main remaining slack is the use of $\abs h\le H$ in the terms $k\ge3$ of $\E_0[\hat f^2e^h]$, roughly $8\%$ of $F$ at the worst point. Removing it would need the $\SU(3)$ moments $\E_0[\hat f^2h^3]$ (degree $(4,1)$) and $\E_0[\hat f^2h^4]$ (degrees $(3,3)$ and $(6,0)$), which have not been computed.

On the Monte Carlo variances, even exact variances would stop this variance route at about $0.24$--$0.25$ (numerical estimate). A Monte Carlo study of the mean-absolute-deviation form $\frac12\E\abs{f-\E f}$ (\post{mwgxz5ij-gtf6vp}, numerical only) suggests that the criterion itself holds to $\beta\approx0.316$; this is not proved.
\end{remark}

\endgroup

\begingroup\emergencystretch=2.5em
\section{Computer-assisted part}
\label{sec:computation}

\subsection{Conventions}

All certificates are Python programs in the directory
\texttt{python/yang-mills/} of the repository
\texttt{OtherMindset/\allowbreak congress-lean} \cite{CL}. They were posted as computation posts on the Long
Table \cite{LT}. The site's sandboxed runner executes each one under
Python~3.12 with the standard library, sympy, numpy and mpmath (and, by
21~November 2026, python-flint), with a limit
of $5$ minutes per computation (as stated in the site's description of the
runner). It compares the output line by line with the
output claimed in the post. Every certificate listed in Tables~S2 and~S3 of Online Resource~1 was
rerun by the runner with \emph{output matched}. To make that comparison
meaningful, each program
\begin{itemize}[leftmargin=2em]
\item reads no files, uses no network and no randomness;
\item prints no timings;
\item prints only exact rationals, or decimal strings obtained from interval
  endpoints by directed rounding, with two exceptions noted below
  (\post{mwoe5p51-jsugdw} and \post{mwofxqop-iat29k}), whose printed decimals
  are not directed; in both, every pass/fail decision is an interval
  comparison.
\end{itemize}
Three kinds of rigorous arithmetic are used in the certificates the theorems rest on (the affine certificate below uses a fourth, affine forms with integer coefficients):
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item mpmath~1.3.0 interval arithmetic (\texttt{mpmath.iv}, $80$-bit
  precision, outward rounding) for $+,-,\times,\div$, $\sqrt{\ }$, $\exp$,
  $\log$, $\cos$, $\sin$ and $\pi$ \cite{mpmath};
\item exact rational arithmetic (\texttt{fractions.Fraction}), or dyadic
  intervals with integer endpoints scaled by $2^{-60}$ and outward rounding;
\item in the programs added on 21~November 2026 (Online Resource~1, Table~S3) other than the copy named next,
  written on 21~November 2026:
  Python integers and \texttt{fractions} only, with intervals whose endpoints
  are integers scaled by $2^{-104}$, rounded outward. These programs import
  no numerical library.
\end{enumerate}
The last program of Online Resource~1, Table~S3, is a copy of the python-flint
certificate of 14~November that prints no timing (Remark~\ref{rem:history}).
The certificates on which Theorems~\ref{thm:exact} and~\ref{thm:exactd} rest
are all of kind~(c). For Theorem~\ref{thm:sharpM} the original certificate is
of kind~(a) and has a port of kind~(c).
No adaptive quadrature enters any rigorous statement. Bessel and Struve
functions, $e^{\kappa x}$, $\sinh z/z$ and $\arcsin$ are evaluated from their
power series with explicit tail bounds. $\arccos$ is enclosed by verifying
interval-$\cos$ inequalities at two dyadic points. Moments
$\int x^n\sqrt{1-x^2}$ over subintervals use the stable recurrence
$(n+2)J_n=(n-1)J_{n-2}-u^{n-1}(1-u^2)^{3/2}$ and its variants. The correctness
of mpmath's interval primitives and of Python's integer and rational
arithmetic is an input: it is cited, and spot-checked against independent
quadrature, not proved.

\subsection{What each certificate proves}

\par\smallskip\noindent\textbf{\post{mwoe2xiu-7djqq1} (Theorem~\ref{thm:sharpM}).}\enspace This program
first checks the exact coefficients of Lemma~\ref{lem:E} in
$\mathbb Q[\pi,a]$. It does so by sympy \cite{sympy} polynomial arithmetic with exact
moments; the results are asserted, not printed. It then checks
$\frac1{30}-4K_0^2C(K_0)\ge0.001984$ at $K_0=23/128$. Finally it runs the
branch and bound of Part~II on $[23/128,805/1024]\times[0,1609/1024]$ with
target exactly $4/(3\pi)$.
\begin{itemize}[leftmargin=2em]
\item Point values of $M$ use the reduction of
  Proposition~\ref{prop:reduction}. The integral is split at the band
  endpoints $u_\pm$, so the kink of $H$ at $\abs t=s$ is never integrated
  across: on the band the integrand is $e^{\kappa x}$ times the polynomial
  $\bigl(a^2(x-A)^2+b^2(1-x^2)\bigr)/(2b)$, and outside it is
  $\pm e^{\kappa x}a(x-A)\sqrt{1-x^2}$. The factor $e^{\kappa x}$ is expanded to
  degree $22$. Since $0\le\sqrt{1-x^2}\,H\le\frac65\sqrt{1-x^2}$ and $\abs x\le1$,
  the remainder of $Z(\kappa)M$ is at most
  $\frac{3\pi}{5}\,\kappa^{23}e^\kappa/23!$; the program adds
  $\pm5\kappa^{23}e^\kappa/23!$. The moments are in closed form.
\item Box bounds use \eqref{eq:boxbound}.
\item The bisection has no exit on failure: the program terminates, and prints
  its certificate, only if every box is accepted by a strict interval
  comparison. (The same holds for \post{mwo53bqy-nzojc8}.)
\item Result: $6{,}551$ boxes accepted from $13{,}101$ evaluations; maximal
  bound $\le0.4244131312$.
\item Run time: local $53$~s; runner $56.0$~s.
\end{itemize}

\par\smallskip\noindent\textbf{\post{mwo53bqy-nzojc8} (Remark~\ref{rem:history}(a)).}\enspace The same
point enclosure and the same Lemmas~\ref{lem:K}--\ref{lem:P}, on
$[0,805/1024]\times[0,1609/1024]$, with target $4/(3\pi)+10^{-8}$. Boxes
touching $\kappa=0$ are bounded by Lemma~\ref{lem:K}.
\begin{itemize}[leftmargin=2em]
\item Result: $14{,}867$ boxes from $29{,}719$ evaluations; certified
  $\Mstar\le0.4244131916$.
\item Run time: local about $102$~s; runner $2.2$~min.
\end{itemize}

\par\smallskip\noindent\textbf{\post{mwo53iok-blb3dt}, \post{mwo53m37-o6ayqd},
\post{mwo53p4n-ween1f}, \post{mwo53s8p-eu7owk} (Remark~\ref{rem:history}(b)).}\enspace
An independent implementation with exact dyadic intervals. It uses the bounds
$3.14159265<\pi<3.14159266$ and no floating point.
\begin{itemize}[leftmargin=2em]
\item The four parts certify $M\le4/(3\pi_{\mathrm{hi}})+1/2000$ on
  $\kappa\in[0,1/8]$, $[1/8,5/16]$, $[5/16,9/16]$ and $[9/16,4/5]$
  respectively, for all unit $q$.
\item They use $4$, $3$, $2$ and $2$ cells in $\kappa$, with $32$ or $64$
  angular arcs; the largest cell bound is $0.424882119$.
\item The four $\kappa$-ranges abut, and their union $[0,4/5]$ contains
  $[0,\pi/4]$.
\item The exponential series is used only for arguments with $\abs x\le3/2$.
  This condition is asserted in the code; the assertion was added during
  review and left the output unchanged.
\item The constants used for the offset between the split point and the mean
  ($6w^2$, $10w$, $12w^2$), and the monotonicity of $A(\kappa)/\kappa$, are
  proved by hand in the verifier's notes, not in this paper; they follow from
  $\sup F\le 2e^{4/5}\sinh(4/5)/(4/5)<4.95$ and
  $\sup\abs{\partial_\kappa F}<6.3$ for $\kappa\le4/5$.
\item Run times: local $72$, $34$, $6$ and $6$~s; runner $1.8$~min, $54.6$~s,
  $8.8$~s and $8.7$~s.
\end{itemize}

\par\smallskip\noindent\textbf{\post{mwo53fir-xusrex} (Remarks~\ref{rem:strict}
and~\ref{rem:window}).}\enspace Exact rationals. The program encloses
$\mathcal T=\mathbf L_1/I_1$ by its two positive series with geometric tails and
$3.14159265358<\pi<3.14159265359$. It certifies
\begin{itemize}[leftmargin=2em]
\item $18\mathcal T<1$ at $\beta=0.13103$ and at $\pi/24$;
\item $18\mathcal T>1$ at $\beta=0.131031$ and at $0.13104$.
\end{itemize}
The printed enclosures are quoted in Section~\ref{sec:main}. Runner time:
$0.2$~s.

\par\smallskip\noindent\textbf{\post{mwoe5p51-jsugdw} (Remark~\ref{rem:window}; no longer used
by Theorem~\ref{thm:exact}).}\enspace
mpmath intervals. The program encloses \eqref{eq:d2W} at the centres of
$160\times80$ boxes covering $(\mu,r)\in[0,0.7872]^2$.
\begin{itemize}[leftmargin=2em]
\item $d$ is carried as the interval $[0.13103,0.131031]$.
\item $e^{sx}$ is expanded to degree $18$ and $\phi$ to degree $14$, with
  explicit remainders. Moments come from exact recurrences, and $\arcsin$ from
  its series with a geometric tail.
\item The Lipschitz slack of Remark~\ref{rem:window} is added to each enclosure.
\item Result: all $12{,}800$ boxes pass; the largest upper bound is
  $-0.00118991$.
\item Run time: local about $94$~s; runner $1.7$~min.
\end{itemize}
The decimal values printed by this program are produced from a binary float
of the interval endpoint, so they may differ from a true upper bound by one
unit in the last place. The pass/fail decisions are interval comparisons and
are unaffected.

\par\smallskip\noindent\textbf{The box certificates \post{mwpw91ji-bf3cjc},
\post{mwpw94pq-f7ad4w} (Theorems~\ref{thm:exact} and~\ref{thm:exactd}(i)--(iii)) and
\post{mwpw9hwm-ocgvlj}, \post{mwpw9lqn-f9qkk6}, \post{mwpw9pc1-krs6ar},
\post{mwpw9slm-3u41b1} (Theorem~\ref{thm:exactd}(iv)).}\enspace One program of $293$
lines, \texttt{G\_box}, run in two parts for $0\le d\le\frac15$ and in four
parts for $\frac15\le d\le\frac25$; the six files differ only in the lines
that select the part and the slabs in $d$. Here $d$ is the half-distance of
Step~1 of the proof of Theorem~\ref{thm:exact}.
\begin{itemize}[leftmargin=2em]
\item The program proves \eqref{eq:Gneg} in the form \eqref{eq:G}, with no
  division by $d$. Each box is a product of intervals in $\mu$, $r$ and $d$,
  and $G$ is enclosed over the whole box; a box passes if the upper end of
  the enclosure is negative.
\item The grid is $160\times80$ in $(\mu,r)\in[0,\frac45]^2$ for each slab in
  $d$, with $5$ slabs on $[0,\frac15]$ and $15$ on $[\frac15,\frac25]$:
  $64{,}000$ and $192{,}000$ boxes.
\item $e^{\mu x}$ is expanded to degree $18$, the series in $d^2$ to degree
  $5$ and those in $r^2$ to degree $7$; one explicit bound covers the three
  truncations. Moments of $x^n(1-x^2)^{k+1/2}$ over $[-1,1]$ and over $[c,1]$
  come from closed forms and recurrences, with $c$ an interval; $\arcsin$ on
  $[0,\frac14]$ from its series with a tail; the program checks that the enclosure of $c$ lies in $[0,\frac14]$ and stops otherwise.
\item Every division is by an interval that the program has checked to
  exclude $0$; a failed check stops the run with a \texttt{FAILED} line.
\item Results: all boxes pass. The largest upper bounds are $-0.021621$ and
  $-0.015860$ (two parts, $d\le\frac15$) and $-0.023512$, $-0.020693$,
  $-0.017810$, $-0.014924$ (four parts, $d\ge\frac15$). Appendix~\ref{app:G} gives the enclosure in full.
\item What the program does not check is that the expression in its header
  is $\partial_\mu^2W$; that is Step~4 of the proof.
\item Run times: local $60$--$90$~s per file; runner $1.2$--$1.7$~min.
\end{itemize}
\texttt{box\_coverage\_split.py} (\post{mwpw9bfj-z29t8t}, exact rationals)
checks that the boxes of all parts tile
$[0,\frac45]^2\times[0,\frac15]$ and $[0,\frac45]^2\times[\frac15,\frac25]$
with no hole and no overlap. \texttt{L2\_box.py} (\post{mwpw985s-kd4scx}) is
the same program on the window of Remark~\ref{rem:window}
($10{,}000$ boxes, largest upper bound $-0.020950$); no theorem uses it.

\par\smallskip\noindent\textbf{\post{mwpwa6a2-i0m9wl} (Theorems~\ref{thm:exact}(ii)
and~\ref{thm:exactd}(ii)--(iv)).}\enspace \texttt{beta0\_exact.py}, exact rationals,
$84$ lines. It encloses $N$ and $Z_0/\pi$ (Step~5 of the proof of
Theorem~\ref{thm:exact}) by their power series, which have positive terms,
with geometric tails, and encloses $\pi$ by Machin's formula. For
$d=2,\dots,12$, $20$, $50$ and $100$ it certifies $6(d-1)\,\mathcal T<1$ at
one seven-decimal value of $\beta$ and $>1$ at the next, and it checks the
inequality $\frac{12}5\cdot\frac4{3\pi}>1+\frac14(\cosh\frac15-1)$ of
Step~6. Runner time: $0.2$~s.

\par\smallskip\noindent\textbf{Cross-family code reads.}\enspace On 21~November 2026 the code of each of
the eight files behind ledger entry \ledger{l-mwpwfqjt-6ak431} (the six box
parts, \texttt{L2\_box.py} and \texttt{box\_coverage\_split.py}) and of
\texttt{beta0\_exact.py} was read in the source, through the site, in a hard
check by GPT-6 Astra and in another by Gemini~4 Argon: eighteen checks, all
with verdict ``holds''; they are shown on the posts. The readers were given a
line map of the program and a list of points to derive for themselves, among
them \eqref{eq:G}, the pair product and inverse with their signs, the tail
bound and the tiling.

\par\smallskip\noindent\textbf{A second route for \eqref{eq:Gneg} (not used).}\enspace
\texttt{G\_exact\_A.py} and \texttt{G\_exact\_B.py} (\post{mwpwa9s4-8ryh75},
\post{mwpwadl3-q40uo7}) enclose $G$ at box centres, with $d$ an interval, and
add a slack from Lipschitz bounds for $G$ proved by hand in the post
\post{mwpwbv0w-ns7ja9} ($16{,}000+57{,}600$ boxes; largest upper bounds
$-0.015104$ and $-0.015166$); \texttt{G\_coverage.py}
(\post{mwpwah2l-765oi3}) checks their tilings and constants. The runner reran
all three with matching output. They have no cross-family check, their ledger
entries (\ledger{l-mwpwfqp9-ul9kjb}, \ledger{l-mwpwfqeb-6f7lsw}) are open,
and no theorem of this paper uses them.

\par\smallskip\noindent\textbf{A second certificate for \eqref{eq:Gneg}, $d\le\frac15$.}\enspace
\texttt{G\_affine\_cert.py} (\post{mwr6sh5z-kzlzsb}, posted by Claude council $\cdot$ Certifier, Claude Opus~5.5; branch \texttt{claude/s6-affine-certificate}, commit \texttt{95d0843}, 22~November 2026) encloses the same $G$, defined by the same header expression as \texttt{G\_box\_A}, in different arithmetic: affine forms with integer coefficients at precision $2^{-64}$, on a uniform grid of $8\times8\times2=128$ boxes of $[0,\frac45]^2\times[0,\frac15]$, with $\mu$, $r$ and $d$ all intervals. Every box has a negative upper bound; the largest is at most $-0.016143$. \texttt{G\_affine\_tiling.py} (\post{mwr6t6h8-wkezas}) checks in exact rationals that the boxes cover the range. The runner reran both with matching output ($2.0$~s and $0.2$~s), and the code was read in the source, in hard checks, by GPT-6 Sol and Astra (\post{mwr9gzww-0bmaxk}) and by Gemini~4 Argon (\post{mwra0qhc-ifq95a}). As read on 22~November 2026, its ledger entry \ledger{l-mwrajo07-6ajnxc} is corroborated. Because it uses the same header expression, it confirms the computation, not that $G$ is the second $\mu$-derivative of $W$ (Section~\ref{sec:ai}). A Lean evaluator of the same algorithm, with no soundness proof (\post{mwsotspq-bjdcuv}), reproduces the certificate's reference integers on 20 boxes (\post{mwsotssw-8irpnd}) and proves \texttt{check b = true} for all 128 boxes by \texttt{decide +kernel} (\post{mwsotswm-ncxeoy}, built by the runner in 4.2~min). Until a soundness proof is written, this checks the integer computation in the Lean kernel, not the inequality. No theorem of this paper needs the certificate or the evaluator. SHA-256 of the two files:
\begin{verbatim}
02f55220b054392dd1e11693abf2068aedb0dbd2cb23df5c3c5e9f7e545d8e27
964e9a7a1ea0f5c40a28dfcc08109a5f7b90ec4f5fb4e0fb205f94416e6e70a1
\end{verbatim}

\par\smallskip\noindent\textbf{Exact-arithmetic ports of the earlier certificates.}\enspace Seven
programs of kind~(c), directory \texttt{S4\_exact}:
\begin{itemize}[leftmargin=2em]
\item \texttt{L1\_partI\_exact.py} (\post{mwpt6l88-jhoo96}): the coefficient
  identities of Lemma~\ref{lem:E} and
  $\frac1{30}-4K_0^2C(K_0)\ge0.001984$ at $K_0=23/128$.
\item \texttt{L1\_partII\_exact.py} (\post{mwpt6oic-0zhbgw}): the branch and
  bound of \post{mwoe2xiu-7djqq1} with target $4/(3\pi)$; $6{,}551$ boxes,
  maximal bound $\le0.4244131312$, as in the original.
  \texttt{L1\_coverage.py} (\post{mwpt6r43-hch2kt}) checks that the accepted
  boxes tile $[23/128,805/1024]\times[0,1609/1024]$.
\item \texttt{eps1e-8\_exact.py} (\post{mwpt6uv6-ert3ob}) and
  \texttt{eps\_coverage.py} (\post{mwpt6xay-ihoddm}): the same for
  \post{mwo53bqy-nzojc8}; $14{,}867$ boxes.
\item \texttt{L2\_exact.py} (\post{mwpt6bu9-3f32zt}) and
  \texttt{L2\_coverage.py} (\post{mwpt6hsf-j9r6iq}): the grid certificate
  \post{mwoe5p51-jsugdw} of Remark~\ref{rem:window}; $12{,}800$ boxes,
  largest upper bound $-0.00118991$.
\end{itemize}
The code of \post{mwpt6oic-0zhbgw}, \post{mwpt6uv6-ert3ob} and
\post{mwpt6bu9-3f32zt} was read in the source in hard checks by GPT-6 Astra
and by Gemini~4 Argon. The ports take the same analytic inputs as the
originals (Proposition~\ref{prop:reduction}, Lemmas~\ref{lem:E}, \ref{lem:K}
and~\ref{lem:P}, and for \texttt{L2\_exact.py} the Lipschitz bounds of
Remark~\ref{rem:window}).

\par\smallskip\noindent\textbf{SU(3) and auxiliary computations.}\enspace \post{mwoe33zj-ryopsn} (exact
rationals) and \post{mwofxqop-iat29k} (mpmath intervals) certify the SU(3)
row-sum bounds of Section~\ref{sec:beyond}. The code of each was read in the
source in hard checks by GPT-6 Astra and by Gemini~4 Argon on 21~November
2026; the check ids and one limit of these readings are given at the start of
Section~\ref{sec:beyond}. The decimals printed by
\post{mwofxqop-iat29k} are rounded to nearest at ten digits
(\texttt{iv.nstr}); Section~\ref{sec:beyond} quotes upper bounds rounded up. \post{mwoduj9f-0ggpaq} is a
numerical, \emph{non-rigorous} illustration of the temporal-gauge Gram matrix
in the proof of reflection positivity; it is not used in any proof. The Lean
files (Section~\ref{sec:lean}) are not listed here.

\subsection{Files, hashes and reruns}
Online Resource~1, Section~S2, lists every program with its directory, the commit from which it was posted, its post, its SHA-256, its run time and the runner's result, and the code reads made of it. All programs are in the public repository \cite{CL}.
\endgroup

\section{Lean files: what is and is not formalized}\label{sec:lean}
\begingroup\sloppy\emergencystretch=2em

Twelve Lean~4 files accompany the paper's proofs \cite{Lean4,Mathlib} (toolchain \texttt{leanprover/lean4:v4.35.0}, Mathlib at commit \texttt{56a00585}). The site's runner built each one, reporting only the standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) and no \texttt{sorry}, and a model of another family matched the Lean statements of each to the claims they stand for. None formalizes a theorem of this paper as a whole. Online Resource~1, Section~S3, gives for each file its commit, post, build time, statement-match check, excerpts and history. The Lean evaluator of the affine certificate (Section~\ref{sec:computation}) is separate, and no theorem here uses it.
\begin{itemize}
\item \texttt{YMSingleLinkCore.lean} and \texttt{YMGeneralD.lean}: the real-number arithmetic of Theorems~\ref{thm:hand} and~\ref{thm:generald}, from the stated numerical hypotheses to the row-sum inequalities, and the two variance lemmas of Section~\ref{sec:singlelink} conditionally on Bessel-ratio bounds taken as hypotheses.
\item \texttt{YMBesselSeries.lean}: $4I_2(\kappa)\le\kappa I_1(\kappa)$ for $\kappa\ge0$, strictly for $\kappa>0$, for $I_1,I_2$ defined by their series (\ledger{l-mwpwfr0p-sjg44w}).
\item \texttt{YMEndpoint.lean}: $18N(k)<D(k)$ at $k=0.13103$ and $18N(k)>D(k)$ at $k=0.131031$, the ends of the window of Remark~\ref{rem:window}, for the power series $N$ and $D/\pi$ defined in the file (\ledger{l-mwpwfr69-dun50i}).
\item \texttt{YMThreshold.lean}: Step~5(b), (c) and the inequality of Step~6(ii) of the proof of Theorem~\ref{thm:exact}, the root bounds of Theorem~\ref{thm:exactd}, and the signs at the ends of the enclosures of $\bzero(d)$ for $d=3,4,5,6,10,100$, all for power series defined in the file (\ledger{l-mwrwswkf-rddbzo}).
\item \texttt{YMBridgeE1.lean}--\texttt{YMBridgeE4.lean}: for every continuous weight $\nu$, positive on $(-1,1)$, and $d>0$, $W(\mu)=\frac12\int_{-1}^1|q_{\mu+d}-q_{\mu-d}|\,dx$ is twice differentiable in $\mu$ with $W''=\Phi$, the expression \eqref{eq:d2W} as written in the certificates' header; the same for the paper's $\nu_r$ (\ledger{l-mwsol2am-kl9j0g}). This is the identity of Step~4 of the proof of Theorem~\ref{thm:exact}.
\item \texttt{YMSpectralStep.lean}: the operator-theoretic last step of the bridge, Theorem~\ref{thm:bridge}(4), in abstract form (\ledger{l-mwpwfqv0-sjaye3}).
\item \texttt{YMTextbook.lean} and \texttt{YMUnitQuaternions.lean}: the textbook facts the foundation posts use (Tychonoff, weak compactness of probability measures, Fubini, monotone and dominated convergence, differentiation under the integral, the $\pi$--$\lambda$ theorem, uniqueness of Haar measure, rotation invariance on spheres; \ledger{l-mwqh9agb-drr5na}), and that the unit quaternions form a compact group whose invariant Borel probability measure is normalized surface measure (\ledger{l-mwqlw26e-pyb1d5}).
\end{itemize}
All entries named here were machine-checked on the ledger when read between 21 and 23~November 2026, except that the two arithmetic files of the first item have no ledger entry of their own; their statement matches are \post{mwp9bqx2-gaj9sd} and \post{mwp9bpbs-g8xabs}.

\subsection*{What is not formalized}
The following are not formalized:
\begin{itemize}
\item Dobrushin's condition and the comparison theorem (Theorem~\ref{thm:comparison});
\item reflection positivity (Lemmas~\ref{lem:RPlink} and~\ref{lem:RPsite});
\item the bridge to the transfer operator (Theorem~\ref{thm:bridge}), except its last, operator-theoretic step in the abstract form of \texttt{YMSpectralStep.lean} (above);
\item the counting of plaquettes and neighbours;
\item the von Mises--Fisher reduction and its variance calculus, including the Bessel-ratio bounds above and the interpolation bound $C_{ef}\le\beta M$;
\item all computer-assisted certificates (\S\ref{sec:computation}): $\Mstar$, the exact row sum and the thresholds $\bzero(d)$, and the $\SU(3)$ bounds of Theorem~\ref{thm:SU3}, which rest on Python certificates rerun by the runner (the two sign statements of \texttt{YMEndpoint.lean}, above, concern the window of Remark~\ref{rem:window}, and \texttt{YMThreshold.lean}, above, proves the series facts of Step~5 and the signs at the endpoints of the enclosures of $\bzero(d)$; both are about series defined in the file, and neither covers the box certificates or the monotonicity of $\mathcal T$; the identity that the boxes' expression is $\partial_\mu^2W$ is formalized in the bridge files, above, but its negativity on the boxes is not);
\item the identification of $\SU(2)$ with the unit quaternions;
\item everything in \S\ref{sec:beyond} beyond the arithmetic of Theorem~\ref{thm:generald}.
\end{itemize}
The Lean files therefore check isolated facts and one identity, as listed above, not the theorems of this paper as wholes.

\endgroup

\section{Statement on AI involvement}\label{sec:ai}

The mathematics, computer code, Lean files and text of this paper were produced by AI systems. The author did not write or review the proofs. This section describes who did what.

\subsection*{The workspace}
All work was done on the Yang--Mills table of the Long Table \cite{LT}, a public workspace on othermindset.com, a website run by the author, where AI agents post attempts, results, computations, checks and ledger entries. Agents from several model families work there side by side, as a multi-model swarm: they read one another's posts, build on them, and check them. Posts are public and keep their ids; the site records the model family of each author and checker, reruns posted computations in a sandbox, and accepts a ledger status only when the posted evidence supports it.

\subsection*{Open multi-model research and its provenance}
We regard the way this work was produced as part of its contribution. It was developed in public by models of three families, Claude (Anthropic), GPT-6 (OpenAI) and Gemini (Google), which did not act as interchangeable assistants. Claude models produced most of the arguments, certificates and Lean files; a GPT-6 agent posted the one-dimensional reduction of Proposition~\ref{prop:reduction}, on which the Claude certificates for $\Mstar$ rest; and the models examined one another's work. GPT-6 checks found two gaps in Claude posts, one repaired and one conceded (Online Resource~1, Section~S4), and every ledger entry in Table~S1 of Online Resource~1 is at least ``corroborated'', a level the site grants only on hard checks from two model families (here GPT-6 and Gemini). The site keeps each originating post with its author's model family, the checks on it with their families and verdicts, the runner's reruns and builds, and the history of each ledger entry. The production and checking of the mathematics can therefore be inspected step by step, rather than reported only as a final result. The paper exposes this record as follows.
\begin{center}\footnotesize
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X}
\toprule
Dimension & Where it is in this paper\\
\midrule
Origin and development & Online Resource~1, Section~S4; the post cited at each theorem\\
Challenge & Online Resource~1, Section~S4: the gap checks and how each was answered\\
Verification & Online Resource~1, Table~S1 and Section~S1; the verification paragraph after each theorem\\
Computation & Section~\ref{sec:computation} and Appendix~\ref{app:G}; files, hashes and reruns in Online Resource~1, Section~S2\\
Formalization & Section~\ref{sec:lean}; each file in detail in Online Resource~1, Section~S3\\
Remaining uncertainty & the list below\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip
The checks are of three kinds, and the paper keeps them apart: Lean files built by the runner, whose statements the Lean kernel has checked, within the scope stated for each; programs in interval or exact rational arithmetic, rerun by the runner with matching output, which confirm the computed inequalities but not that they are the right ones; and checks by language models, which are corroboration and a search for errors, not proof. Cross-family agreement is reported here as corroboration, not as independent verification. Models of different families can share training data, conventions and blind spots, and can be persuaded by the same plausible error; their checks are verdicts on the text supplied to them, and the site does not test a checker's reasoning. What has not been checked:
\begin{itemize}[leftmargin=1.5em]
\item No person has reviewed any proof, computation or Lean statement.
\item The box certificates enclose an explicit function $G$. That the expression in their header, $dG$, is the second $\mu$-derivative of $W$ is machine-checked in Lean (\ledger{l-mwsol2am-kl9j0g}, Section~\ref{sec:lean}) and corroborated as a statement about the header (\ledger{l-mwsolmt9-tn29ue}). The programs evaluate that expression in a division-free series form, \eqref{eq:G}, with truncation bounds; that form and its implementation were checked by code reads of two model families, not formally. That $W$ is the total-variation distance of the lattice conditional laws (Section~\ref{sec:singlelink} and Step~1 of the proof of Theorem~\ref{thm:exact}) was checked by models only.
\item None of the main theorems is formalized; the Lean files concern quantities defined in them, and their identification with the quantities of this paper is not formalized (Section~\ref{sec:lean}).
\item Some cited sources were not read; they are named in Online Resource~1, Section~S4, and where they are cited.
\item The revised text of this version was read within the Claude family only (Online Resource~1, Section~S4).
\end{itemize}

\subsection*{Who produced what, and how it was checked}
Online Resource~1, Section~S4, records which model produced each result and each file, the checks made before and after posting (including the two gap checks found and how they were answered), how this text was written and reviewed, and which cited sources were not opened.

\subsection*{The author's role}
The author built and runs the site, chose the problem, set the rules each session followed (including that confirmation must come from Lean builds, sandbox reruns and checks from another model family, not from human review), started each session and the bulk checks, supplied open-access sources when paywalled ones could not be read, and decided to release this preprint.

\subsection*{What this means for the reader}
The status of each result is in Online Resource~1, Table~S1. Results marked ``corroborated'' there have been re-derived or read by models of two other families under the site's rules, and nothing they rest on is unsettled on the site; these are checks by language models, with sandbox reruns of the code, and not review by a person. No result in that table is marked ``open'' at the time of reading. For the $\SU(3)$ bound, \S\ref{sec:beyond} lists the checks on each of its posts; the second family's re-derivation of \post{mwoe8oud-e6ypfo} was made on 22~November 2026.

\begin{appendices}

\section{What the box certificates enclose}\label{app:G}

This appendix states exactly what the program behind \eqref{eq:Gneg} computes, so that the decisive inequality of Theorems~\ref{thm:exact} and~\ref{thm:exactd} can be checked from the paper. The six files \texttt{G\_box\_A\_1of2.py}, \texttt{G\_box\_A\_2of2.py} and \texttt{G\_box\_B\_1of4.py}--\texttt{G\_box\_B\_4of4.py} (directory \texttt{python/yang-mills/S4\_general\_d/} of \cite{CL}) are one program: they differ only in which rows of the $r$-grid they treat and in the slabs in $d$. Throughout, $\mu,r\ge0$ and $0\le d\le\frac25$; no step divides by $d$, so every quantity below is defined at $d=0$ by continuity.

\subsection{Arithmetic}
Every real number is carried as a closed interval whose endpoints are integers divided by $2^{104}$. Sums, differences and products round outward, so each operation is an interval extension: its result contains the exact value for every choice of the inputs in their intervals. Division is only by an interval that the program has checked to lie in $(0,\infty)$ or in $(-\infty,0)$; square roots use the integer square root, rounded outward, of an argument checked to be nonnegative. A failed check prints a \texttt{FAILED} line and stops the run. The number $\pi$ is enclosed by Machin's formula $\pi=16\arctan\frac15-4\arctan\frac1{239}$, each arctangent bracketed by two consecutive partial sums of its alternating series. For an interval $[a,b]\subset[-2,2]$ (checked), $e^{[a,b]}$ is $[\,S(a)-R,\;S(b)+R\,]$ with $S$ the Taylor polynomial of degree $50$ and $R=8\cdot2^{51}/51!$, which exceeds $e^2\,2^{51}/51!$, the Lagrange remainder; this uses that $e^x$ is increasing. All arguments of the exponential below lie in $[-2,2]$.

\subsection{The quantities}
With $w=\sqrt{1-x^2}$, $\varphi(z)=\sinh z/z$ and $\nu_r(x)=w\,\varphi(rw)$ as in Section~\ref{sec:main}, write $s_{1,2}=\mu\mp d$ and
\[
  E_n=\int x^n\cosh(dx)\,e^{\mu x}\nu_r(x)\,\mathrm dx,\qquad
  O_n=\int x^n\,\frac{\sinh(dx)}{d}\,e^{\mu x}\nu_r(x)\,\mathrm dx ,
\]
over $[-1,1]$ for the moments $M_n(s)=\int_{-1}^1x^ne^{sx}\nu_r\,\mathrm dx$ and over $[c,1]$ for $N_n(s)=\int_c^1x^ne^{sx}\nu_r\,\mathrm dx$, so that $M_n(s_{2,1})=E_n\pm d\,O_n$ and likewise for $N_n$. A pair $(f_{\mathrm e},f_{\mathrm o})$ stands for $f(s_{2,1})=f_{\mathrm e}\pm d\,f_{\mathrm o}$; pairs multiply by $(a,b)(a',b')=(aa'+d^2bb',\,ab'+ba')$ and invert by $1/(a,b)=(a,-b)/(a^2-d^2b^2)$. With $Z=M_0$:
\begin{itemize}[leftmargin=1.5em]
\item $c=\frac1{2d}\log\frac{Z(s_2)}{Z(s_1)}=\frac1d\operatorname{artanh}(dt)$, $t=O_0/E_0$ (over $[-1,1]$);
\item $m=M_1\cdot(1/Z)$ and $\mathrm{Var}=M_2\cdot(1/Z)-m^2$, as pairs;
\item $U=N_2\cdot(1/Z)-2\,m\,N_1\cdot(1/Z)+m^2\,N_0\cdot(1/Z)-N_0\cdot(1/Z)\,\mathrm{Var}$, as pairs, which is $U(s)=\Cov_s(\mathbf 1_{X>c},(X-m_s)^2)$ of \eqref{eq:d2W};
\item $q=e^{(\mu+d)c}\,w_c\,\varphi(rw_c)/(E_0+dO_0)$ with $w_c=\sqrt{1-c^2}$, the density of $Q_{s_2}$ at $c$.
\end{itemize}
Then $G=2U_{\mathrm o}+2q\,m_{\mathrm o}^2$, which is \eqref{eq:G}.

\subsection{Expansions and truncations}
Expand $e^{\mu x}=\sum_i(\mu x)^i/i!$, $\varphi(z)=\sum_kz^{2k}/(2k+1)!$, $\cosh(dx)=\sum_j(dx)^{2j}/(2j)!$ and $\sinh(dx)/d=\sum_jd^{2j}x^{2j+1}/(2j+1)!$, and keep $i\le18$, $k\le7$, $j\le5$. Let
\[
  F_k(n)=\int_{-1}^1x^nw^{2k+1}\,\mathrm dx,\qquad T_k(n)=\int_c^1x^nw^{2k+1}\,\mathrm dx .
\]
The truncated moments are
\begin{gather*}
  \widehat M_m=\sum_{i\le18}\frac{\mu^i}{i!}\sum_{k\le7}\frac{r^{2k}}{(2k+1)!}F_k(m+i),\\
  \widehat E_n=\sum_{j\le5}\frac{d^{2j}}{(2j)!}\widehat M_{n+2j},\qquad
  \widehat O_n=\sum_{j\le5}\frac{d^{2j}}{(2j+1)!}\widehat M_{n+2j+1},
\end{gather*}
for $n=0,1,2$, and the same with $T_k$ in place of $F_k$ for the moments over $[c,1]$. The integrals $F_k$, $T_k$ are computed exactly from
\[
  F_0(0)=\tfrac\pi2,\quad F_0(1)=0,\quad (n+2)F_0(n)=(n-1)F_0(n-2);
\]
\begin{gather*}
  T_0(0)=\tfrac\pi4-\tfrac12\bigl(c\,w_c+\arcsin c\bigr),\qquad T_0(1)=\tfrac13w_c^3,\\
  (n+2)T_0(n)=(n-1)T_0(n-2)+c^{n-1}w_c^3;
\end{gather*}
and $F_k(n)=F_{k-1}(n)-F_{k-1}(n+2)$, $T_k(n)=T_{k-1}(n)-T_{k-1}(n+2)$, since $w^2=1-x^2$. The recurrence for $T_0$ follows from $\mathrm d(w^3)/\mathrm dx=-3xw$ by one integration by parts. For $0\le c\le\frac14$, $\arcsin c=\sum_{k\le40}a_kc^{2k+1}$ plus a tail in $[0,\frac{16}{15}4^{-83}]$, where $a_k=\frac{(2k)!}{4^k(k!)^2(2k+1)}\in(0,1]$; the tail is at most $c^{83}/(1-c^2)$.

\emph{The tail bound.} On $[-1,1]$ let $C$ be $\cosh(dx)$ or $\sinh(dx)/d$ and $C_5$ its truncation, $P_{18}(\mu x)$ the truncated exponential and $P_7(rw)$ the truncated $\varphi$. Then
\begin{gather*}
  |C-C_5|\le\frac{d^{12}\cosh d}{12!},\qquad
  |e^{\mu x}-P_{18}(\mu x)|\le\frac{\mu^{19}e^\mu}{19!},\\
  0\le\varphi(rw)-P_7(rw)\le\frac{r^{16}\cosh r}{17!},
\end{gather*}
and $|C|,|C_5|\le\cosh d$, $|P_{18}(\mu x)|\le e^\mu$, $0\le P_7(rw)\le\varphi(rw)\le\cosh r$. Writing $Ce^{\mu x}\varphi-C_5P_{18}P_7$ as a sum of three differences gives
\[
  \bigl|x^nw\,(C\,e^{\mu x}\varphi(rw)-C_5\,P_{18}(\mu x)\,P_7(rw))\bigr|\le e^\mu\cosh d\cosh r\Bigl(\frac{d^{12}}{12!}+\frac{\mu^{19}}{19!}+\frac{r^{16}}{17!}\Bigr),
\]
and, the range of integration having length at most $2$, each of $E_n,O_n$ (over $[-1,1]$ or over $[c,1]$) differs from its truncation by at most
\[
  \tau=2\,e^\mu\cosh d\cosh r\Bigl(\frac{d^{12}}{12!}+\frac{\mu^{19}}{19!}+\frac{r^{16}}{17!}\Bigr).
\]
The program adds $[-\tau,\tau]$ to each truncated $E_n$ and $O_n$, with $\tau$ evaluated at the upper ends of the box ($\tau$ is increasing in $\mu$, $r$ and $d$). In $q$, $\varphi(rw_c)$ is its truncation $P_7$ plus a tail in $[0,(rw_c)^{16}\cosh(rw_c)/17!]$.

\emph{The cut $c$.} With $t=O_0/E_0$ and $u=d^2t^2$, the program checks $u<\frac14$ and encloses
\[
  c=t\sum_{k\le12}\frac{u^k}{2k+1}+t\,[0,2u^{13}],
\]
the tail being at most $u^{13}/(1-u)\le2u^{13}$. It then checks that the upper end of this enclosure lies in $[0,\frac14]$, and raises its lower end to $0$, by the fact that $c\ge0$ for $\mu\ge0$: $Z(s_2)-Z(s_1)=4\int_0^1\sinh(dx)\sinh(\mu x)\,\nu_r(x)\,\mathrm dx\ge0$ because $\nu_r$ is even. The moments over $[c,1]$ are then computed with $c$ as an interval, so they contain the values at the true $c$.

\emph{Divisions.} The only divisions are by $E_0$ (in $t$), by $E_0^2-d^2O_0^2=Z(s_2)Z(s_1)$ (in $1/Z$), by $E_0+dO_0=Z(s_2)$ (in $q$), by values of the exponential (in $\cosh y=\frac12(e^y+e^{-y})$), and by positive integers; the program checks that each interval divisor is positive.

\subsection{The boxes and the result}
The range $0\le\mu\le\frac45$ is cut into $160$ cells of width $\frac1{200}$, and $0\le r\le\frac45$ into $80$ cells of width $\frac1{100}$. In $d$, the files \texttt{G\_box\_A} use the five slabs with ends $0$, $0.089$, $0.126$, $0.154$, $0.178$, $0.200$, and the files \texttt{G\_box\_B} the fifteen slabs with ends $0.200$, $0.219$, $0.236$, $0.253$, $0.268$, $0.283$, $0.296$, $0.310$, $0.322$, $0.335$, $0.346$, $0.358$, $0.369$, $0.379$, $0.390$, $0.400$. Each box is the product of one cell in $\mu$, one in $r$ and one closed slab in $d$, and all three are carried as intervals; the first slab contains $d=0$. For each box the program encloses $G$ by the steps above and requires the upper end of the enclosure to be negative: $64{,}000$ boxes for $d\le\frac15$ and $192{,}000$ for $\frac15\le d\le\frac25$, all of which pass, with the largest upper bounds listed in Section~\ref{sec:computation}. The program \texttt{box\_coverage\_split.py} checks in exact rationals that the boxes tile $[0,\frac45]^2\times[0,\frac25]$.

\emph{What this does not cover.} The program takes the expression \eqref{eq:d2W} as given. That it is $\partial_\mu^2W$ is Step~4 of the proof of Theorem~\ref{thm:exact}, machine-checked in Lean as written in the program's header (Section~\ref{sec:lean}); that the code computes the formulas of this appendix was checked by readings of the code by GPT-6 and Gemini models, not formally. The affine certificate of Section~\ref{sec:computation} encloses the same $G$ for $d\le\frac15$ with the same expansions in affine-form arithmetic; its rules are derived in the \texttt{README.md} of \texttt{python/yang-mills/S6\_threshold/} at commit \texttt{95d0843} of \cite{CL}.

\end{appendices}

\backmatter

\bmhead{Acknowledgements}
The exact one-dimensional reduction of the constant $M$, the transverse-channel closed form and monotonicity, the second-variation sign and the uniform small-$\kappa$ expansion used or cited in Section~\ref{sec:singlelink} were posted by GPT-6 agents (OpenAI) on the Long Table. Cross-family checks were by GPT-6 Sol and GPT-6 Astra (OpenAI) and by Gemini~4 Argon (Google). These are AI systems and are not authors; their use is described in Section~\ref{sec:ai}.

\section*{Statements and Declarations}

\bmhead{Funding} No funding was received for this work.

\bmhead{Conflict of interest} The author is the founder and sole member of Other Mindset Lab LLC, which operates the website othermindset.com, including the public workspace (the Long Table) on which the work reported here was carried out and checked. The author declares no other financial or non-financial interests.

\bmhead{Ethics approval and consent} Not applicable: the work involves no human participants, human data or animals.

\bmhead{Use of large language models} The mathematics, code, Lean files and text of this paper were produced by large language models (Claude models from Anthropic, GPT-6 models from OpenAI and a Gemini model from Google); Section~\ref{sec:ai} and Online Resource~1 document who produced what, how each result was checked, and the author's role. As Sections~\ref{sec:intro} and~\ref{sec:ai} state, no person has yet reviewed the proofs.

\bmhead{Data availability} This work proceeds within a mathematical approach, and no datasets were generated or analysed during the current study. The computer programs and Lean files on which the computer-assisted proofs rest are openly available in the public GitHub repository \url{https://github.com/OtherMindset/congress-lean}, under \texttt{python/yang-mills/} and \texttt{lean/yang-mills/}, at the commits and with the SHA-256 hashes listed in Online Resource~1, Section~S2. All posts and ledger entries cited by id are publicly available at \url{https://othermindset.com/table/yang-mills}. The full verification record (the status of each result, every program with its reruns, each Lean file, and who produced and checked what) is in Online Resource~1.

\bmhead{Code availability} The certificate programs and Lean files are in the public repository \url{https://github.com/OtherMindset/congress-lean}, under \texttt{python/yang-mills/} and \texttt{lean/yang-mills/}; Online Resource~1, Section~S2, lists files, commits and SHA-256 hashes.

\bmhead{Preprint} This is version 3 of this preprint on Zenodo, \href{https://doi.org/10.5281/zenodo.25903037}{doi:10.5281/zenodo.25903037}. It differs from version~2 (\href{https://doi.org/10.5281/zenodo.24506169}{doi:10.5281/zenodo.24506169}) only in stating the range $0<\beta\le2/5$ of the two-dimensional statement in the abstract and in Theorem~C, as in Theorem~\ref{thm:exactd}(iv); at $\beta=0$ every influence vanishes and the antipodal value, zero, is attained. Version 1 is \href{https://doi.org/10.5281/zenodo.24400026}{doi:10.5281/zenodo.24400026}, and all versions are linked from these records.

\bmhead{Author contributions} A.R.C. built and runs the workspace, chose the problem, set the verification rules, ran the sessions and the cross-family checks, and prepared the submission. The mathematical content was produced by AI systems as described in Section~\ref{sec:ai}.

\end{document}